\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,array,enumitem}
\usepackage{microtype,xcolor,fancyvrb}
\usepackage[inner=22mm,outer=22mm,top=24mm,bottom=24mm,headheight=14pt]{geometry}
\usepackage{indentfirst}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,0,255}
\hypersetup{colorlinks=true,linkcolor=citeblue,citecolor=citeblue,urlcolor=citeblue,
linktoc=all,bookmarksnumbered=true,pdfauthor={Qiyue Tang},pdftitle={On the decidability of total sign-skew-symmetry}}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\TSSS}{\mathrm{TSSS}}
\newcommand{\coRE}{\mathrm{coRE}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\adj}{adj}
\title[Decidability of total sign-skew-symmetry]{On the decidability of total sign-skew-symmetry}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{December 28, 2026}
\begin{document}
\begin{abstract}
We prove that total sign-skew-symmetry of integer matrices is decidable in
order four and undecidable in every fixed order at least twenty-five.
\end{abstract}
\maketitle
\begingroup
\small\color{citeblue}
\tableofcontents
\endgroup

\section{Introduction}
Let $B=(b_{ij})$ be a square integer matrix of order $n$.
It is \emph{sign-skew-symmetric} if, for all $i,j$, either
$b_{ij}=b_{ji}=0$ or $b_{ij}b_{ji}<0$. In particular, $b_{ii}=0$.
Put $[x]_+=\max(x,0)$. Mutation at $k$ replaces $B$ by the matrix
$\mu_k B=B'$ given by
\begin{equation}\label{eq:mut}
 b'_{ij}=\begin{cases}
 -b_{ij}&i=k\ \text{or}\ j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+
 &i,j\ne k .
 \end{cases}
\end{equation}
A word $k_1\cdots k_s$ acts in the order written.
We call $B$ \emph{totally sign-skew-symmetric} (TSSS) if the result of
every finite word, including the empty word, is sign-skew-symmetric.
Denote the set of these matrices by $\TSSS_n$.

\begin{mainthm}\label{thm:A}
Membership in $\TSSS_4$ is decidable.
\end{mainthm}

\begin{mainthm}\label{thm:B}
For every fixed $n\ge25$, membership in $\TSSS_n$ is
$\coRE$-complete under computable many-one reductions. In particular,
it is undecidable.
\end{mainthm}

A set is recursively enumerable if a machine halts and accepts precisely
on its members. The complements of these sets form $\coRE$.
A many-one reduction from $S$ to $T$ is a total computable map $f$
such that $x\in S$ if and only if $f(x)\in T$.
We use the usual finite encodings of integer matrices.
A word witnessing failure can be found by enumeration whenever one
exists. Thus $\TSSS_n\in\coRE$ for every $n$. In Theorem~\ref{thm:B}
the difficulty is to realize the complement of an arbitrary recursively
enumerable set with the order fixed in advance.

\subsection{Background}
The condition occurs in the definition of an exchange pattern.
In their 2002 paper Fomin and Zelevinsky
\cite[Definitions 4.1 and 4.2, Proposition 4.3]{FZ} encoded the two monomials of
each exchange relation by a column of signed exponents.
The compatibility of the relations at adjacent vertices of the regular
tree gives \eqref{eq:mut}. The sign condition is required at every
vertex of the tree. After Proposition 4.3 they pointed out the difficulty
of checking this condition from the initial matrix.

A sufficient condition is skew-symmetrizability. If $D=\diag(d_1,\ldots,d_n)$ has positive integral diagonal entries and $DB$ is skew-symmetric, then the same
$D$ works throughout the mutation class \cite[Proposition 4.5]{FZ}.
The equations $d_i b_{ij}=-d_j b_{ji}$ determine the ratios of the
$d_i$ along a spanning tree of each connected component. Checking the
remaining edges and clearing denominators decides this condition.
Already in order three the class obtained this way is smaller than
the class of TSSS matrices. Fomin and Zelevinsky gave a three-parameter
family of cyclic examples \cite[Proposition 4.7 and Lemma 4.8]{FZ}.
One specialization is
\[
 \begin{pmatrix}0&2&-2\\-t&0&2\\t&-t&0\end{pmatrix},
 \qquad t\in\Z,\quad t\ge3.
\]
Multiplying the three symmetrizing equations would give $4t=2t^2$.
On the other hand all three pair products $-b_{ij}b_{ji}$ equal $2t$, and
the two products around the cycle are $4t$ and $2t^2$. The ratios
in \eqref{eq:cut} below are $1/2$ and $1/t$ at every vertex.
Thus Lemma~\ref{lem:glue}(ii) also gives total sign-skew-symmetry
in this example.

Draw $i\to j$ when $b_{ij}>0$. A matrix is called acyclic if this
graph has no directed cycle. In 2005 Berenstein, Fomin and Zelevinsky
\cite[Section 1]{BFZ} introduced the terminology of total
sign-skew-symmetry and asked in Problem 1.28 whether every acyclic
sign-skew-symmetric matrix has this property. They also announced a
classification in order three. In 2018 Huang and Li
\cite[Theorems 2.16 and 2.17]{HL} answered Problem 1.28 affirmatively.
They unfolded an acyclic matrix to a locally finite quiver so that
mutation at a vertex downstairs is induced by simultaneous mutations
in the corresponding orbit upstairs. The unfolding persists under
successive orbit mutations. Since mutation is an involution, a path
to an acyclic matrix through sign-skew-symmetric matrices also
certifies total sign-skew-symmetry.
A finite criterion in order three is given in
\cite[Theorem 1.1]{Tang3}.

There is an obstruction to passing from order three to order four by
restriction. For an integer $m>1$ consider
\[
 \begin{pmatrix}
 0&1&0&-1\\-1&0&1&0\\0&-1&0&1\\m&0&-1&0
 \end{pmatrix}.
\]
Every proper principal submatrix is acyclic. The vertices $1,3$ are
nonadjacent. Mutation at $1$ changes $(b_{24},b_{42})$ from $(0,0)$
to $(-1,m)$, and mutation at $3$ adds $(1,-1)$. The resulting pair
$(0,m-1)$ violates the sign condition.

Two related decision problems concern quivers without loops or
oriented two-cycles, equivalently skew-symmetric integer matrices. Armstrong-Williams, Hirst, Jackson
and Lee \cite[Theorem 1.1]{AHJL} proved that the existence of an acyclic
representative is decidable for four-vertex quivers. Mutation
equivalence up to relabelling is undecidable even when one of the
two quivers is fixed \cite[Theorem 1.1]{TangQ}. Every quiver in
that problem has a TSSS matrix. Here a reduction must produce a
sign failure on affirmative inputs and preserve sign-skew-symmetry
along every word on negative inputs.

\subsection{Outline of the proofs}
For a sign-skew-symmetric matrix we call $-b_{ij}b_{ji}$ the product
of the pair $ij$. For products below four, alternating mutations
restore the entire matrix up to relabelling after at most eight steps.
For products at least four the attached rows can have infinite orbits.
In order four, a vertex all
of whose incident products are at least four can often be excluded as
the first letter of a shortest failure. At the other vertices we use
the polygons to reduce words on three vertices to powers of a source
sequence with bounded initial and final words.

To control changes of the three vertices, we use cyclic orders as in
the work of Fomin and Neville \cite{FN} and the skew-symmetrizable
extension of Neville and Thomas \cite{NT}. For the resulting
triangular matrices $U,W$, the coefficients of $\det(zU-W)$ and
the gcd of the minors of order three of $U+W$ take only finitely
many values on the part of the orbit under consideration. The states
at which the choice of vertices can change lie, up to finitely many
exceptions, on finitely many parametrized curves. A finite table of
identities and inequalities on these curves certifies total
sign-skew-symmetry. The existence of such a table for each positive
instance gives the other half of the decision argument.

For Theorem~\ref{thm:B} we first encode a group word problem by three
pairs of involutions and an interchange of the two coordinates. Each
operation uses six vertices. The remaining vertex records two vectors.
On words made up of complete operations their signs detect equality
in a free product. We then study words using only part of an operation.
A common estimate on the two vectors allows the recording vertex
itself to be mutated.

\subsection{Conventions}
We use \emph{legal} for sign-skew-symmetric. A failure word has an
illegal value. A shortest such word has legal proper prefixes, and
each suffix is shortest from the corresponding intermediate state.
Negation, passage to the dual $B^*=-B^t$ and simultaneous relabelling
commute with mutation, with the letters relabelled in the last case.
Restriction to a principal submatrix commutes with words on its
vertices. All these assertions follow from \eqref{eq:mut}. In
particular a principal submatrix of a TSSS matrix is TSSS.
For a row $z$ attached to a principal matrix $B$, mutation at $k$ acts by
\begin{equation}\label{eq:row}
 z'_k=-z_k,\qquad
 z'_j=z_j+[z_k]_+[b_{kj}]_+-[-z_k]_+[-b_{kj}]_+ \quad(j\ne k).
\end{equation}
The negative transpose of the opposite column follows the same rule
with $B^*$. We call the two rows synchronized if the signs agree
coordinate by coordinate, including zeros.

\section{Mutation inside a principal submatrix}\label{sec:transfer}

Let $P$ be TSSS. Start with the identity as a collection of rows below
$P$ and apply \eqref{eq:row} along a given word. Write $C(P)$ for the
result. Each column has one weak sign by
\cite[Proposition 5.6, Theorem 6.4(i) and Remark 6.5]{Pan}.
The resulting column rule for \eqref{eq:row} agrees with
\cite[Lemma 2.7(ii) and (2.7)]{LP}, using the $k$th row of the
current principal matrix at a mutation in direction $k$.
Moreover, $C(P)$ and $C(P^*)$ have the same entrywise signs,
including zeros \cite[Definition 6.2(ii) and Proposition 6.3]{Pan}.
We use these results only for principal matrices known to be TSSS. Each mutation negates a column and adds multiples of its
old value to the other columns. Thus $C(P)$ is unimodular and its
columns are nonzero. We call a nonzero nonnegative column positive,
and use the analogous convention for negative columns. Write
$\sgn v$ for the common sign of the nonzero entries of such a column.

\subsection{Transfer between two sets of rows}
Use $B$ for the initial principal matrix and $B'$ for its value after
the word, with $B$ assumed TSSS. Put
\[
 C=C(B),\quad A=C(B^*),\quad D=C(-B),\quad K=C(-B^*).
\]
For a matrix $C$ write $C_i$ for column $i$. Start with
\[
 \begin{pmatrix}B&-I&I\\ I&0&0\\-I&0&0\end{pmatrix}
\]
and mutate only the first block. Denote the new $(2,3)$ block by $T$
and the negative transpose of the new $(3,2)$ block by $T_*$. Thus
$T_*$ is the transfer for $B^*$. In general, for strictly positive
matrices $R,R_*,S,S_*$ of appropriate sizes, the rule is
\begin{equation}\label{eq:transfer}
\begin{pmatrix}B&-R_*^t&S_*^t\\ R&B_X&H\\-S&-H_*^t&B_Y\end{pmatrix}
\longmapsto
\begin{pmatrix}
 B'&-A^tR_*^t&K^t S_*^t\\
 RC&B_X&H+RTS_*^t\\
 -SD&-(H_*+R_*T_*S^t)^t&B_Y
\end{pmatrix}.
\end{equation}
In fact the sign of each column is common to all positive combinations
of the rows. Duality gives the opposite columns, so there is no
correction within either outside set. At a further mutation $k$, with
$s=\sgn C_k$, the increment of $T$ is
$C_k[sK_k]_+^t$. This proves \eqref{eq:transfer} by induction.

\begin{lemma}\label{lem:transfer}
Both transfers are nonnegative. If one vanishes, both vanish and
\eqref{eq:transfer} is a permutation of the principal indices.
If $C_i,D_i$ are both negative, then
\[
 T\ge |C_i||K_i|^t,\qquad T_*\ge |A_i||D_i|^t.
\]
\end{lemma}
\begin{proof}
Set $P=B^*$, and write $P_t$ for the current matrix, with $t$ indexing
a prefix. The letters $A,K,C,D,T$ refer to that prefix. At the next
letter $k$ put $s=\sgn A_k$, $h=\sgn K_k$. Write $J_k$ for the
identity with entry $kk$ negated. A superscript $k\bullet$ or
$\bullet k$ keeps only row or column $k$, setting the rest to zero.
For $u=\pm1$ put
\[
 E_u=J_k+[uP_t]_+^{k\bullet},\qquad
 L_u=J_k+[-uP_t]_+^{\bullet k}.
\]
Both are involutions. Formula \eqref{eq:mut} gives
$P_{t'}=L_uP_t E_u$, $A'=A E_s$, $K'=K E_{-h}$.

Use the cluster pattern with initial variables $x_i$, principal
coefficients $y_i$ and matrix $P$. By \cite[Propositions 4.3 and
5.8]{FZ}, the TSSS condition on $P$ and the row rule for the
coefficient exponents give an exchange pattern of geometric type.
For a column $v$ write
$x^v=\prod_i x_i^{v_i}$. Its current variables $z_i$ satisfy
\[
 z'_kz_k=y^{[A_k]_+}z^{[(P_t)_k]_+}
       +y^{[-A_k]_+}z^{[-(P_t)_k]_+}.
\]
We use the Laurent phenomenon \cite[Theorem 3.1]{FZ} over the coefficient
ring $\Z[y_1^{\pm1},\ldots,y_r^{\pm1}]$, $r$ the order of $P$.
Set $y_i=q^{a_i}$ with $a_i>0$ real, retaining independent $x_i$.
At zero the leading monomials have the form $x^{G_i}$, with $G$
initially $I$. Exactly one term has coefficient weight zero, giving
$G'=G L_s$. Thus $G P_t=P A$ by induction. At infinity the leading
monomials are $q^{a^t F_i}x^{\bar G_i}$, initially $F=0$, $\bar G=I$.
We verify simultaneously
\[
 K=A+F P_t,\qquad \bar G=G+P F .
\]
Indeed the weight difference of the two terms is $a^t K_k$, of
strict sign $h$. Hence
\[
 \bar G'=\bar G L_{-h},\qquad
 F'=F L_{-h}+[h A]_+^{\bullet k}
    = F L_s+[s K]_+^{\bullet k}.
\]
The second formula for $F'$ follows by distinguishing $h=s$ and
$h=-s$. To verify the identities at $t'$, use
\[
 A(E_s-E_{-h})+[hA]_+^{\bullet k}P_{t'}=0,\qquad
 G(L_{-h}-L_s)=P[hA]_+^{\bullet k}.
\]
The first uses the negated row $k$ of $P_t$ and the second uses
$GP_t=PA$. Both $G$ and $\bar G$ are unimodular. By taking $a_i$
linearly independent over $\Q$, distinct coefficient exponents have
distinct weights. Since the leading exponents work for every such
positive $a$, each Laurent expansion of $z_i$ has componentwise least
and greatest coefficient exponents $0$ and $F_i$. In particular $F\ge0$.

Duality gives $C'=C L_s^t$, hence $C=G^{-t}$, and likewise
$D=\bar G^{-t}$. As $L_s^t e_k=-e_k$, the second formula for $F'$
and the increment of $T$ give
\[
 T=-C F^t .
\]
To determine its sign, use the reverse Laurent expansion
$x_i=\sum_{p,v} b_{p,v}y^p z^v$ with distinct pairs and nonzero
coefficients. At zero the terms of least weight cannot cancel, since
for fixed $p$ the monomials $x^{Gv}$ are distinct. Thus the term
$p=0,v=G^{-1}e_i$ occurs with coefficient one. At infinity the
monomials at greatest weight cannot cancel either. Distinct $v$ give
distinct $x^{\bar Gv}$ and for fixed $v$ different $p$ have different
weights. It follows that $a^t(p+Fv)\le0$ for every term. Applying
this to the specified term and varying $a$ gives $F G^{-1}\le0$.
Transposition proves $T\ge0$, and duality gives $T_*\ge0$.

If $T=0$, then $F=0$ and $z_i=x^{G_i}$. A negative entry in row $j$
of $G$ would give a power of the initial exchange binomial at $j$ in
the denominator after changing to the adjacent cluster. This binomial
is a nonunit since its coefficient exponents differ. No monomial can
cancel it in the Laurent ring. Thus $G\ge0$. The same argument applied
to $x$ in the $z$ cluster gives $G^{-1}\ge0$, since $A_j\ne0$.
Nonnegative inverse integer matrices are permutation matrices, as is
seen by expanding their product along each row. Now $C=D=G$ and
the common supports and unimodularity give $A=K=G$. The dual formula
$T_*=-A F(B)^t$ with $F(B)\ge0$ forces $T_*=0$, and
$GP_t=PA$ gives the required permutation. Finally, applying
nonnegativity after one more mutation at $i$ proves the two inequalities
by the increment formula.
\end{proof}

\begin{lemma}\label{lem:opposite}
Suppose $b'_{ij}=a>0$, $-b'_{ji}=b>0$, $C_i$ is positive and $C_j$
negative. Their supports meet. At each common index $l$ one has
\[
 2|A_{li} C_{lj}|\ge a,\qquad 2|C_{li} A_{lj}|\ge b.
\]
\end{lemma}
\begin{proof}
Disjoint supports would give mixed signs in $C_j+aC_i$
after mutation at $i$. Write $x=C_{li}$, $y=-C_{lj}$ and $x_*,y_*$
for the corresponding positive integers in $A$.
For $ab\ge4$ consider both alternating continuations on $i,j$.
If $2y\le ax$, the continuation starting at $i$ changes
$(x,-y)$ to $(-x,ax-y)$, with $ax-y\ge ax/2$ and $b(ax-y)\ge2x$.
Induction gives strict reversal of both signs at every step.
The other direction has the sufficient condition $2x\le by$.

The column signs cannot reverse strictly at every step in both
directions. If they did, each row with nonzero projection to this pair
would do so strictly. Indeed its signs satisfy the weak requirements by
coherence. A zero coordinate at any position would allow a step at
that coordinate leaving the other unchanged, contradicting reversal.
The two-coordinate transformation is invertible and the two incident
steps lie on the same doubly infinite path. Now delete the first
letter of the original word, taking the matrix after that letter as
new initial matrix. The two principal coefficient matrices at the
endpoint differ in at most one row, since the first mutation of $I$
changes just that row and subsequent rows evolve independently.
Independence of columns $i,j$ leaves an unchanged row with nonzero
projection. It forces the same strict reversals from the new root.
Repeating gives this property for $I$, contrary to the row $(1,0)$.

The direction in which strict reversal fails is common to $C,A$.
If it starts at $i$, the single-row test implies $2y>ax$ and
$2y_*>bx_*$. If it starts at $j$ it gives $2x>by$ and
$2x_*>ay_*$. Either pair implies the assertions.
For $ab<4$ only $a=3,b=1$ and its dual require attention.
If $x_*=y=1$, after mutation at $i$ the two $j$ entries are
$3x-1>0$ and $1-y_*\le0$, contradicting synchronization.
\end{proof}

\subsection{Two forms of the same argument}
A pair is \emph{high} if $m_{ij}=-b_{ij}b_{ji}\ge4$, and
\emph{low} otherwise, including a missing edge. A vertex is high if
all its incident pairs are high. Partition the vertex set into three
blocks $X,M,Y$ with $M$ nonempty. Either or both outside blocks
may be empty.
All three principal matrices are TSSS. We write $X\to M\to Y$ when
all the indicated arrows are present. Use \eqref{eq:transfer} with
the middle block as principal matrix. For $x\in X$, $y\in Y$,
$i\in M$ define
\[
 r_i=\frac{[-H_{xy}]_+}{R_{xi}(S_*)_{yi}},\quad
 s_i=\frac{[-(H_*)_{xy}]_+}{(R_*)_{xi} S_{yi}},\quad
 p_i=m_{xi},\quad q_i=m_{iy},\quad m_i=\min(p_i,q_i).
\]
Put $\eta(m)=(1+\sqrt{1-4/m})/2$ for $m\ge4$.

\begin{lemma}\label{lem:glue}
In a legal matrix with $X\to M\to Y$ as above, a shortest failure
cannot begin in $M$ under either of the following hypotheses.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All entries between $M$ and the outside have absolute value
at least two, and for every $x,y$,
\[
 2[-H_{xy}]_+\le\min_i R_{xi}\min_j(S_*)_{yj},\qquad
 2[-(H_*)_{xy}]_+\le\min_i(R_*)_{xi}\min_j S_{yj}.
\]
\item The order is at most four, all pairs from $M$ to the outside
are high, and for every $x,y,i$,
\begin{equation}\label{eq:cut}
 r_i+s_i\le1,\qquad \max(r_i,s_i)\le\eta(m_i).
\end{equation}
\end{enumerate}
In particular two TSSS blocks joined by all arrows in one direction
are TSSS under the respective size conditions on the entries or products.
\end{lemma}
\begin{proof}
We argue by induction on total order, the one-vertex case being
immediate. The two-block assertion follows in the same order by
choosing the block containing the first letter as $M$. We prove the
first assertion using the two-block assertion in smaller orders.

Read the maximal initial subword on $M$. At every prefix the new
outside rows and opposite columns in \eqref{eq:transfer} are
synchronized. Their magnitudes in (i) are at least two and in (ii)
their products are at least the old product at any coordinate in the
common support of the corresponding columns. If $T=0$, the state
is legal by Lemma~\ref{lem:transfer}. At the end of the subword such
a permutation would shorten a shortest failure by deleting the
subword and relabelling the suffix. For $T\ne0$ in (i) the new
cross entries satisfy
\begin{equation}\label{eq:half}
 H'\ge RT S_*^t/2,\qquad H_*'\ge R_*T_*S^t/2,
\end{equation}
since each transfer has a positive integer entry. Thus all entries
so obtained are at least two.

For (ii), when both outside blocks are present, $|M|\le2$.
The two nonzero transfers have a common positive diagonal position.
Here are the details. For one vertex the transfer alternates between
zero and one. For two vertices order them so that the upper entry
is $a\ge0$ and the lower $-b\le0$. After deleting adjacent repetitions,
the word alternates. Write $J(a)=\left(\begin{smallmatrix}1&a\\0&1\end{smallmatrix}\right)$.
For $ab=0,1,2,3$ the polygon of Lemma~\ref{lem:polygon} below has
length $d=4,5,6,8$, respectively. Delete full polygons, relabelling
the remaining letters in the odd case. For a turn starting at $i$ with
other vertex $j$ the transfers at lengths $1$, $2$ through $d-2$,
$d-1$ are respectively $e_i e_i^t,J(a),e_j e_j^t$ and the dual
ones use $J(b)$. The following exact computation uses the defining
recurrence for every possibility. Code in the paper uses SageMath
in Python mode (\texttt{sage -python}).
\begin{Verbatim}[fontsize=\footnotesize]
for a,b,d in [(0,0,4),(1,1,5),(1,2,6),(2,1,6),(1,3,8),(3,1,8)]:
    for i in range(2):
        I = [[1,0],[0,1]]
        B = [[0,a],[-b,0]]
        G = [B, [[-1,0],[0,-1]], I]
        V = [sum(row,[]) for row in zip(*G)]
        V += [r+[0]*4 for r in I+[[-1,0],[0,-1]]]
        def pos(x): return max(x,0)
        for h in range(1,d):
            k = (i+h-1)%2
            def step(r,s):
                if k in (r,s): return -V[r][s]
                x,y = V[r][k],V[k][s]
                return V[r][s]+pos(x)*pos(y)-pos(-x)*pos(-y)
            V = [[step(r,s) for s in range(6)] for r in range(6)]
            T = [row[4:] for row in V[2:4]]
            if h in (1,d-1):
                l = i if h == 1 else 1-i
                assert T == [[int(r==s==l) for s in range(2)]
                             for r in range(2)]
            else: assert T == [[1,a],[0,1]]
\end{Verbatim}
For $ab\ge4$, starting at $1$, the first transfer is $e_1e_1^t$.
After two steps it is $J(a)$,
$C=((ab-1,b)^t,(-a,-1)^t)$ and $D=-I$.
From step three the columns to be mutated in $C,-D$ are $v_j,v_{j-2}$
for $j=2,3,\ldots$, where
\[
 v_0=e_1,\quad v_1=ae_1+e_2,\quad
 v_{j+1}=\begin{cases}b v_j-v_{j-1}&j\text{ odd},\\
 a v_j-v_{j-1}&j\text{ even}.\end{cases}
\]
This follows by the column rule since both parity subsequences satisfy
$v_{j+4}=(ab-2)v_{j+2}-v_j$ and $v_2\ge v_0,v_3\ge v_1$.
Thus they remain nonnegative and nonzero and the transfer is unchanged.
Negating and interchanging the two vertices interchanges the two
outside sets and replaces the transfer by the dual transpose with
both indices exchanged. This gives $J(a)$ also for the other start.

For any common positive diagonal index $i$, the two new entries are
at least the corresponding increments times $1-r_i,1-s_i$.
On the region \eqref{eq:cut},
\[
 (1-r_i)(1-s_i)\ge1/m_i,\qquad
 (1-r_i)^{-1}+(1-s_i)^{-1}\le m_i.
\]
Indeed increase the coordinates up to sum one and use
$\eta(m)(1-\eta(m))=1/m$. Thus the new pair points from $X$ to $Y$
and its product is at least $\max(p_i,q_i)$. This proves legality
at every prefix in both cases.

Suppose the next letter is in $X$, using negation and interchange of
the outside sets if necessary. Put $U=\{u:C_u<0\}$, where the
inequality denotes a negative column, and $V=(M\setminus U)\cup Y$.
Then $U\to X\to V$. The blocks $U,X$ are TSSS. The block $V$ is a
principal submatrix of the result of the same word on $M\cup Y$,
which is TSSS by the smaller two-block assertion if $Y\ne\varnothing$
and by hypothesis otherwise.

For $u\in U$, $v\in M\setminus U$ we need a bound only if $v\to u$.
Take a common support index $l$ from Lemma~\ref{lem:opposite}.
In (ii), for every $x\in X$,
\[
 |b'_{vx}b'_{xu}|\ge m_{lx}|A_{lv}C_{lu}|\ge2|b'_{vu}|,
 \quad
 |b'_{ux}b'_{xv}|\ge m_{lx}|A_{lu}C_{lv}|\ge2|b'_{uv}|.
\]
Both ratios are at most $1/2$. In (i) one can choose the two
occurrences of $x$ independently since each old magnitude is at least
two, giving the two required bounds on minima.

For $u\in U$, $y\in Y$ with $y\to u$, both $C_u,D_u$ are negative.
Lemma~\ref{lem:transfer} shows that the two increments dominate
$|b'_{xu}b'_{uy}|$ and $|b'_{ux}b'_{yu}|$, respectively. In (i)
\eqref{eq:half} gives $|b'_{xy}|\ge |b'_{uy}|$ and
$|b'_{yx}|\ge |b'_{yu}|$ for every $x$, which suffices.
In (ii) take a common positive diagonal index $i$ in the support
of $C_u$. Such an index exists by the displayed list of transfers,
since for a single diagonal unit the outer product bound forces the
support there. With $m'=m'_{ux}$ the two new ratios are bounded by
\[
 \frac{1}{m'(1-r_i)},\qquad\frac{1}{m'(1-s_i)}.
\]
Their sum is at most $m_i/p_i\le1$, and each is at most
$1/(p_i(1-\eta(p_i)))=\eta(p_i)$.
Both $m'$ and $m'_{xy}$ are at least $p_i$. This proves
\eqref{eq:cut} after the change of blocks.
Reading the next maximal subword with $X$ in the middle now gives
the same alternatives. Each subword consumes at least one letter,
so a shortest failure is impossible.
\end{proof}

\begin{corollary}\label{lem:thaw}
Fix a vertex $d$ whose complementary principal submatrix is TSSS.
Suppose after every word avoiding $d$ the matrix is legal, both
magnitudes on every pair incident to $d$ are at least two and,
whenever $d\to i\to j\to d$,
\[
 2|b_{ij}|\le |b_{id} b_{dj}|,\qquad
 2|b_{ji}|\le |b_{jd} b_{di}|.
\]
Then the matrix is TSSS.
\end{corollary}
\begin{proof}
Take the prefix of a shortest failure before the first $d$.
The incoming and outgoing neighbours are TSSS by restriction.
Apply Lemma~\ref{lem:glue}(i) with $M=\{d\}$ to the suffix.
\end{proof}

\begin{corollary}\label{lem:prune}
In order four a shortest failure cannot start at a high vertex $k$
satisfying \eqref{eq:cut} on each oriented triangle through $k$,
provided in the source or sink case that the complementary triple
is TSSS.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:glue}(ii) with $M=\{k\}$. If both outside sets
are nonempty, each has order at most two. Legal matrices of these
orders are TSSS by \eqref{eq:mut}.
\end{proof}

\section{Triangles and alternating words}\label{sec:triangle}

For an oriented triangle (a directed three-cycle) let $c_i$ be the
product on the pair opposite $i$. Let $p,q$ be the products of the
three absolute entries around the triangle in the two directions.
Then $pq=c_i c_j c_k$. Put
$\delta_i=c_j c_k-p-q$ and call $\delta_i<0$ a \emph{descent} at $i$.
By \eqref{eq:mut} the ratios of the two old magnitudes to their
opposing path products are $c_i/p,c_i/q$ in some order. If both
ratios are below one, the triangle remains oriented and
\begin{equation}\label{eq:tri}
 c_i'=c_i+\delta_i,\quad
 \{p',q'\}=\{p+\delta_i,q+\delta_i\},\quad
 \delta_i'=-\delta_i,\quad \delta_j'=\delta_j+(c_k-2)\delta_i.
\end{equation}
Indeed the new product is $c_jc_k(1-c_i/p)(1-c_i/q)$ and the
two cycle products are $c_jc_k(1-c_i/p),c_jc_k(1-c_i/q)$.
If both ratios exceed one the old opposite arrow survives with both
magnitudes decreased. If both are one it disappears. All remaining
cases are illegal. The last two legal cases break the cycle and are
descents.

\begin{lemma}\label{lem:triangle}
On a TSSS oriented triangle with $c_k=m\ge4$,
$\delta_i+\delta_j\ge0$. The two ratios at $i$ belong to the same
one of the intervals
\[
 (0,1-\eta(m)),\qquad[1-\eta(m),\eta(m)],\qquad(\eta(m),\infty).
\]
If both incident pairs at $i$ are high, condition \eqref{eq:cut}
there is equivalent to $\delta_i\ge0$. If in addition the opposite
pair is low, then $\delta_i>0$.
\end{lemma}
\begin{proof}
Write $A=\sqrt m$ and $\lambda+\lambda^{-1}=A$, $\lambda\ge1$.
Extend the two pairs of initial values
\[
 U_0=1,\quad U_1=q/(A c_i),\qquad V_0=c_i,\quad V_1=p/A
\]
in both directions by $X_{l+1}=A X_l-X_{l-1}$. Their products at
indices $0,1$ are $c_i,c_j$. The next terms are $(q-c_i)/c_i$
and $p-c_i$. If positive they give the new product opposite $i$,
and the new cycle products are $A U_1 V_2,A V_1 U_2$. Thus the
same rule applies successively along $iji\cdots$ and, backwards,
along $jij\cdots$. A first nonpositive term in just one sequence
would violate legality.

For a positive initial pair the forward sequence reaches a nonpositive
value precisely when $X_1/X_0<\lambda^{-1}$, and the backward sequence
does so precisely when $X_1/X_0>\lambda$. This follows from
$X_l=c\lambda^l+d\lambda^{-l}$ when $A>2$ and the arithmetic
progression when $A=2$. Thus $a=U_1/U_0,b=V_1/V_0$ lie in the same
one of the three intervals cut out by $\lambda^{-1},\lambda$, endpoints
included in the middle. Taking $1/(Aa),1/(Ab)$ proves the ratio
assertion. On the outside intervals $(1-a)(1-b)\ge0$, hence
$A(1+ab)\ge2(a+b)$. On the middle square the same inequality follows
at the four corners by $\lambda+\lambda^{-1}=A$ and then by affine
interpolation in each coordinate. Multiplying by $A c_i$ gives
$\delta_i+\delta_j\ge0$.

Now take $m$ to be the smaller incident product. The sum of the
ratios is $(p+q)/(c_j c_k)$. A sum at most one excludes the last
interval, proving the equivalence. If $c_i<4$ their product is
$c_i/(c_j c_k)<1/m$. In the last interval the product exceeds
$\eta(m)^2\ge1/m$, and in the middle interval a sum at least one
forces product at least $\eta(m)(1-\eta(m))=1/m$. In the first
interval the sum is strictly less than one. Thus $\delta_i>0$.
\end{proof}

Consequently on an all-high TSSS triangle at most one direction
is a descent. If $\delta_i\ge0$ then
$c_i\le pq/(p+q)<\min(p,q)$, and \eqref{eq:tri} gives
$\delta'_j\ge\delta_i$ for $j\ne i$ on such a triangle.

\begin{lemma}\label{lem:polygon}
Alternating on a low pair of product $m=0,1,2,3$ for respectively
$4,5,6,8$ steps restores the entire matrix, up to exchange of the
two labels for $m=1$. The identity holds for arbitrary outside
rows and columns. In a legal orbit, if the two legs of an outside
vertex to the pair are high and point the same way relative to the
vertex, they stay high throughout the polygon.
\end{lemma}
\begin{proof}
For $m=0$ the two mutations are commuting involutions, so four
alternating steps restore the matrix. On the legs each mutation
just reverses the signs at the chosen end. Otherwise, by negation, take
the first vertex to point to the second with magnitudes $a,b$,
$ab=m$. Interchange the labels after each step. On an outside row
$(X_l,-X_{l-1})$ the next first coordinate is
$a_l[X_l]_+-X_{l-1}$, with $a_l=a,b$ for even, odd $l$.
Write $X_l=\rho_l U_l$, with $\rho_l=\sqrt b,\sqrt a$ in the
same order. Then, for $c=\sqrt m=2\cos(\pi/h)$, $h=3,4,6$,
\[
 U_{l+1}=c[U_l]_+-U_{l-1}.
\]
Unless identically zero we can shift to
$U_{-1}=-v\le0,U_0=u\ge0$. Consecutive positive values satisfy
the sine recurrence and cannot persist, since the linear recurrence
takes a value to its negative after $h$ steps. After a nonpositive
term a nonnegative term follows within two steps. With
$s_l=\sin(l\pi/h)/\sin(\pi/h)$ the solution is
\[
 U_l=s_{l+1}u+s_l v\quad(0\le l<h),\qquad
 U_h=-u,\quad U_{h+1}=-v,\quad U_{h+2}=u.
\]
The odd period occurs only for $a=b=1$. Duality gives the same
formula with $a,b$ interchanged for the opposite column. The
Schur complement of the pair is unchanged. Indeed a mutation at $k$
is left and right multiplication by the identity matrices modified
in column and row $k$, respectively, with diagonal entries $-1$
and off-diagonal entries $[-b_{ik}]_+,[b_{kj}]_+$.
These are block lower and upper triangular with identity outside
diagonal blocks when the pair comes first. Elimination of the
invertible principal pair thus leaves the same outside block.
This proves full restoration.

Write $u_*,v_*$ for the corresponding dual data. Synchronization
gives matching zeros, and the leg products at phase $l$ are
$cU_l U_l^*,cU_{l-1} U_{l-1}^*$. Every nonzero $s_j$ in the
expansion is at least one. If $u,v>0$, the two phases in which the
row is strictly of one sign are $0,h$, with normalized coordinates
$(u,v)$ and $(-u,-v)$. If $uv=0$ there is no such phase. Thus
when the legs point the same way and are high, both $cuu_*$ and
$cvv_*$ are at least four and the same bound holds in every phase.
\end{proof}

For later use let $H_l$ be the sum of the three products of this
triple in phase $l$, and put $A=uu_*$, $D=vv_*$,
$J=uv_*+vu_*$. Multiplying the two sine expressions gives the
following list of $(H_l-H_0)/c$ for $1\le l<h$. The three remaining
phases have value zero.
\[
\begin{array}{c|l}
 h& (H_l-H_0)/c\\ \hline
 3&A+J,\quad D+J\\
 4&2A+cJ,\quad 2A+2D+2cJ,\quad 2D+cJ\\
 6&3A+cJ,\quad 6A+3D+3cJ,\quad 6A+6D+4cJ,\\
 &\qquad 3A+6D+3cJ,\quad 3D+cJ
\end{array}
\]
The positive values correspond exactly to the oriented triangles,
since they require consecutive positive normalized terms.
When present, their maximum occurs once or at two adjacent phases,
with strict increase and decrease on either side. In particular a TSSS triple
with a low pair can be made acyclic.

\begin{corollary}\label{lem:three}
Total sign-skew-symmetry in order three is decidable.
\end{corollary}
\begin{proof}
For a legal acyclic triple use \cite{HL}. If an oriented triple
has a low pair, inspect its polygon. Failure gives a negative
answer, and a legal path to an acyclic phase gives an affirmative
one. These alternatives suffice by Lemma~\ref{lem:polygon}.
On an all-high oriented triangle having a descent, mutation at
that descent either fails or strictly decreases the sum of the
products. In the cycle-breaking case both opposing magnitudes
decrease, and otherwise this follows from \eqref{eq:tri}.
Since the mutation is reversible, induction on this sum applies.
Finally, if there is no descent, a TSSS triple must satisfy
\eqref{eq:cut} at all three vertices by Lemma~\ref{lem:triangle}.
Conversely these tests exclude every possible first letter of
a shortest failure by Lemma~\ref{lem:glue}(ii).
\end{proof}

\section{Finite tables in order four}\label{sec:records}

We describe the finite data used in the proof of
Theorem~\ref{thm:A}. A vertex incident only to high pairs is
\emph{retained} if Corollary~\ref{lem:prune} does not exclude it.
In testing the complementary triple at a source or sink one can use
Corollary~\ref{lem:three} for individual matrices, or exhibit a word
to an acyclic triple. On TSSS matrices the retained high vertices
are exactly those with a descent by Lemma~\ref{lem:triangle}.

\subsection{Switching}
For a low pair $ij$, an outside vertex is \emph{active} if at some
position of its polygon it has a low pair with $i$ or $j$. Call $ij$
a \emph{switching pair} if both outside vertices are active, possibly
at different positions, or if their own pair is low at some position.
A state with such a pair is a \emph{switching state}. The property
belongs to the whole polygon. All polygon positions used in these
tests are checked for legality. We call a state \emph{uniform} if
it has just one low pair, say $34$, with $2\to\{3,4\}\to1\to2$
after relabelling. Neither outside vertex is then active.

\subsection{Records}
An ordinary record represents one matrix or a family of matrices
specified below. Each represented matrix must be legal. For each first
letter one can exclude it by Corollary~\ref{lem:prune}, or check the
mutation and refer the result to an ordinary record. There is one
additional rule. For a first letter incident to a low pair $ij$ with
exactly one active outside vertex $x$, where $ij$ is not switching,
one may use a \emph{triple record} on $T=\{i,j,x\}$.
Thus in the proof of existence we shall take a direct step on a
switching pair or a pair with no active vertex, and use a triple
record in the other case.

A triple record covers all terminal data obtained by words on $T$
whose final principal matrix on $T$ has a low pair. It certifies
the TSSS property of this principal matrix at entry and synchronization
of the two outside rows at all these terminals. At each terminal
an \emph{exit} means the letter outside $T$ or an internal letter
making every pair of $T$ high. For each exit one must exclude it by
Corollary~\ref{lem:prune}, refer its starting state to an ordinary
record, or check the step and refer its result. The terminal data
and tests are described in Sections~\ref{sec:triples} and~\ref{sec:dyrecords}.

These requirements suffice. In a table containing an unsafe ordinary
state choose a failure of least length over all ordinary states.
A direct step shortens it. For a triple record the first letter keeps
$ij$ low. All prefixes before the first exit have their own terminal
data covered by the record. The outside diagonal stays zero up to
and including the first potential failure, since its previous two
rows were synchronized. Hence none of these prefixes fails. At the
first exit we have consumed at least one original letter, even if
the representative word for the terminal is empty. Exclusion is
impossible for the shortest remaining suffix, and either reference
shortens the failure. This proves soundness with arbitrary cycles
of references.

\subsection{Parameters and verification}
A \emph{linear chart} starts with $A+tV$ for integral matrices $A,V$,
the entries of $V$ having greatest common divisor one. A
\emph{hyperbolic chart} starts with
\[
 P(t)=A+\rho^t V+\rho^{-t} W ,
\]
where $A$ is integral, $V,W$ are linearly independent over the reals
with real algebraic entries, and $\rho>1$ has
$\rho+\rho^{-1}=q\in\Z$. Check integrality at $0,1$. It persists
by $P(t+2)=qP(t+1)-P(t)+(2-q)A$.
In both cases fixed words and the symmetries of the introduction
may follow, with fixed sign branches on the chosen parameter range.
We restrict to finite unions of integral arithmetic rays towards
$+\infty$ and individual points, reversing the parameter for the
other end. Each chart admits polynomial recovery of $t$ in the
linear case and of $\rho^t,\rho^{-t}$ in the hyperbolic case.
Indeed undo the fixed word with its prescribed branches, then take
an integral B\'ezout combination in the first case and two independent
linear functionals in the second.

A reference may subdivide a ray into arithmetic rays and a finite
prefix. It gives the target index as an affine function on each
ray and checks integrality, range and equality. For two hyperbolic
charts one supplies positive steps $r,s$ with $\rho^r=\sigma^s$
for the two bases and compares Laurent coefficients after substitution.
A point reference supplies the index itself. Eventual signs of
univariate polynomials or Laurent polynomials and finitely many
exceptional values are decidable by isolation of real roots.
Real algebraic constants are specified by polynomials and isolating
intervals. For tail inequalities we also allow first-order statements
over the reals with algebraic constants, decidable by quantifier
elimination \cite{Tarski}. The data below reduce every infinite
test to these operations and finite arithmetic.

\section{A pencil of triangular matrices}

For the existence proof fix a connected TSSS matrix of order four
which is neither skew-symmetrizable nor mutation-equivalent to an
acyclic matrix. Write $\mathcal R$ for its orbit under mutation,
relabelling, negation and duality. These restrictions hold throughout
$\mathcal R$. Indeed mutation preserves a decomposition into
disconnected components in both directions, and skew-symmetrizability
is invariant under mutation and duality.

A cyclic order is \emph{proper} if each directed path $i\to j\to k$
on distinct vertices occurs in this cyclic order. For a linear
representative take unit upper and lower triangular matrices $U,W$
with $W-U=B$. Define $M,N,Z$ by
\[
 \det(zU-W)=z^4+(M-4)z^3+\cdots+(N-4)z+1,\qquad Z=\det B .
\]
Write $J_3$ for the nonnegative gcd of the minors of order three of
$U+W$, with value zero if they all vanish.

\begin{lemma}\label{lem:invar}
Only finitely many matrices in $\mathcal R$ have a source or sink of
degree at least two. The other matrices admit proper cyclic orders.
The quadruples $(M,N,Z,J_3)$ obtained from all proper orders in
$\mathcal R$ form a finite set.
\end{lemma}
\begin{proof}
The two elementary multipliers in Lemma~\ref{lem:polygon} have
determinants $-1$, so $Z$ is invariant. If there is a source or
sink, the other three vertices form an oriented triangle. After
negation if necessary the matrix has the form
\[
 \begin{pmatrix}
 0&u&v&w\\-U_0&0&a&-c\\-V_0&-A&0&b\\-W_0&C&-B_1&0
 \end{pmatrix}.
\]
Here and below a missing pair has both magnitudes zero. Expansion
over the three double transpositions and six four-cycles gives
\[
\begin{split}
 Z={}&uU_0 b B_1+vV_0 c C+wW_0 a A
 +A B_1 U_0 w+A W_0 cv+B_1 V_0 cu\\
 &+C U_0 bv+C V_0 aw+W_0 abu.
\end{split}
\]
When the degree is three every product is bounded by $Z$. For
degree two take $u=U_0=0$. Then
$Z=(A W_0+C V_0)(aw+cv)$ bounds the four nonzero pairs occurring
in these factors. Mutation at the second vertex replaces the two
signed magnitudes $b,B_1$ by $b-Ac,B_1-aC$. They must both be
negative, since otherwise legality fails or the matrix becomes
acyclic. Thus $bB_1<(aA)(cC)$. Each nonzero integral entry is
bounded by its pair product.

Rotation of the first vertex to the end multiplies its row and
column in $zU-W$ by $z^{-1},z$ up to simultaneous permutation.
Interchange of consecutive nonadjacent vertices is a simultaneous
permutation. At $z=-1$ these changes are integral unimodular, so
they preserve $J_3$ by the minors formula in both directions.
For a mutation put $k$ first. All out-neighbours precede all
in-neighbours by properness. Move $k$ just after its last
out-neighbour, leaving it first if there is none. With the left and
right multipliers $E,F$ of Lemma~\ref{lem:polygon}, in the new order
\[
 U'=EUF,\qquad W'=EWF .
\]
Indeed off row and column $k$ the added terms in $U,W$ are
$[-b_{ik}]_+[-b_{kj}]_+$ and $[b_{ik}]_+[b_{kj}]_+$, respectively,
in the upper and lower triangles. In $U'$ the entries $ik,kj$ are
$-[-b_{ik}]_+,-[-b_{kj}]_+$, and in $W'$ they are
$-[b_{ik}]_+,-[b_{kj}]_+$. This proves the claim and invariance
whenever the new order is proper.

For completeness the following enumeration checks the order
assertions used here. It keeps connected cyclic supports without
sources or sinks of degree at least two. A directed two-path with
an opposite arrow allows all three possible new signs. Thus every
legal transition is covered. The first search connects all proper
orders by rotations and permitted interchanges. The last test finds
a compatible representative for every retained transition. It also
checks the form \eqref{eq:normal} below in the strongly connected case.
\begin{Verbatim}[fontsize=\footnotesize]
from itertools import product, combinations, permutations
V = tuple(range(4))
E = list(combinations(V,2))
P = list(permutations(V))
def graph(s):
    a = [[0]*4 for i in V]
    for (i,j),x in zip(E,s):
        a[i][j],a[j][i] = x,-x
    return a
def good(a,p):
    return all((p.index(j)-p.index(i))%4 <
               (p.index(k)-p.index(i))%4
               for i,j,k in permutations(V,3)
               if a[i][j]>0 and a[j][k]>0)
orders = {}
for s in product((-1,0,1),repeat=6):
    a = graph(s)
    S = {0}
    for _ in range(3):
        S |= {j for i in S for j in V if a[i][j]}
    if len(S)<4: continue
    if any(all(a[p[i]][p[j]]>=0 for i,j in E) for p in P):
        continue
    ends = [r for r in a if min(r)==0 or max(r)==0]
    if any(r.count(0)<=2 for r in ends): continue
    O = {p for p in P if good(a,p)}
    assert O
    if not ends:
        assert any(all(a[i][j]>=0 for i,j in
                   [(l,m),(m,n),(m,o),(n,l),(o,l),(n,o)])
                   for l,m,n,o in O)
    L = [min(O)]
    for p in L:
        G = [p[1:]+p[:1]]
        for i in range(3):
            if not a[p[i]][p[i+1]]:
                G.append(p[:i]+(p[i+1],p[i])+p[i+2:])
        for q in G:
            if q in O and q not in L: L.append(q)
    assert set(L)==O
    orders[s] = O
assert len(orders)==114
for s,O in orders.items():
    a = graph(s)
    for k in V:
        def choices(i,j):
            b = a[i][j]
            if k in (i,j): return [-b]
            x = a[i][k]
            if x*a[k][j]<=0: return [b]
            return [-1,0,1] if b==-x else [x]
        def move(p):
            q = p[p.index(k)+1:]+p[:p.index(k)]
            l = max([0]+[i+1 for i,v in enumerate(q)
                         if a[k][v]>0])
            return q[:l]+(k,)+q[l:]
        for t in product(*(choices(i,j) for i,j in E)):
            if t in orders:
                assert any(move(p) in orders[t] for p in O)
\end{Verbatim}
Since the symmetries commute with mutation after relabelling, we
may start at a symmetric image of the initial matrix and use only
mutations. Along such a word the four integers are fixed after the
last visit to the exceptional set, or throughout if there is no visit.
There are only finitely many neighbours of the exceptional set and
finitely many initial images. This proves the lemma.
\end{proof}

For a strongly connected state we can thus use the following matrix
in a proper order, with nonnegative magnitudes. Here $B$ denotes
the magnitude opposite $b$.
\begin{equation}\label{eq:normal}
 B_0=\begin{pmatrix}
 0&a&-d&-e\\-A&0&b&c\\D&-B&0&f\\E&-C&-F&0
 \end{pmatrix}.
\end{equation}
We have $a,b,e>0$, since vertices $1,4$ need outgoing arrows
and vertex $3$ needs an incoming arrow.
Put $u=aA,r=bB,s=cC,v=dD,L=eE,t=fF$ and $H=u+r+s+v+L+t$.
The coefficient of $z^3$ in the pencil is $-\tr(U^{-1}W)$ and
that of $z$ is $-\tr(W^{-1}U)$. Expanding the inverses by the
finite geometric series and the determinant by permutations gives
\begin{equation}\label{eq:MNZ}
\begin{aligned}
 M&=H+Cbf-Dab-Eabf-Eac+Edf,\\
 N&=H+BFc-ABFe-ABd-ACe+DFe,\\
 Z&=ACdf+AFaf+BEbe-BEcd-CDbe+CDcd\\
  &\hspace{2em}{}+DFac-ABFe-Eabf .
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:pendant}
Suppose a vertex $p$ has only one neighbour $a$. Write $i,j$ for
the other vertices. The pendant states in $\mathcal R$ are covered
by finitely many two-sided alternating orbits on $i,j$, allowing a
flip of $p$. Each phase of a two-step orbit is a hyperbolic chart.
Only finitely many pendant states admit a retained high vertex.
\end{lemma}
\begin{proof}
The triangle on $a,i,j$ is oriented. Put $n=m_{pa},e=m_{ij}$,
$J=m_{ai},L=m_{aj},H=J+L$ and write $P,Q$ for its cycle products.
In a determinant term moving $p$ it must exchange with $a$.
This gives $Z=ne$ and
\[
 \{M-n,N-n\}=\{K_1,K_2\}=\{H+e-P,H+e-Q\}.
\]
Indeed the exchange contributes $nz$ times the two-vertex pencil
determinant, whose leading and constant terms are $z^2,1$.
Thus $n,e,K_1,K_2$ have finite range. Alternation on $i,j$ keeps
the triangle oriented, since breaking it makes the whole graph
acyclic. By Lemma~\ref{lem:polygon} we have $e\ge4$. For $e=4$ the
two arithmetic progressions in Lemma~\ref{lem:triangle} are positive
in both directions and therefore constant. This gives $P=Q$, so
the tree ratios symmetrize the triangle and extend over the pendant
edge, a contradiction.

For $e>4$ each two-step sequence of signed leg entries satisfies
$X_{l+2}=(e-2)X_{l+1}-X_l$. Indeed in alternating order the two
successive positive magnitudes on either row obey
$X_{k+1}=a_k X_k-X_{k-1}$, where the alternating coefficients
multiply to $e$. Eliminating the intermediate term gives the formula.
Each nonzero positive integral sequence has both exponential
coefficients positive, since a missing term gives convergence to zero
at one end. The larger root $\rho$ of $z^2-(e-2)z+1$ is a quadratic
unit, and the two coefficient vectors of the changing entries lie
in distinct eigenspaces of the two-step map. They are independent.
Hence $J,L$ grow at both ends.

At a minimum of $H$ on a full alternating orbit both adjacent
steps have nonnegative increment. By \eqref{eq:tri},
\[
 eJ,eL\ge 2H+2e-K_1-K_2,\qquad
 eJL=(H+e-K_1)(H+e-K_2).
\]
If these minima were unbounded, a limit $x$ of $J/H$ would satisfy
$x(1-x)=1/e$ and $\min(x,1-x)\ge2/e$. But the smaller root is
$2/(e(1+\sqrt{1-4/e}))<2/e$. Hence there are finitely many
minima and phases. Finally only $a$ can be high, and
$\delta_a=JL-P-Q>0$ for large $H$ by the same product identity.
\end{proof}

\section{Switching pairs}\label{sec:switch}

We work in the orbit $\mathcal R$ of Lemma~\ref{lem:invar}.
A bounded set of integral matrices is finite. The same holds for
its images under a bounded number of mutations and changes of
labels. Throughout this section and the next we may therefore set
aside a finite set and its neighbours at bounded distance. In
particular a source or sink of degree at least two gives only
finitely many exceptions. A source or sink of degree one gives
the pendant case of Lemma~\ref{lem:pendant}. In the remaining
case the graph is strongly connected. Indeed, if it contains a
directed triangle, the remaining vertex has both an incoming and
an outgoing edge, and otherwise it contains a directed quadrilateral.

\begin{proposition}\label{prop:switch}
The switching states in $\mathcal R$ are covered by a finite set
and finitely many linear and hyperbolic charts. Each hyperbolic
chart is obtained by a fixed word and symmetries from one phase
of a two-vertex orbit at a pendant state in $\mathcal R$.
\end{proposition}

We use the order and entries in \eqref{eq:normal}. Capital and
lower-case letters on an edge are simultaneously zero or
simultaneously positive, except where we explicitly use signed
entries. Write $u,r,s,v,L,t$ for the products on
$12,23,24,13,14,34$, respectively. In a strongly connected graph
$u,r,L>0$. We use \eqref{eq:MNZ}, fixing $M,N,Z,J_3$ after passing
to a subsequence. In arguments by contradiction we start with
pairwise distinct matrices, take each nonnegative integral
entry constant or tending to infinity, and pass to convergent
subsequences for bounded ratios. We write $x\asymp y$ for
positive quantities whose ratio and reciprocal ratio are bounded.
A fixed positive diagonal similarity commutes with mutation, and
preserves $M,N,Z$. We apply it only with finitely many possible
diagonals. Nonzero absolute entries then have a uniform positive
lower bound.

\subsection{The two outside vertices}

\begin{lemma}\label{lem:oct}
Apart from finitely many switching states and the polygons meeting
a pendant state, a switching polygon contains a state with two
disjoint low pairs or three low pairs incident with one vertex.
\end{lemma}

\begin{proof}
Only the case of two active outside vertices needs proof. For a
zero pair the absolute values on incident edges are unchanged
along the polygon, so assume its product is $m>0$. Put
$\sqrt m=2\cos(\pi/h)$ and use the normalized row
$(U_i,-U_{i-1})$ of Lemma~\ref{lem:polygon}, with
$U_0=\xi$, $U_{-1}=-\eta$, $\xi,\eta\ge0$.
The corresponding products at time zero are
$\sqrt m\,\xi\xi^*$ and $\sqrt m\,\eta\eta^*$, where the star
denotes the dual row. The positive sine coefficients are at
least one. Thus activity requires one of these two products
to be low. For the first product the phases $h,h+1,0,1$
have a low coordinate, alternately first and second.
For the second the same assertion holds one phase earlier.
If a row vanishes, both its coordinates are always low.
Whenever two such sets of phases meet we obtain one of the
conclusions of the lemma. The only remaining possibility is
$h=6$, with complementary sets of four phases, and exactly one
low initial coordinate for each row.

Suppose infinitely many distinct matrices remain. In the
nonnegative phases of the two rows at least one high product
tends to infinity. Otherwise, taking the first row in its
nonnegative phase, only the edge between the outside vertices
can be unbounded. In the order described below \eqref{eq:MNZ}
gives $b(B-R)=O(1)$ and $B(b-S)=O(1)$ for its entries $b,B$
and fixed $R,S$. If $B\to\infty$, then $b$ tends to zero,
contrary to $b\ge1$, and similarly for $b\to\infty$.
Choose the first row with unbounded
product. By moving six steps, negating and interchanging the
two indices if necessary, we may put its low coordinate first.
Label the pair $4,1$ and the outside vertices $3,2$ in this
order. Thus $L=3$, $t$ is low, $v\to\infty$.
The nonnegative phase for vertex 2 is four or five steps
ahead. Its current row is $(c,-A)$, and $2\to3$ since otherwise
3 is a source. This gives \eqref{eq:normal}. The unnormalized
initial entries $p,q$ at vertex 2 give the following values by
the alternating recurrence, with the dual entries obtained by
interchanging cases of letters and starring $p,q$.
\[
\begin{array}{c|ccc}
\text{steps already taken}&c&A&\text{high product}\\ \hline
4&p+eq&Ep+2q&qq^*\\
3&ep+2q&2p+Eq&pp^*
\end{array}
\]
Consequently $u\ge16$ and the ratios $j=C/(Ea)$ and $k=c/(eA)$
both belong to $[1/3,1/2]$ in the first row and $[1/2,2/3]$
in the second. In the latter case $2/3-k=p/(3A)$.
Put
\[
 R=aD+(Ea-C)f,\quad S=Ad+(eA-c)F,\quad
 x=\frac b{Ad},\quad y=\frac B{aD},\quad z=\frac{eF}d,\quad w=\frac{Ef}D.
\]
Grouping \eqref{eq:MNZ} by $b,B$ gives
\begin{align*}
 M&=3+t+v+Edf+u+s-Eac-b(R-B),\\
 N&=3+t+v+eDF+u+s-eAC-B(S-b),\\
 Z/(3uv)&=(x-k)(y-j)+(k-y)z/3+(j-x)w/3+zw/9 .
\end{align*}
Here $u+s-Eac=u(1-3k(1-j))\ge0$, and likewise for
$u+s-eAC$. Hence eventually $0<B<R$, $0<b<S$.
If $u\to\infty$, then $RS\asymp uv$. Division by $RS$
gives $(b/S)(1-B/R),(B/R)(1-b/S)\to0$. The two ratios tend
either both to zero or both to one. In the first case the
limit of $Z/(3uv)$ is at least the limit of $jk$.
In the second substitute $x=1+(1-k)z$, $y=1+(1-j)w$ in
the limit. The result is
\[
 ((1-j)+(2/3-j)z)((1-k)+(2/3-k)w)>0 .
\]
Both contradict boundedness of $Z$.

We may thus fix $u$ and $a,A,c,C,e,E,f,F$. By duality let
$D\to\infty$, so $w\to0$. Write $\epsilon=1/u\le1/16$ and
use the same letters for the limiting ratios. Division by
$uv$ gives
\[
 x(1-y)=\epsilon,\quad y(1+(1-k)z-x)=(1+z)\epsilon,\quad
 (x-k)(y-j)+(k-y)z/3=0 .
\]
If $y<1/2$, then $x\le1/8$ and
$y\le3\epsilon<1/3$, contradicting the last equation.
Otherwise $x\ge1-2\epsilon\ge7/8$ and
$y\ge1-8\epsilon/7$. Substituting
$x-k=(1+z)(1-k-\epsilon/y)$ in the last equation gives
a positive constant term and coefficient of $z$ equal to
\[
 (1-k)(2/3-j)-(1-y)(2/3-k)-\epsilon(1-j/y).
\]
For the first row of the table this is at least
$1/12-(8/21+2/3)/16>0$. For the second,
$u(2/3-j)=Ap^*/3\ge8/3$, giving the lower bound
$\epsilon(8/9-8/42-1/2)>0$. This proves the lemma.
\end{proof}

\subsection{Two disjoint low pairs}

\begin{lemma}\label{lem:matching}
There are only finitely many strongly connected states of
$\mathcal R$ in the following three cases.
\begin{enumerate}
\item $u,t$ are low.
\item $r,L$ are low.
\item $v,s$ are low and $u,r,L,t$ are high.
\end{enumerate}
\end{lemma}

\begin{proof}
In the first two cases balance the two low pairs by diagonal
similarity, leaving zero pairs unchanged. Set
$D_g(X,Y)=X_1Y_1+X_2Y_2-gX_2Y_1$. Use the following vectors.
\[
\begin{array}{c|cc|cccc}
 &g&h&P&P_*&Q&Q_*\\ \hline
1&a&f&(d,b)&(D,B)&(e,c)&(E,C)\\
2&b&e&(-c,f)&(-C,F)&(A,D)&(a,d)
\end{array}
\]
Then
\begin{align*}
 M&=g^2+h^2+D_g(P,P_*)+D_g(Q,Q_*)+hD_g(P,Q_*),\\
 N&=g^2+h^2+D_g(P_*,P)+D_g(Q_*,Q)+hD_g(P_*,Q),\\
 Z&=g^2h^2+\det(P,Q)\det(P_*,Q_*)+
 gh\big(\det(P,Q_*)+\det(P_*,Q)\big).
\end{align*}
Take $g=2\cos(\pi/k)$, $k=2,3,4,6$,
$s_i=\sin(i\pi/k)/\sin(\pi/k)$ and $V_i=(s_i,s_{i+1})$.
In the first quadrant each pair of corresponding vectors lies
in a common sector spanned by $V_i,V_{i+1}$,
$0\le i\le k-2$, and the two supports in that basis agree.
Indeed by Lemma~\ref{lem:polygon} the two absolute coordinates
of an alternating row of opposite signs are
$\xi(s_{j+1},s_j)+\eta(s_j,s_{j-1})$ with $\xi,\eta\ge0$,
and the dual has the same zeros among $\xi,\eta$. Use
$s_{k-i}=s_i$ and allow interchanging the two coordinates.
This also covers boundary rays. For $g=0$ the claim just says
that the two supports agree. In case 2, $P,P_*$ use the sector
$[V_{-1},V_0]$. All nonzero coefficients are bounded below
by a positive constant. In fact $\det(V_i,V_{i+1})=-1$,
$s_i$ is integral for odd $i$ and an integer multiple of $g$
for even $i$, and for $g>0$ the two coordinate scalings have
ratio a rational multiple of $g$. Thus the differences in
the inverse basis are fixed real multiples of integers.

We have $D_g(V_i,V_j)=s_{i+1-j}$ and
$\det(V_i,V_j)=s_{i-j}$. In each sector the diagonal
coefficients of $D_g$ are one and the others nonnegative.
Let $p,q$ index the two sectors and write the coefficient pairs
of $P,P_*,Q,Q_*$ in their own bases as
$(A_1,B_1),(C_1,D_1),(E_1,F_1),(G_1,H_1)$. Put
$K=A_1C_1+B_1D_1+E_1G_1+F_1H_1$. Bounded $K$ suffices by
the common supports. This follows at once if a vector is zero,
$h=0$, or $q\le p$, since the mixed terms are then nonnegative.
For $q=p+1$ those terms before multiplication by $h$ are
$B_1G_1-A_1H_1$ and $D_1E_1-C_1F_1$. Thus
\[
 \max(M,N)\ge K-h\sqrt{A_1C_1F_1H_1}\ge(1-h/2)K .
\]
For $2\le q-p\le k-2$, every determinant between the two
sectors has constant sign and absolute value comparable with
the product of the coefficient sums. Let $I,J$ be these
products for $(P,Q_*)$ and $(P_*,Q)$. If $K\to\infty$, the
mixed terms in both $M,N$ must be unbounded, so $I,J\to\infty$.
Then $Z\ge IJ-O(I+J+1)$, a contradiction.

Only case 2 with $g,h>0$, $p=-1$, $q=k-2$ remains. Here
$a\ge bd$, $A\ge bD$. If $c=0$, use $p=0$ instead.
Negation with reordering $2,1,4,3$ interchanges the two
low pairs. Applying the preceding argument again we may assume
$c,d>0$ and $a\ge eC$, $A\ge ec$. If $f=0$, mutation at 3
and reordering $2,4,1,3$ give the same weak order with
$r',L'=L,r$ and $c'=0$. Indeed the changed entries of
pair 12 have magnitudes $a-bd,A-bD$, with simultaneous
vanishing by legality. Substitution in \eqref{eq:MNZ}
preserves $M,N,Z$. The preceding case bounds the image and
hence the original state.

For $f>0$ put
\[
 \alpha=bd/a,\quad\beta=bD/A,\quad\gamma=eC/a,\quad
 \delta=ec/A,\quad \rho=bef/A,\quad \sigma=beF/a .
\]
The first four ratios are at most one. Since
$v/u=\alpha\beta/r$, $s/u=\gamma\delta/L$,
$t/u=\rho\sigma/(rL)$, \eqref{eq:MNZ} becomes
\begin{align*}
 M/u&=H/u-\beta-\delta-\rho(1-\gamma/L-\alpha/r),\\
 N/u&=H/u-\alpha-\gamma-\sigma(1-\delta/L-\beta/r),\\
 Z/u&=rL/u+\frac{u}{rL}(\rho+\beta\delta)(\sigma+\alpha\gamma)
      -\alpha\delta-\beta\gamma-\rho-\sigma .
\end{align*}
Bounded $u$ bounds all entries except $f,F$. The terms
involving them in $M,N$ are $fF+O(f)$ and $fF+O(F)$
respectively, bounding both. Let $u\to\infty$. If
$\rho\ge\sigma$ with $\rho$ bounded below, the last identity
gives $u(\sigma+\alpha\gamma)=O(1)$. Thus $AF$ is bounded
and $\beta,\delta$ are bounded below. The second identity
forces the limits of $\alpha,\gamma$ to sum to at least one
and their product tends to zero. But then
$H/u\ge1+\alpha\beta/r+\gamma\delta/L$ has limit strictly
greater than one, a contradiction. Duality covers
$\sigma\ge\rho$. Thus $\rho,\sigma\to0$, and the last identity
gives $\alpha\beta\gamma\delta\to0$ and
$1\le t\le\alpha\delta+\beta\gamma+o(1)$. One product tends
to one and the other to zero. In the first case the discarded
positive term $u\rho\alpha\gamma/(rL)=\alpha Cf/b$ is bounded
below, and in the second so is $u\sigma\beta\delta/(rL)=\beta cF/b$.
Both are impossible.

\smallskip
\indent\emph{The diagonal pairs.}
For case 3 balance $d=D,c=C$ and put
\[
 x=\frac d{ab},\quad y=\frac d{AB},\quad z=\frac c{aE},\quad
 w=\frac c{Ae},\quad P=afbE,\quad Q=AFBe.
\]
Put $(X,Y,V,W)=(rx,ry,Lz,Lw)$. Then
\begin{align}
 M&=H-u(Y+W)-P(1-x-z),\qquad
 N=H-u(X+V)-Q(1-y-w),\notag\\
 Z&=ut+rL-u(XW+YV)-P-Q+uxzP+uywQ+c^2d^2.\label{eq:diagm}
\end{align}
For $m=\min(u,r)$, Lemma~\ref{lem:triangle} (or $x=y=0$ if $d=0$) gives
$x+y<1$ and $x,y\le \eta(m)$. In fact
\begin{equation}\label{eq:diagbounds}
 x,y<1-1/u-1/r,\quad (1-x)(1-y)>1/m,\quad
 (1-x)^{-1}+(1-y)^{-1}<m .
\end{equation}
For $m=4$ both are strictly below $1/2$ by the common interval
condition. For $m\ge5$ they are either below $1-\eta(m)$ or both
in $[1-\eta(m),\eta(m)]$. In the latter case $xy\le3/(ur)$ gives
$x,y\le3\eta(m)/\max(u,r)<3/5$. Increasing the two entries up
to sum one with upper bound $\eta(m)$ gives the remaining strict
inequalities. The two interval bounds also give $x,y\to0$
as $m\to\infty$. The same estimates hold for $z,w$ with $r$
replaced by $L$. If $u/r\to\infty$, then $X,Y<1$ eventually,
since $XY=d^2r/u\to0$ and $X=dB/a$, $Y=db/A$ are on the same
side of one by mutation at 3. For $r/u\to\infty$ the analogous
comparison gives $ux,uy<1$. We use both comparisons also for
$z,w$.

Suppose the states unbounded. Then $H=O(P),O(Q)$ by
\eqref{eq:diagm}, since $uY/P=d/(fE)$, $uW/P=c/(fb)$ are
bounded and likewise on the dual side. Thus at least two
products diverge, as $PQ=utrL$. Both $1-x-z$ and $1-y-w$
have strictly positive limits. Indeed if $u$ diverges each
ratio has limit at most $1/4$, using \eqref{eq:diagbounds}
when both legs diverge and the one-step comparison otherwise.
If $u$ is fixed and $r,L$ diverge, each limit is at most $1/u$.
If only one of $r,L$ diverges the other pair has fixed ratios
below $1-1/u$ by \eqref{eq:diagbounds}. Hence $P,Q=O(H)$ and
$H^2\asymp utrL$. If at least three products diverge the largest
dominates the second largest by a factor tending to infinity,
as seen by dividing this comparison by their product. If just
two diverge they are comparable.

First suppose at least three diverge.
\begin{itemize}
\item If $u$ is largest then $H/u\to1$, $X,Y,V,W<1$ and
$x+z,y+w\le1/4+o(1)$ since at least one of $r,L$ diverges.
Thus $(P+Q)/u\le4(2-X-Y-V-W)/3+o(1)$. As
$XW+YV\le X+Y+V+W$, we get $Z/u\ge4-8/3-o(1)$.
\item If $t$ is largest and $u\to\infty$, then $ut$ dominates
$P+Q$ and $u(XW+YV)/(ut)=(rL/t)(xw+yz)\to0$ since
$t\asymp urL$. If $u$ is fixed, $r,L\to\infty$ and
$x,y,z,w\le1/u+o(1)$ with $xy,zw\to0$. Thus
$u(xw+yz)\le1/u+o(1)$. The bound
\[
 (P+Q)/t\le(1-x-z)^{-1}+(1-y-w)^{-1}+o(1)\le3+o(1)
\]
follows by convexity since the limiting sum of the four ratios
is at most $2/u$. In both cases $Z\to\infty$.
\item If $r$ is largest then $ux,uy<1$ and $u(xw+yz)\le w+z$
with limiting sum below one. For $L\to\infty$, $rL$ therefore
dominates the negative terms after subtraction of $u(XW+YV)$.
For fixed $L$, $u\to\infty$, $z+w\le1/L+o(1)$ since $zw\to0$,
and $x,y\to0$. Thus $Z/r\ge L-1-8/3-o(1)$.
Negation and reordering $2,1,4,3$ cover largest $L$.
\end{itemize}
Each lower bound contradicts boundedness.

If just $u,t$ diverge, $ut$ dominates since $X,Y,V,W<1$.
If just $r,L$ diverge, $u(xw+yz)\le1/u+o(1)$ and $rL$
dominates $P+Q$. If $u,r$ diverge, then $V,W<1$,
$x,y\to0$, $z,w\le1/L+o(1)$ and $P,Q\le(4/3+o(1))H$.
Eliminating $P+Q$ gives
\[
 Z\ge ut+rL-2H+u[X(1-W)+Y(1-V)+V+W]-P(x+z)-Q(y+w)+O(1).
\]
Here $ut+rL\ge4H-O(1)$, so the right side diverges. The case
$u,L$ follows by reversal.

Finally suppose $r,t$ diverge and $u,L$ are fixed. By duality
assume $y\to0$, put $p=\lim ux\in[0,1]$,
$D_0=1-z$, $E_0=1-w$. Substitution for $P,Q$ in \eqref{eq:diagm}
gives
\begin{align*}
 Z={}&t(u-J(p)-1/E_0)\\
 &+r(L(1-pw)-J(p)-(1-p)/E_0)+o(r+t),&
 J(p)&=\frac{1-pz}{1-z-p/u}.
\end{align*}
The denominator is positive by \eqref{eq:diagbounds}. Both
coefficients are positive at zero by that same bound for
$z,w$. If $J$ is nonincreasing this suffices, since
$LE_0>1/D_0$ gives positivity for the second coefficient also
at one on replacing $J$ by $J(0)$. Otherwise $J$ is convex
and $z(1-z)<1/u$. As $z\le \eta(u)$, $z<1-\eta(u)$,
so $J(1)<1/\eta(u)$. Consequently
$J(1)+1/E_0<1/\eta(u)+1/(1-\eta(u))=u$.
Also $LE_0\ge1/\eta(u)$ by $E_0\ge1-\eta(\min(u,L))$.
This proves positivity by the endpoint bounds and yields the
last contradiction, including $L,t$ by reversal.
\end{proof}
\subsection{At least four low pairs}

\begin{lemma}\label{lem:fourlow}
Up to finitely many exceptions the strongly connected states with
at least four low pairs lie on finitely many rational affine lines.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:matching} we may assume that $v,s$ are low
and exactly one of each of $u,t$ and $r,L$ is high. Negation
and reordering $2,1,4,3$ allow us to take $r$ high.
If $t=0$, interchanging 3 and 4 gives low $r,L$ in the new order.
Thus either $u,r$ or $r,t$ are high and $t>0$.

Write $(p,P,q,Q)$ for $(a,A,b,B)$ or $(b,B,f,F)$ respectively.
Fix the other entries. The terms depending on these four variables
in $M,N,Z$ are
\begin{align*}
 &pP+qQ-gpq-kp+\ell q,\\
 &pP+qQ-hPQ-KP+\ell_*Q,\\
 &T pP+m qQ-g_0 p q-h_0 P Q+k_1 p+k_2 q+k_3 P+k_4 Q ,
\end{align*}
with coefficients
\[
\begin{array}{c|cc}
 &u,r&r,t\\ \hline
g,h&D+Ef,\ d+eF&aE-C,\ Ae-c\\
k,\ell,K,\ell_*&Ec,\ Cf,\ Ce,\ Fc&Da,\ Ed,\ Ad,\ De\\
T,m,g_0,h_0&fF,\ eE,\ Ef,\ Fe&eE,\ aA,\ Ea,\ Ae\\
k_1,k_2,k_3,k_4&DFc,\ -CDe,\ Cdf,\ -Ecd&
-CDe,\ ACd,\ -Ecd,\ Dac
\end{array}
\]
The bound $pP+qQ=O(pq)$ gives $P=O(q)$ and $Q=O(p)$.
The bound $pP+qQ=O(PQ)$ gives the reverse bounds, so
$p\asymp Q$ and $P\asymp q$. For an unbounded sequence either
all four diverge, or, by duality, just $p,Q$ diverge.
In the first case $g,h>0$. Dividing by $qQ$ and taking limits,
$z=\lim pP/(qQ)>0$ satisfies
\[
 (1+z)^2=ghz,\qquad Tz+m=(1+z)(g_0/g+h_0/h).
\]
In the second case fix $P,q$. Division by $p$ gives
\[
 \lim Q/p=\frac{gq+k-P}q=\frac P{hP-\ell_*-q}>0,\quad
 q(TP-g_0q+k_1)+(gq+k-P)(mq-h_0P+k_4)=0 .
\]
In particular $h>0$. The two polynomials in $P$ to test are
\[
 (gq+k-P)(hP-\ell_*-q)-Pq,\quad
 q(TP-g_0q+k_1)+(gq+k-P)(mq-h_0P+k_4).
\]
For coefficients $(a',b',c')$, $(d',e',f')$ in descending
order their resultant is
$(a'f'-c'd')^2-(a'e'-b'd')(b'f'-c'e')$, of degree at most
four in $q$. For the first case and for identically zero
resultant in the second case the only possible low entries are
\[
\begin{array}{c|l}
 u,r&e=E=f=F=d=D=1,\quad\text{or}\quad eE=fF=2,\ d=D=0\\
 r,t&aA=eE=2,\ c=C=0,\quad\text{or}\quad
 aA=eE=3,\ a=e,\ c=C=1 .
\end{array}
\]
For nonzero resultant the additional possibilities are
\[
\begin{array}{c|l}
u,r&f=F=1,\ eE=3,\ d=D=0,\ cC>0,\ (P,q)=(Ec,c)\\
r,t&aA=3,\ e=E=1,\ c=C=0,\ dD>0,\ (P,q)=(aD,D).
\end{array}
\]
Here is a complete check in SageMath's Python mode,
with \texttt{l} denoting $\ell_*$.
In the first column of the coefficient table the code uses
$a,A$ for $f,F$. It tests $5^2\,6^2$ choices in each column.
If the resultant has nonzero value $v$ at $j$, each integral
root $q$ has $q-j$ dividing $v$. The three counts are
$(30,30,10)$ and $(36,36,10)$, respectively, for the
all-diverging test, the zero resultant and the additional solutions.
\begin{Verbatim}[fontsize=\footnotesize]
from itertools import product
from fractions import Fraction as frac
from math import isqrt
S = [(1,1),(2,1),(1,2),(3,1),(1,3)]
T = S + [(0,0)]
for i in (0,1):
    n = [0,0,0]
    for (a,A),(e,E),(c,C),(d,D) in product(S,S,T,T):
        if i == 0:
            g,h,k,l = D+E*a,d+e*A,E*c,A*c
            t,m,g0,h0 = a*A,e*E,E*a,e*A
            u,w = D*A*c,-E*c*d
            ok = a*A==e*E==2 and d==0
            ok |= a==A==e==E==d==D==1
        else:
            g,h,k,l = a*E-C,A*e-c,D*a,D*e
            t,m,g0,h0 = e*E,a*A,a*E,A*e
            u,w = -C*D*e,D*a*c
            ok = a*A==e*E==2 and c==0
            ok |= a*A==e*E==3 and a==e and c==C==1
        if min(g,h)>0 and g*h>=4:
            z = frac(g0,g)+frac(h0,h)
            yes = (t==m==z)
            if t!=z:
                r = (z-m)/(t-z)
                yes = (r>0 and (1+r)**2==g*h*r)
            if yes:
                assert ok
                n[0] += 1
        if h<=0:
            continue
        def res(q):
            b = h*(g*q+k)+l
            v = -(g*q+k)*(l+q)
            j = (t-m)*q-w-(g*q+k)*h0
            f = q*(u-g0*q)+(g*q+k)*(m*q+w)
            return (h*f+v*h0)**2+(h*j+b*h0)*(b*f-v*j)
        R = [(j,res(j)) for j in range(5) if res(j)]
        if not R:
            assert ok
            n[1] += 1
            continue
        j,v = R[0]
        for e0 in range(1,isqrt(abs(v))+1):
            if v % e0: continue
            for b in {e0,abs(v)//e0}:
                for q in (j+b,j-b):
                    if q<=0 or res(q): continue
                    for P in range(1,g*q+k):
                        r = g*q+k-P
                        if r*(h*P-l-q)!=P*q: continue
                        if q*(t*P-g0*q+u)+r*(m*q-h0*P+w): continue
                        n[2] += 1
                        if i==0:
                            assert a==A==1 and e*E==3 and d==0 and c>0
                            assert (P,q,r)==(E*c,c,E*c)
                        else:
                            assert a*A==3 and e==E==1 and c==0 and d>0
                            assert (P,q,r)==(a*D,D,a*D)
    print(i,n)
\end{Verbatim}
For the additional possibilities $M$ fixes
$qQ-(gq+k-P)p$, giving a line. For the first table rotate
$2,3,4,1$ in its second row. The high pairs are now $u,r$
in both rows, allowing $d,D=-1$ in the rotated order.
By diagonal similarity with diagonal $(1/e,1,1/f,1)$ the
low entries have the form
\[
 e=f=1,\qquad E=F=j\in\{1,2,3\},\qquad d=D=2-j .
\]
Indeed $e=f$ before scaling whenever $d\ne0$.
With $x=a-B-C,\ y=A-b-jc$, substitution gives
\begin{align*}
 M&=4+cC+By+Cy-bx+xy,\\
 N&=4+cC-By+bx+jcx+xy,\qquad Z=(2C+jx)(2c+y).
\end{align*}
Hence $xy$ and $Cy+jcx$ are fixed, since the determinant
of the two equations from $M+N,Z$ is $4-j$ up to sign.
For $cC>0$ there are finitely many $(x,y)$, and the same holds
for $xy\ne0$ by bounded denominators. If $c=C=0$ and
$x=0\ne y$, then $By$ is fixed and nonzero, again giving
finitely many choices. The case $y=0\ne x$ is dual.
For each nonzero $(x,y)$ the fixed value of $By-bx$ and the
two defining equations give a rational line. For $x=y=0$
the cofactor expansion gives
\[
 \adj(U+W)=-(2Bb+Bcj+Cb+2Cc+2j-8)
 (1,0,-1,-j)^t(1,0,-1,-1).
\]
Indeed the column and row shown are null vectors and the
$(1,1)$ cofactor is the displayed scalar. If the rank is
less than three all cofactors vanish. Undoing the fixed rational
similarity gives an integral matrix on a fixed rational line
through zero. Its entries have gcd $J_3$, so only finitely
many values occur. This bounds $Bb$, hence all entries.
\end{proof}

\subsection{Three low pairs forming a path}

\begin{lemma}\label{lem:lowpath}
Apart from finitely many states, three low pairs forming a
spanning path can be brought in at most three mutations to
a low star, at least four low pairs, or a pendant state.
Here a low star means that the three pairs at a vertex are low.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:matching} the low pairs may be taken to be
$v,s$ and one of $t,u,r,L$. Reversal and reordering $2,1,4,3$
reduce $L$ to $r$. For $t=0$ interchange 3 and 4 and use that
lemma again. Denote the middle product of the path by $m$.
If $m=1$, the following words give a low star. The entries
listed are in the final matrix, the letters on the right
in the original one.
\[
\begin{array}{c|c|c|l}
m&\text{word}&\text{centre}&\text{entries}\\ \hline
t&34&3& b_{13}=d,\ b_{23}=c\\
u&12&1& b_{13}=d,\ b_{14}=c\\
r&23&2& b_{12}=-d,\ b_{24}=-c
\end{array}
\]
The first steps respectively give $b_{24}=c+b$,
$(b_{23},b_{24})=(b-d,c-e)$ with signs $+,-$, and
$b_{13}=a-d>0$. The signs follow by legality and comparison
of the two products in each cancellation. Apply the same
calculation to the dual.

Let $m=2,3$. The two high pairs incident to the middle pair
are disjoint. Call them the side pairs. At least two products
diverge on any unbounded subsequence, since for just one variable
pair $z,z'$ the terms in $M,N$ are $zz'+O(z),zz'+O(z')$,
possibly interchanged.

\smallskip
\indent\emph{One fixed side pair.}
Rotate the vertex outside the middle and fixed side pairs to
the last place. Reversing the first three and negating if
necessary, the first three vertices and the two outside rows
in the new notation are
\[
 P=\begin{pmatrix}0&a&-d\\-A&0&b\\D&-B&0\end{pmatrix},
 \qquad X=(E,-C,-F),\qquad X_*=(e,-c,-f).
\]
Indeed the middle and fixed side pairs are successive sides
of the oriented quadrilateral. Here $aA=m$, $bB=r\ge4$,
$dD=v\le3$, with $a,A,b,B>0$. The entries $d,D$ and $c,C$
are signed, fixed and may vanish. Both $eE,fF\to\infty$,
with positive entries. Form the unit triangular matrices
$W-U=P$ and $L_0(z)=zU-W$. By expansion of the bordered
determinant the four-vertex polynomial is
\[
 (z-1)\det L_0(z)+zX\adj(L_0(z))X_*^t .
\]
The cubic determinant is $z^3+\alpha z^2-\beta z-1$ with
$\alpha=m+r+v-abD-3$, $\beta=m+r+v-ABd-3$.

If the three roots are distinct, divide $X,X_*$ by $E+F,e+f$
respectively and pass to limits. At each root the pairing
with the rank-one adjugate vanishes, since the product of
the divisors diverges. One side thus annihilates the adjugate
at two roots. Duality replaces $L_0(z)$ by $-L_0(z)^t/z$
at $1/z$, so take this side to be the limiting row $X_0$.
It kills two eigenvectors of $U^{-1}W$, and hence is a left
eigenvector for the remaining eigenvalue $\lambda$. Write
$X_0=K U$, $KW=\lambda X_0$, $K=(k_1,k_2,k_3)$.
If $E+F$ is bounded, the row is rational. Otherwise its middle
entry is zero, so $k_2=ak_1=Bk_3$, $k_1\ne0$, and
$\lambda=1-m+aD/B$. In either case $\lambda$ is rational
and thus $\pm1$. For $\lambda=1$ the second component yields
$ak_1=Bk_3$ and $k_1,k_3$ are the first and last entries
of $X_0$, of opposite weak signs and not both zero.
For $\lambda=-1$ one needs $\alpha+\beta=2$.

To check this last possibility, the polygon on the middle
pair has an acyclic phase by Lemma~\ref{lem:polygon}.
For a directed triangle the two quantities obtained by
subtracting its cycle products from the sum of the pair
products become in an acyclic phase that sum plus the two
cycle products (zero for a path), as an unordered pair.
Indeed a source or sink flip preserves the pair, a mutation
preserving the cycle changes the sum and each product by
the same increment, and mutation of a middle vertex of
an acyclic path with leg products $i,j$ and old cycle
products $l,l'$ increases the sum by $ij+l+l'$ and gives
products $ij+l,ij+l'$. Thus these quantities are
$\alpha+3,\beta+3$. For complete acyclic support both are
at least $m+1+1+1\ge5$, and for a path they coincide.
It follows that $\alpha+\beta=2$ forces $\alpha=\beta=1$,
giving a repeated root.

A repeated root of this monic integral cubic is rational,
since otherwise its irreducible factor would occur twice.
A repeated 1 forces $\alpha=\beta=-3$, impossible by the
preceding calculation. A repeated $-1$ gives $\alpha=\beta=1$.
Then $abD=ABd$ and $d,D>0$ since $m+r>4$. Hence
\[
 4=m+r+v-\sqrt{mrv}
 \ge r+(1-\sqrt r/2)(m+v)\ge r+6-3\sqrt r\ge4.
\]
Equality gives $r=4,m=v$. A fixed diagonal similarity gives
$a=d=1,A=D=m,b=B=2$ by the equality of cycle products. Now
\begin{align*}
 M&=Ee+Ff-Ef+2Cf-Ec+O(1),\\
 N&=Ee+Ff-meF+2Fc-mCe+O(1),\\
 Z&=4Ee+mFf-2Ef-2meF+mCf+mcF-2Ec-2mCe+O(1).
\end{align*}
Hence $Ee+Ff=O(Ef),O(eF)$, so $e\asymp f$ and $E\asymp F$.
If all four diverge, $(Ee+Ff)^2/(EeFf)\to m<4$, impossible.
By duality and rebalancing fix $E,F$ and take $x=\lim f/e>0$.
Division by $e$ gives
\[
 E+(F+2C-E)x=0,\quad E+Fx=m(F+C),\quad
 (2-x)(2E-m(F+C))=0.
\]
If $x=2$, then $E=2F+4C$ and $m(F+C)=4(F+C)$.
If $2E=m(F+C)$, then $Fx=E$ and $E=2(F+C)$.
Both force $m=4$ since $m(F+C)>0$.

\smallskip
\indent\emph{Both side products diverge.}
In the original notation write
\[
 M=m+v+s+R+S+K-z(g-z'),\quad
 N=m+v+s+R+S+J-z'(h-z)
\]
with the following data.
\[
\begin{array}{c|ccc}
 m&t&u&r\\ \hline
 R,S&r,L&r,L&u,t\\
 z,z'&a,A&f,F&E,e\\
 G,H_0&bE,Be&bE,Be&af,AF\\
 g&fbE+Db+Ec&abE-Cb-dE&abf+ac-df\\
 h&FBe+dB+Ce&ABe-cB-De&ABF+AC-DF\\
 K&Cbf+Edf&-Dab-Eac&Cbf-Dab\\
 J&BFc+DFe&-ABd-ACe&BFc-ABd
\end{array}
\]
Here $GH_0=RS$, $g\asymp G$, $h\asymp H_0$, and
$R+S+K,R+S+J\asymp R+S$. These bounds are immediate in
the first column. In the second column legality at 1 and
2 gives $Ad<b,aD<B,ac<e,AC<E$, since for example
$(Ad/b)(aD/B)=uv/r\to0$. These ratios stay uniformly below
one as the numerators are fixed. In particular
$1-C/(aE)-d/(ab)$ is bounded below by a positive constant
since $m\ge2$. The third column uses $Bd<a,bD<A$ in the
same way.

Put $X=z/H_0$, $Y=z'/G$. We have $g>z',h>z$, and after
division by $RS$ the two equations yield
$X(g/G-Y),Y(h/H_0-X)\to0$. Thus $X,Y$ tend together to
zero or to the positive limits of $h/H_0,g/G$.
Both $G,H_0$ diverge. Indeed if $G$ stays bounded then $z',g-z'$
are bounded positive integers. The equations give
$z,h-z\asymp R+S$, contradicting $h\asymp H_0\asymp RS$
since $R,S\to\infty$. The other case is dual.
By duality we may take $B,E\to\infty$ in the first
two columns. Indeed among $b,B,e,E$ the fixed terms can
only be a subset of $\{b,e\}$ or of $\{B,E\}$ by divergence
of $R,S,G,H_0$. Similarly take $A,f\to\infty$ in the third.
The limits from \eqref{eq:MNZ}, with letters also denoting
their limits, are
\[
\begin{array}{c|cc|cc|c}
m&p,q&\alpha,\beta&h/H_0&g/G&Z/(RS)\\ \hline
t&f,F&d/e,c/b&q+\alpha&p+\beta&1+mXY-pX-qY-\alpha\beta\\
u&a,A&c/e,d/b&q-\alpha&p-\beta&1+mXY-pX-qY-\alpha\beta\\
r&b,B&d/a,C/F&q+\beta&p-\alpha&1+mXY-pX-qY+\alpha\beta
\end{array}
\]
If $X=Y=0$ the third row is impossible, and the second
has $\alpha<1/p,\beta<1/q$. In the first only fixed
$b,e$ and positive $c,d$ need attention. Then $a/B\to0$
and $aE\to\infty$, giving $aD<B,aE>C$. Legality at 1
gives $Ad<b,c<Ae$, whence $cd<be$. All three limits
are therefore positive. For positive $X,Y$ substitution
gives respectively
\[
 (m-1)(m-1+p\alpha+q\beta+\alpha\beta),\quad
 (m-1)((q-\alpha)(p-\beta)-1),\quad
 (m-1)((p-\alpha)(q+\beta)-1).
\]
The first is positive. In the third $\alpha<1/q$, and
in the second for $m=3$ we have
$(q-\alpha)(p-\beta)>(m-1)^2/m>1$.
Only $m=u=2$ remains. Mutate successively at $1,2,1$.
The inequalities in the second column give the upper entries
in lexicographic order
\[
 (-a,-d,e-ac,Ad-b,c,f').
\]
The new products on $14,23$ still diverge as only bounded
entries were subtracted with strict signs on both sides.
For $f'\ge0$ the order $3,2,1,4$ is acyclic.
For $f'<0$ reorder $4,3,2,1$, giving the first column
with middle product two if the changed pair is high, and
at least four low pairs otherwise. This proves the lemma.
\end{proof}
\subsection{A star of low pairs}

\begin{lemma}\label{lem:lowstar}
Except for finitely many states, a state with exactly three
low pairs forming a star is pendant or can be brought by a
bounded word to at least four low pairs or a pendant state.
\end{lemma}

\begin{proof}
Suppose the assertion fails. Take pairwise distinct states whose
minimum distances to a pendant state or a state with at least four
low pairs tend to infinity, allowing infinite distance. Such a choice
is possible since no fixed bound works outside a finite set.
The distance still tends to infinity after any bounded number of
steps. After passage to a subsequence we may take the same word
and symmetry, so distinctness is preserved as well.
Take 4 as centre. At least two incident edges are present.
Mutation at 4 preserves the three low products.
If a high pair becomes low we are done. Otherwise all three
high directions persist. In fact on reversing a high pair of
product $x$ by subtracting a path of product $y\le9$, the new
product is at most $(\sqrt y-\sqrt x)^2\le1$, since
$y>x\ge4$ and the cross terms sum to at least $2\sqrt{xy}$.

By negation take $4\to1$ as the unique outgoing edge at 4.
If the high triangle is transitive, 1 must be its source by
strong connectivity. Put it in topological order $1,2,3$
and set $d=-y,D=-Y$ in \eqref{eq:normal}. Then
\[
 M=L+s+t+a(A-Ec)+y(Y-Ef)+r+Cbf+ab(Y-Ef).
\]
Both differences in parentheses are positive integers by
the preceding direction test. This expression and its dual
bound every entry.

For a directed high triangle take $1\to2\to3\to1$.
If 4 has only two neighbours, mutate at 4 if necessary to
make the edge between the neighbours point in the direction
of the path through 4. We may then use \eqref{eq:normal}
with $L,t>0$, $0\le s\le3$ and $a>Ce,A>cE$.
For $s>0$ the same strict inequalities follow from the
test at 4. Put $S=u+r+v$. We have
\begin{align*}
 M&=S+L+s+t+Cbf+Edf-Eac-ab(D+Ef),\\
 N&=S+L+s+t+BFc+eDF-eAC-AB(d+eF),\\
 Z&=tu+Lr+sv+ACdf+DFac-BEcd-CDbe-ABFe-Eabf .
\end{align*}
In an unbounded sequence $abD,ABd=O(S)$, so $urv=O(S^2)$.

\smallskip
\indent\emph{Case $u\asymp S$.}
Write $n=r/u,\ell=v/u$, so $n\ell=O(1/u)$. If both
$a,A$ diverge then $bD=O(A),Bd=O(a)$, and
\[
 b(D+Ef)/A=1+n+\ell+o(1),\qquad
 B(d+eF)/a=1+n+\ell+o(1).
\]
Put $g=Ef/(D+Ef)$, $h=eF/(d+eF)$. Since
$BEcd/u,CDbe/u\to0$,
\[
 Z/u\ge t+Ln+s\ell-(g+h)(1+n+\ell)+o(1).
\]
There is a uniform gap $g+h<\min(t,L)$. For $t,L\ge2$
use $d,D\ge1$. Otherwise $Lt\le3<v$ and
$1-g-h=(v-Lt)/((D+Ef)(d+eF))$ is bounded below by a
positive constant. This gives a contradiction for $\ell\to0$.
Otherwise $r$ is bounded, so both $D,d$ diverge by the two
limits and $g+h\to0$, also impossible.

By duality now fix $a$ and take $A\to\infty$.
Then $B,d$ are fixed. If both $b,D$ diverge, $bD=O(A)$
gives $b,D=o(A)$. The coefficient of $A$ in $N$ must vanish,
leaving nonnegative terms with $bB+dD\to\infty$.
If both are fixed, $M$ diverges.

Suppose just $b$ diverges. Then $T=\lim b/A>0$ by the
formula for $M$. Put $X=B/a$, $y=Ce/a<1$, $W=d+eF$.
Dividing by $u$ gives
\begin{align*}
 T(D+Ef-X-yf/e)&=1,\qquad X(W-T)=1-y,\\
 0&=t+LXT+ydf/e-XFe-T(yD+Ef).
\end{align*}
Substitute $D=1/T+X+yf/e-Ef$ and $y=1-X(W-T)$.
The last expression factors as
\[
 -\frac{f(W-T)-e}{e}\big[X\{d+T(L-1-y)\}-1\big].
\]
If the first factor vanishes, $T=d+(t-1)e/f\ge d$,
$X=(1-y)f/e$, and $1=T(D+(E-1/e)f)\ge dD$.
If the second vanishes, subtract $X(W-T)=1-y$
from $X(d+T(L-1-y))=1$ and use the first equation to get
\[
 y=X[T(L-y)-eF]=Xe(1-t+T(X-D))/f.
\]
Thus $X\ge D$ and $T\ge d+eF-1/D$.
If $L\ge2$, $y\ge X(d-1/D)\ge3$.
Otherwise $e=E=1$ and $yT=d-1/X$.
Mutating at 4 and then 1 gives for the two magnitudes on
23 in the old direction
\[
 b-(A-c)(d+F),\qquad B-(a-C)(D+f).
\]
The first is eventually negative since $T<W$.
The second is $a(yD-1/T)>0$ by $X=D+(1-y)f-1/T$
and $yDT=dD-D/X\ge3$, violating legality.

If just $D$ diverges, set $U_0=\lim D/A>0$, again by $M$.
Division of $M,N$ by $A$ gives
$b=1/U_0+d/a$, $B=U_0+(a-Ce)/W$. On substituting these values,
\[
 \lim Z/A=\frac{Cd+Fa}{aW}
 \big[(a(f+U_0c)-U_0e)W-ae\big].
\]
For $c>0$ this is positive as $ac>e$ and $fW>e$.
For $c=0$ its vanishing gives $B=af/e$. With $l=fd/e$
the formulas for $b,B$ give
$r=l+1+1/(l+t-1)$. The positive rational $l+t-1$ and
its inverse have integral sum, hence both equal one.
Then $t=l=1,r=3$, impossible.

\smallskip
\indent\emph{Case $u+v=o(r)$.}
If $B$ is bounded, $a,D$ are bounded by $abD=O(r)$
and $A,d=o(b)$. The coefficient of $b$ in $M$ must vanish.
The remaining terms include $a(A-Ec)+d(D+Ef)$, so
$A,d$ are bounded, contradicting bounded $N$.
Thus by duality $b,B\to\infty$. Since
$a,D=O(B)$ and $A,d=O(b)$, we obtain
\[
 a(D+Ef)/B\to1,\qquad A(d+eF)/b\to1,\qquad
 \frac Zr=L-\frac{CeD/a+Ef}{D+Ef}
            -\frac{Ecd/A+eF}{d+eF}+o(1).
\]
Both fractions stay uniformly below one by $a>Ce,A>Ec$.
Hence $L=1$ and $e=E=1$. Both fractions must have nonzero
limits, so one of $D,a$ and one of $d,A$ is fixed.
Fixed $D,d$ would give $u\asymp r$, and fixed $a,A$ would
give $v\asymp r$. By duality fix $D,A$. Then $a,d$ diverge
and the limit of $Z/r$ gives $A=c(D+f)/D$, in particular
$c,C>0$. Put
\[
 P=a(D+f)-Cf-B,\qquad Q=A(d+F)-cF-b .
\]
Since $bP=a(A-c)+d(D+f)+O(1)$ and
$BQ=u+v+DF-AC+O(1)$, both are eventually positive integers.
Substituting $a=(B+Cf+P)/(D+f)$,
$d=(b+Q-F(A-c))/A$ and $A=c(D+f)/D$ in $Z$ gives
\[
 D(D+f)Z=(CDQ+FPc)(D^2+Df+f^2)-BD^2Q-DPbf .
\]
Both coefficients of $P,Q$ on the right tend to minus infinity.

\smallskip
\indent\emph{Case $v\asymp S$.}
For $s>0$, mutation at 4, negation and interchange of 2 and
3 give $u'=(d+eF)(D+Ef)\asymp S$, $r'=r$ and
$v'=(a-Ce)(A-cE)\le u$. This is the first case.
If $s=0$ and $r\asymp S$, negation and interchange of
1 and 3 also reduce to the first case. Thus suppose
$s=0$ and $S_0=u+r=o(v)$. Put
$k=eF,l=Ef,P=ab-d,Q=AB-D$. Then
\[
 P(D+l)=S_0+O(1),\qquad Q(d+k)=S_0+O(1).
\]
If $S_0$ were bounded then $a,A,b,B$ would be bounded,
which is incompatible with either $d$ or $D$ diverging
in these equations. Hence $S_0\to\infty$, $P,Q$ are positive,
and $d,D=O(S_0)$, so both diverge. Also $P/d,Q/D=o(1)$,
$ur\sim v$ and $PQ=O(S_0^2/v)=o(S_0)$.
Since $(D+l)(d+k)\sim v$,
\[
 PQ\sim S_0^2/(ur)\ge4 .
\]
In particular $PQ\ge4$ eventually by integrality. Mutate at
2 and 4, which commute, and negate. Only $d,D$ change, to
$p=P-k,q=Q-l$. If both are positive with $pq\ge4$,
then $pq=o(S_0)$ and the first or second case applies.
If both are negative with $pq\ge4$, then
$(k-1)(l-1)\ge4$ and $kl\le9$, so $k=l=3$ and $P=Q=1$,
impossible. The legal remaining cases have $pq\le3$ and
give at least four low pairs.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:switch}]
Apply Lemma~\ref{lem:oct} and then Lemma~\ref{lem:matching}.
Exactly three low pairs containing a disjoint pair form a
spanning path. Lemmas~\ref{lem:lowpath} and \ref{lem:lowstar}
therefore leave only the pendant case and Lemma~\ref{lem:fourlow},
apart from finitely many exceptions. Take a primitive integral
direction on each rational line containing infinitely many of
the states. Starting at any integral member, every integral
member has integral parameter by B\'ezout's identity.
The pendant states use Lemma~\ref{lem:pendant}.
The required inverse words and symmetries belong to a finite
list. On each parameter end their signs stabilize, as they are
tested by ordinary or Laurent polynomials. The inverse words
therefore give charts of the asserted forms.
\end{proof}
\section{High vertices in the presence of a low pair}

\begin{proposition}\label{prop:retain}
In $\mathcal R$ a state with a low pair and a retained high
vertex is uniform, apart from finitely many states.
Only finitely many switching states have a retained high vertex.
\end{proposition}

For a strongly connected state take a triangle with a descent
at the retained high vertex. It is all high by
Lemma~\ref{lem:triangle}. Label it $1\to2\to3\to1$,
negating if necessary so that the sole arrow out of 4 goes
to 1. We obtain \eqref{eq:normal} with $u,r,v\ge4$ and
$L>0$. If the descent is at 1 we have $L\ge4$, if at 2
we have $s\ge4$, and if at 3 we have $t\ge4$. The following
are the cases to be bounded.
\[
\begin{array}{c|c|c}
 \text{descent at}&\text{high products besides }u,r,v&\text{low product}\\\hline
 3&t&s\text{ or }L\\
 1&L&s\\
 2&s&L
\end{array}
\]
The remaining possibility has only $t$ low and is uniform.

Here are two consequences of the alternating recurrences that we
use repeatedly. In triangle $124$ put $j=C/(Ea)$, $k=c/(eA)$.
If $L$ is low and $j,k\le1$, the two numbers belong to the same
open subinterval or coincide at an endpoint in the subdivision
\begin{equation}\label{eq:fanparts}
 \begin{array}{c|l}
 L&\text{endpoints}\\\hline
 1&0,1\\
 2&0,1/2,1\\
 3&0,1/3,1/2,2/3,1 .
 \end{array}
\end{equation}
Indeed mutation at 4 compares $1-Lj$ and $1-Lk$,
the word $14$ compares $L-1-Lj$ and $L-1-Lk$
when $j,k<1$, and for $L=3$ in the middle third the word
$141$ compares $1-2j$ and $1-2k$.
The endpoint 1 is tested at 1. The rectangle corners give
\begin{equation}\label{eq:fanbound}
 Lj(1-k),\ Lk(1-j)\le1.
\end{equation}
For $s>0$, negating and interchanging $1,2$ replaces
$(L,j,k)$ by $(s,E/(AC),e/(ac))$. The rules are symmetric in the
last two coordinates, so they apply also in the opposite order.

In triangle $123$, let $w,z$ be the two path magnitudes
through the descent vertex divided by the corresponding
opposite magnitudes, and $i,j_0$ the incident products.
Then
\begin{equation}\label{eq:descending}
 wz<w+z,\qquad 2(w+z)\le wz+\min(i,j_0),\qquad
 w+z<\min(i,j_0).
\end{equation}
Indeed, writing $o$ for the opposite product, $ow,oz$ are
the cycle products and $owz=ij_0$. Dividing the descent and
the two adjacent increment inequalities of Lemma~\ref{lem:triangle}
by $o$ gives the first two statements. Together they give
the third and hence $o>\max(i,j_0)$. Legality gives $w,z>1$ or
$w,z\le1$. The common interval condition for $1/w,1/z$
at $i$ leaves
\[
 w,z\le1/\eta(i)\quad\text{or}\quad
 1/\eta(i)\le w,z\le i\eta(i).
\]
Indeed $1/w+1/z>1$ rules out $1/w,1/z<1-\eta(i)$.
For $x=w,z$ the difference $x-(1-x/i)^{-1}$ is
nonpositive in the first range and nonnegative in the second.

\subsection{A descent at 3}

Take
\[
 j=\frac C{Ea},\quad k=\frac c{eA},\quad
 w=\frac{bD}A,\quad z=\frac{Bd}a,\quad
 g=\frac{Ef}D,\quad h=\frac{eF}d,\quad
 \ell=\frac vu,\quad n=\frac ru .
\]
If $L$ is low, we may assume $j,k\le1$, since otherwise
both exceed one and mutation at 1 makes 4 a sink of degree
three. If $L$ is high then $s$ is low and $jk=s/(uL)<1$,
so legality at 1 gives $j,k<1$. Put
\[
 \lambda=(1-z/r)^{-1},\quad \nu=(1-w/r)^{-1},\quad
 S=\lambda+\nu,\quad I=w-\nu,\quad J=z-\lambda .
\]
In the first range at $r$,
$\lambda,\nu\le2$, $S\le4$, $\lambda w,\nu z\le4$.
Here $I,J\ge-4/3$ since either $w,z>1$ or
$\lambda,\nu\le4/3$. In the second range
$S\le w+z<\min(r,v)$ and $\lambda w,\nu z\le wz<v$.
In both cases $S<r$, since equality in the first requires
$r=4,w=z=2$, contrary to \eqref{eq:descending}.

Dividing \eqref{eq:MNZ} by $u$ gives
\begin{align*}
 M/u&=g[\ell-(1-j)w]+Ljk-Lk+L/u-w+1+n+\ell+t/u,\\
 N/u&=h[\ell-(1-k)z]+Ljk-Lj+L/u-z+1+n+\ell+t/u,\\
 Z/u&=g(jv-w)+h(kv-z)+Lv(j-z/v)(k-w/v)+t.
\end{align*}
Using $\lambda w=w+\ell\lambda$ and $\nu z=z+\ell\nu$ gives
\begin{align}
 \frac{Z-\lambda M-\nu N}{u}
  &=gj(v-\lambda w)+hk(v-\nu z)+t(1-S/u)+D_0-Sn,\notag\\
 D_0&=Ljk(v-S)+(1-Lj)I+(1-Lk)J+(L/u)(r-S).
 \label{eq:side}
\end{align}
The first three terms are nonnegative. In the first range
$D_0\ge-8/3+(L/u)(r-S)$. In the second range with low $L$,
$v-S\ge I+J$ and \eqref{eq:fanbound} imply
$D_0\ge(L/u)(r-S)$.

For low $s$ and arbitrary $L$ in the second range we claim
$D_0\ge(L/u)(r-w-z)$. This is immediate if $Lj,Lk\le1$.
Otherwise both are at least one by mutation at 4.
For $s>0$ put $(1',2',4')=(4,1,2)$ to obtain the subdivision
with low $s$ and coordinates $A/(Ec)=1/(Lk),a/(eC)=1/(Lj)$. Since
$(Lj)(Lk)=sL/u$, \eqref{eq:fanbound} yields
$Lj-1,Lk-1\le L/u$. The claim follows from
$S+I+J=w+z$. The case $s=0$ has $j=k=0$.

If $u$ is bounded, $r,v$ are bounded, and the preceding bounds
control $t$ and $L$, since $r-S$ and $r-w-z$ have positive
lower bounds for the finitely many triangles. This also
bounds $s$ by $s=Lujk$ when $L$ is low.
Thus take $u\to\infty$. For bounded $w,z$, $S$ is bounded.
If $r$ stays bounded, the lower limit on the right of
\eqref{eq:side} is at least $4-8/3>0$.
If $r\to\infty$, $S\to2$. In the second range the lower
limit is at least $4-2$. In the first range with $w,z>1$
we have $I,J\ge-o(1)$ and $I,J\le0$, giving the same bound.
With $w,z\le1$ we have $n=wz/v\le1/4$ and lower bound
$4-8/3-2/4>0$. The left side tends to zero in each case.

By duality take $z\to\infty$. Then $1<w<1+1/(z-1)$,
$S\le z+2$, and we are in the second range. We get
\begin{equation}\label{eq:sidelarge}
 gj(v-\lambda w)+hk(v-\nu z)+t(1-S/u)+(L/u)(r-w-z)
 \le Sn+O((1+S)/u).
\end{equation}
We first show $u-S\to\infty$. Otherwise on a subsequence
$z/u\to1$. The positive integers $a'=Bd-a,A'=bD-A$
satisfy $a'A'<u$ by \eqref{eq:descending}, hence
$z/u<1/(aA')+1/u$. Thus $a=A'=1$, $bD=u+1$,
$bB=r<u$ and $dD=v<u$. It follows that $B<D,d<b$,
giving $u-S\ge\max(u-r,u-v)\ge\max(b-1,D-1)\to\infty$.
This proves the assertion. By \eqref{eq:sidelarge},
$(u-S)t/u=O(z)$, so $t/u=o(z)$.

For bounded $L/u$ the identity for $N$ now yields
\[
 h[\ell-(1-k)z]\ge z-o(z)
\]
because $Ljk=s/u$ is bounded (for low $L$ use $j,k\le1$).
Since $z>\ell$,
\[
 hk(v-\nu z)\ge hk(v-wz)=hk\ell(u-r)
 \ge h[\ell-(1-k)z](u-r).
\]
As $u-r$ is a positive integer, \eqref{eq:sidelarge} forces
$u-r=1$ and $S/z\to1$. Bounded $\nu$ then gives
$\lambda\to\infty$ and $z/r\to1$, hence $z/u\to1$.
The same integer argument gives $a=A'=1$, $bD=u+1$ and
$bB=u-1$. Thus $b\le2$ and $d<b$, so $b=2,d=1$,
contradicting $z/u=B/u<1/2$.

It remains to consider low $s$ and $L/u\to\infty$.
Now $k<1/u$ eventually, since $L>us$ and legality at 2
give $e>ac$. Thus $h[\ell-(1-k)z]\le0$ and the formula for
$N$ gives $L/u\ge z-O(1)-t/u=z-o(z)$.
It follows from \eqref{eq:sidelarge} that $r-w-z=O(1)$.
Using the more precise lower bound on $L/u$ gives
\[
 t\big(1-(S+r-w-z)/u\big)+(z-O(1))(r-w-z)
 \le Sn+O((1+S)/u).
\]
Now $r-z>w>1$ and $a(r-z)=B(ab-d)$ is integral, so
$r-z\ge1+1/a$. Also $A>z-1$ from $0<w-1<1/(z-1)$.
For fixed $a$,
\[
 S\le r/(1+1/a)+2,\qquad Sn\le z/(a+1)+o(z).
\]
The first term on the left is nonnegative since $u-S\to\infty$,
and the second is at least $z/a-O(1)$, a contradiction.
For $a\to\infty$, $S/u=o(1)$ and
$Sn\le (z+2)(z+O(1))/(a(z-1))\le z/a+o(1)$.
The left side is at least
$4-o(1)+(z-O(1))(1/a-1/(z-1))\ge3+z/a-o(1)$,
also impossible.

\subsection{A descent at 1 with low $s$}\label{sec:desc1}

We now use
\[
 w=\frac{Ad}b,\quad z=\frac{aD}B,\quad
 \ell=\frac ur,\quad n=\frac vr=\frac{wz}u,\quad T=\frac tr,
 \quad \lambda=(1-w/u)^{-1},\quad \nu=(1-z/u)^{-1},
\]
\[
 S=\lambda+\nu,\quad I=w-\lambda,\quad J=z-\nu,\qquad
 D_0=(Z-\lambda M-\nu N)/r .
\]
In the first range at $u$, $I,J\le0$, $S\le4\le\min(u,v)$.
In the second range $I,J\ge0$ and $S\le w+z<\min(u,v)$.
Thus $S<u$ in both, by \eqref{eq:descending}.
For $s>0$ set
\[
 j=Ce/a,\quad k=cE/A,\quad p=j/s,\quad q=k/s,\quad
 P=uq,\quad Q=up.
\]
Also set $G=Cf/B$, $H_1=cF/b$. Then $L=ujk/s$ and $T=GH_1/s$. Mutation at 2 puts $p,q$
on the same side of one, including simultaneous equality.
When $p,q\le1$ use \eqref{eq:fanparts} with low $s$.
By mutation at 4, $j,k$ are also on the same side of one.
For $j,k\le1$, $P=L/j,Q=L/k\ge4$,
and otherwise both exceed $u/s$.
Expanding with $K=1+\ell+n+T+(L+s)/r$ gives
\begin{align}
 M/r&=K-z-k\ell-G(P/\lambda-1),\notag\\
 N/r&=K-w-j\ell-H_1(Q/\nu-1),\label{eq:oneMN}\\
 D_0&=(u-S)T+(1-S/r)L+GI+H_1J+s(v-S)/r\notag\\
 &\hspace{1.2em}-j(z-\nu\ell)-k(w-\lambda\ell)+I+J-S\ell .
 \label{eq:oneD}
\end{align}
For $p,q\ge1$ we have $j,k\le L/u$.
In the second range $w>\lambda\ell,z>\nu\ell$, hence
\begin{equation}\label{eq:oneA}
 D_0\ge(u-S)T+(L/u)(u-w-z)+GI+H_1J+s(v-S)/r+I+J-S\ell.
\end{equation}
For $s=0$ direct expansion gives instead
\begin{align*}
 M/r&=1+\ell+n+T+L/r-z-aEf/(B\lambda),\\
 N/r&=1+\ell+n+T+L/r-w-AeF/(b\nu),\\
 D_0&=(u-S)T+(1-S/r)L+I+J-S\ell.
\end{align*}

\smallskip
\indent\emph{Unbounded $z$ or $w$.}
By duality let $z\to\infty$. We are in the second range,
$1<w<1+1/(z-1)$, $\lambda\to1$, and $u,v,r$ diverge.
Using $P\ge\min(4,u/s)$ in \eqref{eq:oneMN}, or using the
formula for $s=0$, gives
\begin{equation}\label{eq:onec}
 T+L/r\ge z-O(1).
\end{equation}
Let $\Delta=u-z-1$. Then $\Delta>0$, $B\Delta$ is a positive
integer, and $b>(Ad-b)(z-1)\ge z-1$. If $u-S=O(1)$, then
\[
 u-S=u\Delta/(1+\Delta)-\lambda
\]
implies $\Delta=O(1/u)$, $z/u\to1$, $B,b\gg u$,
$\ell=O(1/u)$, $S\ell=O(1)$ and $v/r\to1$.
Here $\gg$ denotes a lower bound by a fixed positive multiple.

For $s=0$ or $p,q\ge1$, \eqref{eq:oneA} and the zero case give
\begin{equation}\label{eq:oneB}
 (u-S)T+(L/u)(u-w-z)\le S\ell+O((1+S)/r).
\end{equation}
If $L/r\ge\epsilon z$ for fixed $\epsilon>0$, then
$(u-w-z)/\ell\ge(r-v)/2\ge1/2$ by \eqref{eq:descending}.
It follows that $S\gg z$ and $\ell\gg1$, since $S\le z+2$.
Thus $\nu\gg z$, $u-z=O(u/z)$, so $u/z\to1$ and $u-z=O(1)$.
As $r=O(u)$ and $b>z-1$, fix $B$. Then $\Delta\ge1/B$
gives $u-S\gg u$ and $T=O(1)$ by \eqref{eq:oneB}.
Thus $L/r\ge z-O(1)$. Since $\ell\le(1+o(1))/B$,
the left side of \eqref{eq:oneB} is at least
$(z-O(1))(1/B-o(1))/\ell\ge z-o(z)$ whereas
$S\ell\le z/(B+1)+o(z)$, a contradiction.

So $L/r=o(z)$, $T\ge z-o(z)$ and \eqref{eq:oneB} gives
first $u-S=O(1)$, then $u-S=o(1)$ by the integer estimates
above. Thus $u\Delta\to1$ and $B\ge(1-o(1))u$.
We have $Ad-b\ge2$, since equality to one would give
$b=1/(w-1)\le u\eta(u)-1<u-2$ whereas
$b>z-1=u-2-o(1)$, contradicting integrality.
Hence $b\ge(2-o(1))u$ and $S\ell\le1/2+o(1)$.
For $s>0$ this contradicts \eqref{eq:oneA}, as
$s(v-S)/r\to s$ and $D_0=o(1)$. For $s=0$ use
$(1-S/r)L\ge4-o(1)$ in the exact formula.

Suppose now $s>0$ and $p,q<1$. Then $L/r\le s\ell$,
so $T\ge z-O(1)$. From \eqref{eq:oneD} we have
$(u-S)T=O(z)$, hence $u-S=O(1)$ and $\Delta=O(1/u)$.
The second identity of \eqref{eq:oneMN} gives
\[
 H_1[p(1+\Delta)-1]\ge z-O(1).
\]
Consequently $p\to1$, $s-k\le1$ eventually by
\eqref{eq:fanparts}, and $H_1\gg u^2$.
But \eqref{eq:oneD} gives $H_1J=O(u)$, so $J\to0$ and
$u-S=J+(u-z)-\lambda\to0$. Hence
$u(1-p)<u\Delta/(1+\Delta)=1+o(1)$.
Since
\[
 1\le(ac-e)(AC-E)=u(1-p)(s-k),
\]
we have $s-k\to1$. Also $A(ac-e)/c=u(1-p)$ is bounded,
so $A$ and $E<AC$ are bounded. Thus $k=s-1$ eventually.
For $s=1$ this contradicts $k>0$, and otherwise $q=1-1/s$
is a subdivision point, forcing $p=q$.

\smallskip
\indent\emph{Bounded $w,z$ and unbounded $u$.}
Here $\lambda,\nu\to1$. For $s>0$, eventually $P,Q\ge4$,
so $G,H_1=O(K)$ by \eqref{eq:oneMN}.
Since $j,k\le s+L/u$, \eqref{eq:oneD} implies
$uT+L=O(1+T+L/r+L/u)$. Thus $T=O(1/u)$, $L=O(1)$,
$n\to0$, $K=1+\ell+o(1)$. As $jk=sL/u\to0$, both
$j,k\le1$ eventually and at least one tends to zero.
We have
\[
 I+J-j(z-\nu\ell)-k(w-\lambda\ell)
 \ge w(1-k)+z(1-j)-S .
\]
For $w,z\le1$ this is at least $-2-o(1)$, and
$\ell=wz/v\le1/4$, $G,H_1\le5/12+o(1)$ by \eqref{eq:oneMN}.
Thus $\liminf D_0\ge4-2(5/12)-2-1/2>0$.
For $w,z>1$ the displayed lower bound improves to $-1-o(1)$,
and $I,J\ge-o(1)$, so $\liminf D_0\ge4-1-2>0$.
Both are impossible. For $s=0$ the formula for $D_0$ gives
$uT+L=O(1)$ directly since $S$ is bounded and $r>u$.
The same lower bounds then apply with $G,H_1,j,k$ omitted.

\smallskip
\indent\emph{Bounded $u$.}
Fix $u$. For $s=0$, $1-S/r\ge1/(u+1)$ implies bounded
$L$, since $I,J\ge-1$ in the first range and nonnegative
in the second. Here $r\to\infty$ would give $D_0\to0$ yet
$\liminf D_0\ge4-2$. Thus $r$ is bounded, and so is $v<r$.
Now $u-S>0$ bounds $T$ for each of the finitely many triangles.

For $s>0$ suppose first $L\to\infty$. Then $p,q>1$ eventually
and $P,Q\ge u$. In the second range \eqref{eq:oneA} forces
$u-w-z\to0$, whence $wz\to u$ by \eqref{eq:descending}.
Thus $v/r\to1$, $r\to\infty$ by $v<r$, and
$\liminf D_0\ge s$, a contradiction.
In the first range put
\[
 D_1=\frac{\lambda-w}{u-w-1}+\frac{\nu-z}{u-z-1}.
\]
Then $0\le D_1\le(u-S)/2$. For $u=4$ use
$(\lambda-w)/(3-w)=(2-\lambda)(2-w)/(2(3-w))$
and its analogue. For $u\ge5$, $w,z,\lambda,\nu<1.4$
and $\lambda-w,\nu-z\le1$, giving $D_1\le2/2.6<(u-S)/2$.
Since $P/\lambda-1\ge u-w-1$ and similarly for $Q$,
\eqref{eq:oneMN} gives $GI+H_1J\ge-D_1(T+L/r+O(1))$.
Also $j,k\le L/u$ implies
\begin{align*}
 &(1-S/r)L-j(z-\nu\ell)-k(w-\lambda\ell)\\
 &\qquad\ge(L/u)(u-\max(z,\nu\ell)-\max(w,\lambda\ell))
 \ge(L/u)(u-S).
\end{align*}
Hence $D_0\ge(u-S)(T+L/u)/2+s(v-S)/r+I+J-S\ell-O(D_1)$.
It follows that $u-S\to0$, possible only with $u=4,w,z\to2$.
Then $I,J,D_1\to0$, $v/r\to1$, $r\to\infty$, again giving
$\liminf D_0\ge s$.

Thus $u,L$ are bounded. If $r$ is bounded then $v$ is bounded,
and $t\to\infty$ in \eqref{eq:oneMN} would force $G,H_1$
both at least a fixed positive multiple of $t$, contradicting
$GH_1=st/r$. The only remaining case at 1 is therefore
\begin{equation}\label{eq:onefixed}
 s>0,\quad u,L\text{ fixed and high},\qquad r\to\infty .
\end{equation}
\subsection{A descent at 2 with low $L$}\label{sec:desc2}

Set
\[
 w=\frac{ab}d,\quad z=\frac{AB}D,\quad \ell=\frac uv,\quad
 n=\frac rv=\frac{wz}u,\quad T=\frac tv,
\]
\[
 j=\frac C{Ea},\quad k=\frac c{eA},\quad g=\frac{Ef}D,\quad h=\frac{eF}d .
\]
Here $s=Lujk$, $gh=LT$ and $s\ge4$. The expansions are
\begin{align}
 M/v&=1-w+\ell(1-Lk(1-j))+n+T+L/v+g[jw-(w-1)],\notag\\
 N/v&=1-z+\ell(1-Lj(1-k))+n+T+L/v+h[kz-(z-1)],\notag\\
 Z/v&=uT+Ln+s+g(uj-w)+h(uk-z)-Lkz-Ljw.\label{eq:twoMN}
\end{align}
For $j,k\ge1$ the last expression is at least
$uT+Ln+(s/u)(u-w-z)$. If $v$ is bounded this bounds $s,t$
since $u,r<v$ and $u-w-z>0$. If $v\to\infty$ then $n\to0$
and $u-w-z\to0$, since $s/u\ge1$. This contradicts
$2(w+z)\le wz+u$.

Thus $j,k<1$ by mutation at 1 and $s\le3u$.
For bounded $v$ only $f,F$ could diverge, impossible since
$M,N$ have variable terms $fF+O(f),fF+O(F)$.
Let $v\to\infty$.

If either $w$ or $z$ is unbounded, by duality take $z\to\infty$.
Then $1<w<1+1/(z-1)$ and $u,r>z$.
For $T\ge z/2$ the first equation of \eqref{eq:twoMN}
and \eqref{eq:fanbound} give
$g(w-1)\ge T-(w-1)-O(1/v)$, hence $g\gg zT$,
$h=O(1/z)$. Since $uj=s/(Lk)\ge4/3$, we get
$Z/v\ge uT-hz-L(z+w)\to\infty$.
For $T<z/2$ the second equation gives
$h[1-(1-k)z]\ge z/2-O(1)$, so $h\gg z$,
$k>1-1/z$, $g=O(1)$. The first then gives
$n+T\le(1+g)(w-1)+O(1/v)\to0$.
Thus $z/u=n/w\to0$, $uk-z\sim u$ and
$Z/v\ge h(uk-z)-L(z+w)\to\infty$.

For bounded $w,z$ and $u\to\infty$ subtract the first two
equations of \eqref{eq:twoMN} from the third to get
\begin{align*}
 (Z-M-N)/v={}&(u-2)T+(L-2)n+(u-2\ell)Ljk\\
 &+(1-Lj)w+(1-Lk)z-2+\ell(L(j+k)-2)-2L/v\\
 &+g[j(u-w)-1]+h[k(u-z)-1].
\end{align*}
The final brackets are at least $uj/5,uk/5$ eventually
since $uj,uk\ge4/3$. Thus $uT,s,guj,huk$ are bounded.
In particular $n\to0$, $g,h$ are bounded and we may take
$k\to0$ by duality. If $j\to0$ also, then $uj,uk\to\infty$
and $g,h\to0$, so $\liminf Z/v\ge4$. Otherwise take
$j\to j_0>0$, $\ell\to l$, $h\to h_0$. Then $g\to0$ and
\[
 w\to1+l,\qquad z\to1+(1-Lj_0)l/(1+h_0).
\]
If $l>0$, legality gives $z>1$ eventually and $Lj_0\le1$.
In all cases $\lim Ljw\le3$ and $\lim z\le2$.
If $Lj_0\le1$, then $\liminf uk\ge4$. Otherwise $\lim z=1$
and $uk\ge4/3$. Thus $h(uk-z)$ and $g(uj-w)$ are eventually
nonnegative. We obtain $\liminf Z/v\ge4-3>0$, a contradiction.
This leaves only
\begin{equation}\label{eq:twofixed}
 j,k<1,\qquad u,s\text{ fixed and high},\qquad v\to\infty .
\end{equation}

\subsection{The fixed triangle in the two remaining cases}

In \eqref{eq:onefixed} and \eqref{eq:twofixed} fix the entries
of triangle $124$. Write
\[
 U=\begin{pmatrix}1&-a&e\\0&1&-c\\0&0&1\end{pmatrix},
 \quad W=\begin{pmatrix}1&0&0\\-A&1&0\\E&-C&1\end{pmatrix},
 \quad \mathcal D(x)=xU-W ,
\]
\[
 X=(-D,B,-xf),\quad Y=(xd,-xb,F)^t,\qquad
 \alpha=u+s+L-acE-3,\quad\beta=u+s+L-ACe-3 .
\]
Expansion gives
\begin{align*}
 \det \mathcal D(x)&=x^3+\alpha x^2-\beta x-1,\\
 (x-1)\det \mathcal D(x)-X\adj(\mathcal D(x))Y
 &=x^4+(M-4)x^3+(Z+6-M-N)x^2+(N-4)x+1.
\end{align*}
We have $\alpha,\beta\ge2$. Indeed use the nonnegative
outside row phase on the low pair of product $m$ in
triangle $124$. As in Lemma~\ref{lem:lowpath},
$\alpha+3,\beta+3$ are the acyclic sum of pair products
plus the two cycle products. If either is at most four,
complete support forces all three products to be one.
The alternating recurrence then gives only $(1,1),(1,4)$
or $(4,1)$ for the other two products. On a path the
nonzero product besides $m$ is at most $4-m$. The successive
other products are this value times adjacent squared sine
coefficients, whose positive lists are $(1,1),(1,2,1)$
and $(1,3,4,3,1)$ for $m=1,2,3$, with zeros at the ends.
In neither case can both be high. Therefore the cubic has
three distinct real roots, one positive and two negative,
as seen at $-\infty,-1,0,+\infty$.

Divide $X,Y$ by $B+f,b+F$ in \eqref{eq:onefixed}
and by $D+f,d+F$ in \eqref{eq:twofixed}, respectively.
Their coefficients are bounded by the bounds on $w,z$ and
the product of divisors diverges. At each root the limiting
pair annihilates the rank-one adjugate. As in
Lemma~\ref{lem:lowpath} we may assume that the limiting
$X$ annihilates it at two roots, since duality sends $\mathcal D(x)$
to $-\mathcal D(x)^t/x$ and $X$ to $-Y^t/x$ at $1/x$.
Use $D,B,f$ also for the coefficients after normalization
and passage to limits. The first two entries of
$X\adj(\mathcal D(x))$ have degree at most two, with constant and
quadratic coefficients respectively
\[
 (AB-D,-D-Ef),\qquad (B,B+Cf-Da-Eaf).
\]
Their quadratic coefficients equal their constant coefficients
times the remaining root, since the product of the three roots
is one. This equality holds also for a zero polynomial.

We record a common numerical observation. Let $m=1,2,3$
be the low product, and $x_1,x_2\in(0,1)$ be
$p,q$ from Section~\ref{sec:desc1} when $p,q<1$,
or $j,k$ from Section~\ref{sec:desc2}. Then
\begin{align}
 &u x_i\ge2,\qquad u x_i(1-x_i)>1,\qquad
 u x_1(1-x_2),\ u x_2(1-x_1)\ge1. \label{eq:joint}
\end{align}
The last two inequalities cannot both be equalities since
this would give $x_1=x_2$.
Indeed the coordinates, in either order, have the form
$x_1=l/(ab_0)$, $x_2=l'/(Ab'_0)$ for positive integers,
$b_0b'_0=m$, with $V=mu x_1x_2=ll'\ge4$,
$V'=mu(1-x_1)(1-x_2)\ge1$. The quantities
$mu x_i(1-x_{3-i})$ are integers. The subdivision
\eqref{eq:fanparts} applies.
\begin{itemize}
\item For $m=1$, $a>l,A>l'$ and
$u x_1(1-x_1)\ge Al/(l+1)>1$ since $ll'\ge4$.
Both mixed terms are positive integers and $u x_1>4$.
\item For $m=2,3$ and $x_i\le1/2$ for both $i$,
$u x_i\ge8/3$ and the mixed terms are at least $V/m$.
\item For $m=3$ and $1/2<x_i\le2/3$ for both $i$,
$u x_i\ge2$ and the mixed terms multiplied by three
are at least $V/2\ge2$. Equality to two would force
$V=4,x_1=x_2=2/3$ and $u=3$. Thus both terms are at least one.
Here $u\ne4$ since one of $b_0,b'_0$ is one and a fraction
with denominator dividing four cannot lie in $(1/2,2/3]$.
Hence $u x_i(1-x_i)\ge10/9$.
\item In the remaining cases $x_i>1-1/m$ for both $i$.
Now $mu x_i(1-x_{3-i})=V'x_i/(1-x_i)>m-1$.
If $V'\ge2$, then $u(1-x_i)>2$.
If $V'=1$, then $l=ab_0-1,l'=Ab'_0-1$ and
$a>b'_0,A>b_0$. Thus
$u x_1(1-x_1)=(A/b_0)(1-1/(ab_0))>1$.
For $b_0=1$ use $x_1>1/2$, and for $b_0\ge2$ use
$(1+1/b_0)(1-1/(2b_0))>1$. Interchange the indices for $x_2$.
\end{itemize}
By \eqref{eq:joint} the coefficients $\alpha,\beta$ are
both at most $u-3$, with at least one strict inequality.
In fact they are $u-3+m-mu x_i(1-x_{3-i})$ in some order.
Thus $u\ge5$. For a negative root $-y$ of the cubic we have
$F(y)=y^3-\alpha y^2-\beta y+1=0$. Comparison with
$(y+1)((1+y)^2-uy)$ gives
\begin{equation}\label{eq:rootin}
 (1+y)^2<uy,\qquad y>y_0=(1-\eta(u))/\eta(u)
\end{equation}
whenever \eqref{eq:joint} applies.

\smallskip
\indent\emph{Case \eqref{eq:twofixed}.}
If $D=0$ then $B=0$ and $f=1$, so the first entry of the
adjugate product cannot vanish at two nonzero roots.
Thus $D>0$. Use the limits $z=AB/D$, $g=Ef/D$.
The coefficient equalities at the remaining root $x$ give
\[
 x(z-1)=-(1+g),\qquad (x-1)z=-u[1+g(1-j)] .
\]
If $x>0$ then $z<1$, $x\ge1$, contradicting the second
equality. Hence $x=-y$ and
\[
 [1+y-uy(1-j)]g=uy-(1+y)^2>0,\quad
 z=\frac{u[j-(1-j)y]}{1+y-uy(1-j)}.
\]
The denominator is positive on $[y_0,y]$ by linearity and
positivity at zero and $y$. The derivative of the fraction
is $u[uj(1-j)-1]/[1+y-uy(1-j)]^2>0$.
At $y_0$ the fraction equals $u\eta(u)$, so
$z>u\eta(u)$, contrary to the common interval bound.

\smallskip
\indent\emph{Case \eqref{eq:onefixed}.}
If $B=0$, then $D=0$, $f=1$, again impossible. Take
$z=aD/B$, $G=Cf/B$ in the limit. Since $z\le u\eta(u)<u$,
the first constant coefficient is positive. Its quadratic
coefficient is therefore nonzero and negative. The remaining
root is $-y$ and
\[
 y(u-z)=z+PG,\qquad z=1+y-(P-1)G .
\]
Elimination gives
\begin{equation}\label{eq:zfrac}
 ((P-1)y-1)G=(1+y)^2-uy,\qquad
 z=\frac{Pyu-Py-P-yu}{(P-1)y-1}
\end{equation}
when the indicated division is defined.
Put $x_0=y/(1+y)$, $t_0=q/(P-1)$ and
\[
 \Phi(x)=\frac1{x(1-x)}-u-s[-(Px-1)+up(q-1+x)] .
\]
Then $\Phi(x_0)=F(y)/(y(1+y))$.
There is exactly one zero of $\Phi$ in $(0,1/2)$, and
$\Phi$ is positive to its left and negative to its right
within this interval. Substitution of $t_0$ gives
\[
 \Phi(t_0)=-\frac{(1-uq(1-q))[(L-sq)(P-1-q)-(P-1)]}
                    {q(P-1)(P-1-q)}.
\]
The numerator of the expression for $z$ in \eqref{eq:zfrac}
is $u(1+y)((P-1)x_0-q)$.
The square bracket in $\Phi(t_0)$ equals
$(P-1)((L-sq)(1-t_0)-1)$, positive if $L-sq\ge2$ and $t_0<1/2$.

If $p,q\ge1$, then $\alpha=u-3+s+suq(p-1)>u-3$
and similarly $\beta>u-3$. Thus $(1+y)^2>uy$, so
$(P-1)y>1$ by \eqref{eq:zfrac}. For the larger positive
root of $F$ we have $y>u\eta(u)-1$.
The fraction giving $z$ is increasing from $u\eta(u)$ at
$u\eta(u)-1$ since its derivative is
$(P^2-uP+u)/((P-1)y-1)^2>0$ by $P\ge u$.
This contradicts $z\le u\eta(u)$. For the smaller root,
$t_0\le1/3$ and $L-sq=sq(up-1)\ge3$, whence
$\Phi(t_0)<0$. Thus $x_0<t_0$ and $z<0$.

If $p,q<1$, then \eqref{eq:rootin} gives $(P-1)y<1$,
so $P\ge2$ leaves the smaller root only.
Now $t_0\le2/u<1/2$, since $P=uq\ge2$.
Also $L-sq\ge2$ for $sq\le2$, and otherwise $s=3$,
$p,q>2/3$, whence $L>4u/3$ and again $L-sq\ge2$.
It follows that $\Phi(t_0)>0$ by \eqref{eq:joint}.
Thus $x_0>t_0$, and the negative denominator of
\eqref{eq:zfrac} gives $z<0$. This completes all three
descent cases.

\begin{proof}[Proof of Proposition~\ref{prop:retain}]
The three cases in the table at the start of this section
settle the strongly connected states. For states with a source or sink use Lemmas~\ref{lem:invar} and \ref{lem:pendant}.

In a uniform state the two outside vertices have high legs
to both endpoints of the sole low pair, each pointing the
same way at both endpoints. The sine formula of
Lemma~\ref{lem:polygon} keeps all four legs high throughout
the polygon. Hence switching requires a phase with exactly
two disjoint low pairs. Such states are finite in number by
Lemma~\ref{lem:matching} and Lemma~\ref{lem:invar}, since a
pendant vertex has two missing incident pairs. The polygon
has bounded length, which proves the last assertion.
\end{proof}
\section{Three vertices and an outside vertex}\label{sec:triples}

Let $T$ consist of the ends of a nonswitching low pair and its unique
active outside vertex.  Write $h$ for the remaining vertex.  For mutations in
$T$ we keep the principal matrix $P$ on $T$ and the two rows
\[
 r=(b_{hi})_{i\in T},\qquad \widehat r=(-b_{ih})_{i\in T}.
\]
The rows evolve independently, with principal matrices $P$ and $P^*$
respectively.  These rules make sense even if the rows cease to have
matching signs.  Terminal data consist of $(P,r,\widehat r)$.
In testing an exit we set $b_{hh}=0$ and allow simultaneous
relabelling in $T$.  On a legal prefix the next mutation leaves
$b_{hh}=0$, so that these data suffice to detect a first failure.

\subsection{Reduction to powers of a source word}

For any legal triple write $H$ for the sum of its three pair products.
Let $p,q$ be the products of the absolute entries around the triangle
in the two senses, both zero if an edge is absent.  The unordered pair
\begin{equation}\label{eq:dyK}
 \begin{cases}
 \{H-p,H-q\}&\text{on a directed cycle},\\
 \{H+p,H+q\}&\text{otherwise}
 \end{cases}
\end{equation}
is invariant under legal mutations.  Indeed a source or sink just
reverses its incident edges.  At the middle vertex of a directed path
in an acyclic triple, let $u,v$ be the products on the two legs.  The
new opposite product increases by $uv+p+q$, and the two cycle
products become $uv+p,uv+q$ in some order.  For a cycle remaining a
cycle, the three quantities $H,p,q$ change by the same increment up
to interchanging $p,q$, by multiplication in the mutation formula.
The inverse step accounts for the remaining case.

\begin{lemma}\label{lem:dywords}
Suppose $P$ is connected and TSSS and has a low pair.  Choose a word
$w_0$ taking $P$ to an acyclic matrix, and let $c$ be a topological
ordering of the latter, read as successive source mutations.  All
terminal data of words in $T$ whose terminal principal matrix has
a low pair are represented, up to simultaneous relabelling in $T$, by
\begin{equation}\label{eq:dywords}
 w_0 c^n w_1,\qquad n\in\Z .
\end{equation}
An inverse word is read in reverse order.  One may take for $w_1$ all
source and sink words of length at most four followed by an arc of a
low pair polygon at the resulting matrix.  Both parts may be empty.
The word $w_0$ can itself be taken on the initial low pair.
\end{lemma}

\begin{proof}
A zero pair already gives an acyclic triple.  For any other low pair,
Lemma~\ref{lem:polygon} gives an acyclic phase of its polygon.

Consider a word between acyclic triples.  On any cyclic state its
height $H$ exceeds both numbers in \eqref{eq:dyK}, whereas at acyclic
states $H$ is at most either of them.  Cancel adjacent equal letters.
If cycles occur, take the first occurrence of the largest cyclic
height.  Let the incoming and outgoing letters be $i,j$.  From the
peak the step at $i$ strictly decreases height and the step at $j$
does not increase it.  For a cycle becoming acyclic the change in
height is still $\delta_k$ at the mutated vertex $k$, since the new
opposite product is the old one plus the product of the two leg
products minus $p+q$.
Thus Lemma~\ref{lem:triangle} gives $m_{ij}<4$.
The height table following Lemma~\ref{lem:polygon} puts the peak at a
maximum of this polygon.  Any second maximum is the outgoing endpoint
of the two steps.  Replace the two steps by the complementary arc.
Every new interior height is strictly smaller.  For a pentagon
relabel the subsequent letters by the interchange of its two ends.
The polygon identity also acts on both outside rows.  Cancel any
new adjacent equal letters.  The largest cyclic height and its
multiplicity decrease in lexicographic order,
so this procedure removes all cycles.  A mutation between acyclic
triples must be at a source or a sink.

When the support is complete the source and the sink are unique.
Changing from sources to sinks, or conversely, would immediately
undo the last step.  Hence a reduced word is a succession of full
turns and a prefix of the next turn in one of the two directions.
On a path the leaves commute.  In each run of leaf mutations reduce
the two counts modulo two, cancelling adjacent equal letters until
no further reduction is possible.  Between consecutive occurrences
of the middle vertex both leaves must occur,
since one would make the middle vertex neither a source nor a sink,
and zero would allow cancellation.  Before the first mutation of
the middle vertex, the leaves to be flipped are precisely those
pointing to it if it is to be a source, or those pointing away from
it if it is to be a sink.  The word through its last occurrence is
therefore a prefix of repeated turns in one direction, up to commuting
leaves.  At most two leaf mutations remain.  This gives the bound four,
also when the middle vertex is absent.  To finish, go from the given
terminal matrix to an acyclic one on its low pair and use the result
just proved between the two acyclic matrices.  Reverse the last arc.
\end{proof}

\begin{lemma}\label{lem:dyactive}
Suppose the initial matrix lies in $\mathcal R$ and $P$ is connected.
At every terminal matrix of
\eqref{eq:dywords} the third vertex of $T$ is active for each low
pair in $T$.  An incident low pair at $h$ thus makes this a switching
state.  At a nonswitching such matrix both kinds of exit are high
vertex steps, and the matrix is not uniform.
\end{lemma}

\begin{proof}
By activity, somewhere on the initial polygon two pairs in $T$ are
low.  Move to an acyclic phase on one of them in which the third row
on the pair is nonnegative.  For a zero pair the two endpoint
mutations simply change signs there.  Otherwise, if both other
products at this phase were high, Lemma~\ref{lem:polygon} would keep
both high throughout the polygon.  So the acyclic triple has at least
two low pairs.  The proof of Lemma~\ref{lem:dywords} shows that all
acyclic triples reached in $T$ have the same multiset of products.
Now pass from any terminal low pair to an acyclic phase on it.
This proves activity.  A low pair at $h$ either is disjoint from the
chosen pair or makes $h$ active as well.  Without such a pair, $h$
is high, and to make $T$ all high one must mutate opposite its only
low pair.  This vertex is also high.  The uniform position is excluded
by activity and the high products along its entire low pair polygon.
\end{proof}

\subsection{Successive turns}

In a topological order put
\[
 P=\begin{pmatrix}0&a&d\\-A&0&b\\-D&-B&0\end{pmatrix},
 \qquad S=aA+bB+dD,\qquad
 \alpha=S+abD-3,\quad \beta=S+ABd-3 .
\]
Here $B$ in the array denotes the absolute value in position $(3,2)$.
The six weights are nonnegative, with the two entries of each pair
vanishing together.  Reversing the order and negating the full matrix
treats negative powers.  Replacing $P$ by $P^*$ treats the second row.

Write $L,U$ for the strictly lower and upper parts of $|P|^t$,
where absolute values are entrywise.  Let $x_{n,i}$ be the value of
the $i$th coordinate of $r$ immediately before its mutation on turn
$n$, starting with turn zero.  Regard $x_n$ as a column and put
$z_n=[x_n]_+$, $u_n=[-x_n]_+$.  The source rule changes the sign of
the chosen coordinate and adds $|P_{ij}|[r_i]_+$ to coordinate $j$.
Between two choices of the same vertex each other vertex contributes
once.  Thus
\begin{equation}\label{eq:dyturn}
 x_{n+1}+x_n=U z_n+L z_{n+1},\qquad r_n^t=x_n-Lz_n ,
\end{equation}
where $r_n$ is the row at the start of the turn.
On the nonnegative branch the transition and its characteristic
polynomial are
\begin{equation}\label{eq:dyspec}
 C=(I-L)^{-1}(U-I),\qquad
 f(s)=\det((s+1)I-sL-U)=s^3-\alpha s^2-\beta s+1 .
\end{equation}
For connected $P$ the possibilities are a path with products $1,1$
or $1,2$, the case $\alpha=\beta=1$, and the case
$\alpha,\beta\ge2$.  Indeed on a path the parameters both equal
$S-3$, and on a complete support $S\ge3$ with equality only for unit
weights.  Call the three cases finite, affine and wild, respectively.

\begin{lemma}\label{lem:dyturn}
In the finite case the row returns after six turns for $1,1$ and
four for $1,2$.  For integral rows in the affine and wild cases $x_n$ is
eventually nonnegative.  In the wild case each coordinate tends to
positive infinity for any nonzero integral row.
\end{lemma}

\begin{proof}
For the finite case a cyclic change of the starting phase conjugates
the turn by an invertible row mutation, and leaves commute.  Take the
leaves first, in a path numbered $1,2,3$ with centre $2$ and products
$1,m$.  In row coordinates $(x,y,z)$ multiply the last entry by
$|P_{32}|$ before denoting it by $z$.  The turn has the form
\[
 \Phi(x,y,z)=([v]_+-x,-v,m[v]_+-z),\qquad
 v=y+[x]_++[z]_+.
\]
Here are subdivisions of the eight coordinate octants on which
$\Phi$ permutes the cones.  Letters denote rays with the indicated
generators.  An instruction $ij\mapsto k$ inserts the vector
$k=i+j$ and replaces every cone $ij\ell$ containing that edge by
$ik\ell,kj\ell$.  This covers the cone by comparing the coefficients
of $i$ and $j$.
\[
\begin{array}{c|ccc|l}
m & (e_1,-e_1)&(e_2,-e_2)&(e_3,-e_3)&\text{successive insertions}\\ \hline
1&(a,f)&(g,i)&(d,c)&ai\mapsto e,\ di\mapsto b,\ ed\mapsto h\\
2&(a,d)&(e,h)&(i,l)&ah\mapsto c,\ ih\mapsto k,\ ik\mapsto b,\\
 &&&&ci\mapsto j,\ ji\mapsto f,\ cb\mapsto g
\end{array}
\]
The resulting triples of rays and the permutations of
their generators are
\[
\begin{array}{c|l|l}
m &\text{triples}&\Phi\\ \hline
1&ace,acg,adg,adh,aeh,bdf,bdh &(abcdef)(ghi)\\
 &beh,bei,bfi,cei,cfg,cfi,dfg&\\
2&acj,acl,aei,ael,afi,afj,bdi,bdk,bfi,bfj &(abcd)(efgh)(ijkl)\\
 &bgj,bgk,cgj,cgk,chk,chl,dei,del,dhk,dhl&
\end{array}
\]
Indeed $x,z$ have constant weak signs on each octant.  The values of
$v$ on the rays in alphabetical order are
$(1,0,0,1,0,0,1,1,-1)$ and
$(1,1,0,0,1,2,1,-1,1,1,0,0)$, respectively.
Each triple has only one weak sign for $v$.  Substitution in $\Phi$
gives the displayed permutations, which preserve the lists of
triples.  Linearity on each cone now proves the periods.

Suppose next that $P$ has a pair of product $pq\ge4$.  Extract the
successive pre-mutation values $X_k$ on its two ends, with
contribution $p$ from the first to the second and $q$ in reverse.
Set $X_{2j}=\sqrt q\,V_{2j}$, $X_{2j+1}=\sqrt p\,V_{2j+1}$.  After
the first two values,
\[
 V_{k+1}+V_{k-1}=\sqrt{pq}\,[V_k]_++I_k,\qquad I_k\ge0 ,
\]
where $I_k$ comes from the third vertex.  Hence the differences of
$V_k$ are nondecreasing.  A positive difference forces divergence to
positive infinity.  Otherwise the sequence is nonincreasing and
nonnegative, since two neighbours of any term have nonnegative sum.
Its values in a bounded interval belong to a finite set, so it is
eventually constant.  Then $I_k=0$ eventually, forcing the third
coordinate to be eventually nonpositive by connectedness.  Its
successive values have nonnegative sum by \eqref{eq:dyturn}, hence
are eventually zero.  The same equation at the third vertex forces
the constant to be zero.  This is possible only for the zero row
by invertibility.  In the divergent case the two ends eventually
increase strictly.  The sum of successive values at the third vertex
is then a strictly increasing integer, as it is a fixed positive
combination of one or both sequences with fixed shifts.  Subtracting
consecutive sums shows that both parity subsequences there diverge.

If all products are at most three, write $t$ for the backward shift.
Equation \eqref{eq:dyturn} gives
\[
 F(t)z=(1+t)u,\quad F(t)=(1+t)I-L-tU,\qquad
 \det F(t)=1-\alpha t-\beta t^2+t^3 .
\]
Every coefficient of $G=(1+t)\adj F(t)$ is nonnegative.  A diagonal
entry is $(1+t)(1+(2-m)t+t^2)$ with opposite product $m\le3$.
The other entries are sums of a single weight times $(1+t)^2$
and a two-step product times $1+t$, each multiplied by a power of $t$.
Since $G(0)$ has diagonal one, for $n\ge3$ we get
\[
 z_{n,i}-\alpha z_{n-1,i}-\beta z_{n-2,i}+z_{n-3,i}
      =(Gu)_{n,i}\ge u_{n,i}.
\]
For $\alpha,\beta\ge1$ the nonnegative integers
$z_{n,i}+z_{n-1,i}$ therefore have nondecreasing differences.
They eventually increase strictly or are constant.  In the former
case $z_{n,i}-z_{n-2,i}\ge1$ eventually.  In the latter case $u_{n,i}$
is eventually zero, as is
$(\alpha-1)z_{n-1,i}+(\beta-1)z_{n-2,i}$.
For $\alpha,\beta\ge2$ this forces the coordinate to vanish, and
\eqref{eq:dyturn} propagates vanishing to all neighbours.  This
proves the assertions.
\end{proof}

In the affine case $f(s)=(s-1)^2(s+1)$.  In the wild case the three
roots are
\[
 \eta<0<\mu<1<\lambda,\qquad \mu<|\eta|<\lambda .
\]
Indeed $f(0)>0>f(1)$, $f(-\mu)=2\mu(\beta-\mu^2)>0$ and
$f(-\lambda)=2-2\alpha\lambda^2<0$.  Thus for fixed data the signs
of the linear branch can be checked for all turns.  After division
into parities all entries and polynomial expressions in them are
finite sums $p_j(n)\gamma_j^n$ with distinct positive real algebraic
$\gamma_j$ and polynomial $p_j$ over the real algebraic numbers.
Discard vanishing terms and use the highest degree at the largest
base.  After division by that leading term the errors are bounded
by a sum of terms $K/n$ and $K n^d \rho^n$ with $0<\rho<1$.
For the latter use $\rho(1+1/n)^d<1$ and then test successive
integers until the total bound is less than one.  Check the initial
interval exactly.  The same test applies inductively to each
piecewise linear step of a fixed tail.  In particular the start of
the linear branch may be supplied with the record and checked by
\eqref{eq:dyturn}.

\subsection{Leading terms at a low pair}

The following calculation applies to either row.  In the wild case,
for a nonzero integral row, the coefficient of $\lambda^n$ in the
eventual linear recurrence for $x_n$ is nonnegative and nonzero.
Indeed a negative component contradicts eventual positivity, and
without this term only the alternating root and the root less than
one would remain, contrary to Lemma~\ref{lem:dyturn}.
The eigenvector equations and connectedness make all components
strictly positive.

\begin{lemma}\label{lem:dylead}
For a connected wild triple with a nonzero integral outside row,
after any tail in
\eqref{eq:dywords} every coordinate of the outside row has a nonzero
leading coefficient at $\lambda^n$ as $n\to+\infty$.
The same holds for the action of the tail on the positive leading
eigenvector in pre-mutation coordinates.
\end{lemma}

\begin{proof}
A source can be moved to the front of a topological order by
interchanging consecutive nonadjacent vertices.  Its mutation moves
it to the end of the order.  For a sink use the inverse operation.
Thus any bounded source and sink tail just changes the starting phase
in the repeated topological order, allowing commutations and a bounded
change in turn number.  More explicitly the source to be moved can
be placed first in each repeated copy without changing any complete
turn.  For a sink place it last and undo that last letter.  This
argument iterates for each of the finitely many moves.  The leading
pre-mutation components are still positive, since each is the same
component from a bounded shift of the original turns.  A commutation
does not change either pre-mutation value, and a cyclic shift preserves
the two directed products in $\alpha,\beta$.

Choose the low pair on which the final arc is made, using any low
pair for an empty arc.  By moving the sinks following the third
vertex to the front, we may put this vertex last.  These extra
letters are in the pair and their inverses can be absorbed in the arc.
Denote the order by $u,v,w$ and use the array $P$ above in this order.
Write $X,Y,Z$ for the leading pre-mutation components in this phase,
with $Z$ local to this calculation.  Then
\begin{align}
 (\lambda+1)X&=AY+DZ,\qquad
 (\lambda+1)Y=\lambda aX+BZ,\notag\\
 (\lambda+1)Z&=\lambda dX+\lambda bY .
 \label{eq:dyeigen}
\end{align}
The actual leading row is $(X,Y-aX,-Z/\lambda)$.
All finite tail maps are continuous and positively homogeneous, so
their action on leading terms is computed by the same row rules.

If $aA>0$, then
\[
 \frac{Y}{X}=\frac{\lambda aD+B(\lambda+1)}
                   {D(\lambda+1)+AB}.
\]
The determinant of this fractional linear expression is
$aD(D+AB)+AB^2>0$.  The root $\lambda>1$ is irrational by the rational
root test.  Hence the ratio of the first two entries is irrational.
Every mutation in the pair acts on these two entries by an integral
unimodular matrix on the chosen branch, so neither can vanish.

For $\alpha\ne\beta$, the cubic has no root $\pm1$ and is irreducible
over $\Q$.  The entries of its eigenvector $v$ are linearly independent
over $\Q$.  Indeed the rational rows $u$ satisfying $uv=0$ form
a proper subspace stable under $u\mapsto uC$ since $Cv=\lambda v$.
A nonzero such subspace would factor the characteristic polynomial
over $\Q$.  The change $I-L$ to the
actual row and each branch of a row mutation are invertible over
$\Q$.  Thus the third entry cannot vanish either.

For $\alpha=\beta$ the relation $abD=ABd$ makes $P$ of rank two.
Let $k$ generate its integral kernel.  In a mutation at $i$ write
$r'=rR$, where $R$ is the identity except that its $i$th row has
diagonal $-1$ and off-diagonal entries $[\varepsilon P_{ij}]_+$,
with $\varepsilon=1$ if $r_i\ge0$ and $-1$ otherwise.
Then $R^2=I$ and $P'=EPR$ with $E$ invertible, as is seen by
taking the $i$th column of $E$ to have diagonal $-1$ and other
entries $[-\varepsilon P_{ji}]_+$.  Thus $Rk$ generates the new
kernel and $r'Rk=rk$.  After a turn the kernel generator is $\pm k$,
so the leading row annihilates it.  This also follows for a pure
eigenvector since a turn multiplies the row by $\lambda>1$.
Orthogonality persists along the arc.  The final kernel vector has
nonzero $w$ coordinate since the pair is invertible.  Its other
coordinates cannot both vanish since connectedness is preserved
by mutation, as follows by reversing a mutation of a disconnected
matrix.  A zero third entry of the leading row would now make the
ratio of the first two rational.

If $aA=0$, the two leaves $u,v$ commute.  Their entries are
$\pm X,\pm Y$.  The four possibilities at $w$ are
\[
 -Z/\lambda,\quad dX-Z/\lambda,\quad bY-Z/\lambda,\quad Z .
\]
Here $X/Z=D/(\lambda+1)$ and $Y/Z=B/(\lambda+1)$.
A vanishing middle term would give $\lambda(dD-1)=1$ or
$\lambda(bB-1)=1$, again impossible.
\end{proof}

\begin{lemma}\label{lem:dyexits}
Suppose the triple of Lemma~\ref{lem:dywords} is wild and both
outside rows are nonzero, with matching signs at all low end states.
For fixed data and sufficiently large $|n|$, both kinds of exit in
\eqref{eq:dywords} are excluded by Corollary~\ref{lem:prune}.
In the test for an internal exit, the limiting cancellation ratios
on each directed triangle containing $h$ are strictly less than
$1/2$.
\end{lemma}

\begin{proof}
Work first in the positive direction.  By
Lemma~\ref{lem:dylead} the absolute entries on every pair incident
with $h$ tend to infinity.  The opposite entries are fixed for each
tail, so the step at $h$ satisfies \eqref{eq:cut}.  If $h$ is a source
or sink, the opposite triple is TSSS.  To make the triple all high
one must mutate at $w$ opposite the unique low pair $uv$, with a
directed two-step path through $w$ between $u$ and $v$.  The
condition for the internal triangle follows from
Lemma~\ref{lem:triangle}, since the opposite pair is low.
For the remaining triangles consider one row and the limiting ratio
\[
 \frac{|r_i|}{|r_w|\,|P_{wi}|},\qquad i\in\{u,v\},
\]
where the entries in this fraction are taken after the arc and the
row is replaced by its leading term.  The other ratio is obtained by
duality.  Use the phase and notation of \eqref{eq:dyeigen}, and set
\[
 m=aA,\quad p=dD,\quad q=bB,\quad E=(\lambda+1)^2-m\lambda .
\]
Solving the first two equations gives
\begin{equation}\label{eq:dyXY}
 \frac{X}{Z}=\frac{D(\lambda+1)+AB}{E},\qquad
 Y-aX=\frac{BZ-aX}{\lambda+1}.
\end{equation}
We have $\lambda>\alpha$ by the cubic, and
$\lambda\ge(3+\sqrt5)/2$ by comparison with $\alpha=\beta=2$.

Start the polygon at $u$, then mutate $v$.  Before these two steps
$w$ is a sink and afterwards it is a source in the triple.
After the first step the row in order $v,u,w$ is
$(Y,-X,dX-Z/\lambda)$.  An exit requires $p,q\ge4$.  Then
$DZ/(\lambda X)\le1+1/\lambda<2$, so the last entry is positive.
The only possible cycle through $h,w$ uses $u$, and its ratio is
$1/(p-DZ/(\lambda X))<1/2$.  If $m=0$ the only other possibility
is the single step at $v$, for which the leaves are interchanged.

Let $m>0$, and write $\sqrt m=2\cos\theta$ with
$\theta=\pi/l$, $l=3,4,6$.  Swap the two positions after each step
so that the arrow goes from the first to the second.  Number the
remaining phases by $j=0,\ldots,l$, starting after the first two
steps.  Put $a_j=a$ for even $j$ and $a_j=A$ for odd $j$.
The row of $w$ on the two positions is $(W_j,-W_{j-1})$, where
\[
 W_{-1}=-B,\quad W_0=D,\quad W_{j+1}=a_j[W_j]_+-W_{j-1}.
\]
For $1\le j<l$, $W_j,W_{j-1}\ge0$ by the sine formula.
In particular
\[
 W_{l-1}=B,\qquad W_{l-2}=D+AB,\qquad
 W_{l-3}=aD\quad\text{if }B=0,\ l\ge4 .
\]
The last formula follows by reversing the recurrence at $l-2$
when $B=0$.  The leading outside entries on these positions are
$(R_j,-R_{j-1})$ with the same recurrence, starting from
$R_{-2}=X,R_{-1}=Y$.  For its evaluation put
$\rho_j=\sqrt A$ for even $j$, $\rho_j=\sqrt a$ for odd $j$,
$x=X/\sqrt A$, $y=Y/\sqrt a$.  Until the first nonpositive term,
including that term,
\begin{equation}\label{eq:dysine}
 \frac{R_{k-2}}{\rho_{k-2}}=
 \frac{\sin(k\theta)y-\sin((k-1)\theta)x}{\sin\theta}
 \qquad(k\ge1).
\end{equation}
Write $Z_j$ for the leading outside entry at $w$ and
$W_j^*$ for the magnitude opposite $W_j$.  Since $W_j\ge0$ for
$0\le j<l$, the row rule and restoration around the polygon give
\[
 Z_0=Z,\qquad Z_{j+1}=Z_j-[-R_j]_+W_j^*,\qquad Z_l=-Z/\lambda .
\]
For $1\le j<l$ and $Z_j>0$, a cycle through $h,w$ requires
$R_j<0$ and uses the first position, since only that position
can receive an arrow from $w$.

Suppose $B>0$.  We have $\lambda+1>m+aD/B$.
For $D=0$ use $m\le3$, and otherwise use $p,q\ge1$ and
$\lambda>\alpha=m+p+q+qaD/B-3$.
Thus \eqref{eq:dyXY} gives $Y>aX$ and $y>\sqrt m\,x$.
The ratios $\sin((k-1)\theta)/\sin(k\theta)$ increase up to
$\sqrt m$ at $k=l-1$.  Consequently $R_j>0$ for $0\le j\le l-3$,
and the last two terms are
\[
 R_{l-2}=-X,\qquad R_{l-1}=-(Y-aX).
\]
Here the parity factors for odd $l$ coincide because $a=A=1$.
At $l-2$ we still have $Z_{l-2}=Z$, so the ratio satisfies
\[
 \frac{X}{(D+AB)Z}\le\frac{\lambda+1}{E}.
\]
For $m\le2$ this is less than $1/2$ since
$E-2(\lambda+1)=\lambda^2-m\lambda-1>0$.
For $m=3,D>0$ both $\alpha,\beta\ge3$, hence
$\lambda\ge2+\sqrt3$ and the same difference is positive.
For $m=3,D=0$ the ratio is $1/E<1/2$.

At $l-1$ the leg from $w$ has weight $B$, with opposite weight
$b$, and $q\ge4$ is required.  Reversing the last mutation from
phase $l$ gives $Z_{l-1}=b(Y-aX)-Z/\lambda$.
Write $\tau=aX/(BZ)$.  Since $\lambda>m+1+4aD/B$,
\[
 \tau=\frac{(aD/B)(\lambda+1)+m}{E}
 <\frac{(\lambda-m-1)(\lambda+1)+4m}{4E}
 <\frac{\lambda-1}{2\lambda}.
\]
Indeed after clearing the denominators the last difference has
numerator $(\lambda+1)(\lambda^2-m\lambda+\lambda-2)>0$.
Thus $BZ/(\lambda(Y-aX))=(1+1/\lambda)/(1-\tau)<2$.
The outside entry at $w$ is positive and the ratio is
$1/(q-BZ/(\lambda(Y-aX)))<1/2$.

Finally let $B=0$.  Now $D>0$, $Y=aX\lambda/(\lambda+1)$.
For $0\le j\le l-4$ the terms in \eqref{eq:dysine} are positive,
since the largest required sine ratio is
$(m-1)/\sqrt m$ and $\lambda+1>m$.  The formula and the next
nonlinear step give
\[
 R_{l-3}=-\frac{aX}{\lambda+1},\qquad
 R_{l-2}=-P_0,\qquad P_0=X\left(1-\frac m{\lambda+1}\right).
\]
At $l-3$ there is no exit if $l=3$ since $w$ is a source in $T$.
Otherwise $Z_{l-3}=Z$ and the ratio is
$X/((\lambda+1)DZ)=1/E<1/2$.
At $l-2$ we need $p\ge4$, whence $\lambda>m+1$.
As $W_{l-1}=0$ and $W_{l-2}^*=d$, we have
$Z_{l-1}=-Z/\lambda$ and $Z_{l-2}=dP_0-Z/\lambda$.  Since
\[
 \frac{DZ}{\lambda P_0}
 =\frac{E}{\lambda(\lambda+1-m)}
 =1+\frac{\lambda+1}{\lambda(\lambda+1-m)}<2,
\]
this entry is positive and the ratio is
$1/(p-DZ/(\lambda P_0))<1/2$.  At $l-1$ the missing edge precludes
the exit.  This exhausts the polygon.  Negation and reverse order
give the other direction of turns.
\end{proof}

\section{Finite descriptions of the three-vertex records}
\label{sec:dyrecords}

We use $\mathcal R$ to prove existence of records.  Verification
uses only the indicated identities, inequalities and finite words.

\subsection{Individual records}

In \eqref{eq:dywords} one can check the acyclic phase by a word on
the low pair.  A legal acyclic phase makes the internal triple TSSS
by the acyclic theorem and reversibility.  Check both rows for equal
signs, including equal zero positions, at every listed end state.
In the finite case Lemma~\ref{lem:dyturn} leaves only finitely many
turns.  In the wild case use the eventual sign check following that
lemma, including the exit conditions of Lemma~\ref{lem:dyexits}
on the two tails.  In the affine case the same check gives a finite
set and finitely many integral affine rays.  Indeed on either end,
by \eqref{eq:dyspec},
\[
 (C^2-I)^2=0,\qquad C^{2j}=I+j(C^2-I).
\]
The two parities and any fixed subsequent mutations are therefore
affine on each tail, after removing a finite prefix.  The slopes and
constant terms are integral by taking differences of consecutive
values.  On these rays the exit tests, including \eqref{eq:cut},
reduce to signs of univariate polynomials, after taking the signs
before squaring.  A reference is needed at each exit not excluded
by the tests.  By Lemma~\ref{lem:dyactive} and
Proposition~\ref{prop:retain}, on the entire orbit $\mathcal R$
the nonswitching states needing such references form a finite set.
In particular every nonconstant affine tail needing a reference
is eventually switching.

If the triple is disconnected in $\mathcal R$, it consists of an
isolated vertex $p$ and a pair $ij$ with $p$ joined only to $h$ in
the full graph.  Indeed three isolated vertices would make the full
graph acyclic.  The other three vertices $h,i,j$ must form a cycle.
The initial low pair in $T$ is $pi$ or $pj$, since $ij$ has product
greater than four by Lemma~\ref{lem:pendant}.  Its nonswitching
property makes all three pairs at $h$ high.  In fact a low pair at
$h$ either is disjoint from the initial pair or makes $h$ active.
Mutation at $p$ commutes with the other two, so it suffices to take
zero or one occurrence of $p$ and the two-sided alternation on $ij$.
Both rows are checked by the second-order formulas in
Lemma~\ref{lem:pendant}, using the exponential sign test above to
verify the branches, signs and exit inequalities.  The only exit is
at $h$.  The two legs from $h$ to $i,j$ grow in both directions,
and the leg to $p$ remains high.  Thus this exit satisfies
\eqref{eq:cut} at both ends, since its only cycle has fixed opposite
pair and both legs tend to infinity in each entry.  There are only
finitely many such alternating orbits by Lemma~\ref{lem:pendant}.
Furthermore, on their ends the only low pairs are $pi,pj$,
and neither is switching.  Their polygons involve at most one
mutation at $i$ or $j$ besides the independent flip at $p$, so all
pairs at $h$ stay high there.  Hence this disconnected case is
needed at only finitely many switching states.

\subsection{Affine triples on a chart}

Consider a chart containing infinitely many switching states of
$\mathcal R$.  Call a parameter value \emph{actual} if its matrix
lies in $\mathcal R$.  A fixed word in the chart has eventually fixed
branches since its entries are polynomials in the parameter or
Laurent polynomials in a positive power variable.  The same applies
to signs, comparisons with fixed bounds, and the finitely many tests
on the low polygons.  We can therefore fix the triple under
consideration, now connected, and a word reaching an acyclic phase with two low
pairs by Lemma~\ref{lem:dyactive} and its proof.  The two low pairs
have eventually constant entries.  The third pair is fixed or its
product tends to infinity.  Indeed any bounded entry here converges
and is integral at the actual parameter values, so is constant on
an infinite set and hence identically constant.

A strictly negative pre-mutation value during a source turn gives
a source in the whole graph of degree at least two, because the
triple is connected.  In the other direction apply the same test
after negation and reversing the order.  Call either occurrence
an event.  By Lemma~\ref{lem:invar}, the full matrices of
$\mathcal R$ at events form a finite set.  In particular, for an
unbounded principal triple, events are impossible for all sufficiently
large actual parameters, since the absolute weights of the triple
do not change under source and sink mutations.

For a fixed affine triple the following dichotomy holds.  In the
absence of events, all forward pre-mutation coordinates on the whole
two-sided line of turns are nonnegative.  At a backward step the
coordinate immediately after undoing a mutation is the negative
of the coordinate just before that backward step.  Thus the same
linear branch holds in both directions, also at zero.  Since
$x_{2j}=x_0+j(C^2-I)x_0\ge0$ for all $j\in\Z$, we have
$(C^2-I)x_0=0$.  Both rows return after two turns.  If this happens
at infinitely many actual parameters the two-turn identity holds
on the whole tail, by polynomial identity on the eventual branches.

Otherwise, except at finitely many actual parameters, a word inside
the triple brings the full matrix to one of the finitely many event
matrices.  Use as representatives just those that occur.  The whole
three-vertex orbit of each such representative is covered by its
individual record.  To see this, the two numbers in \eqref{eq:dyK}
equal four, since $S+abD=S+ABd=4$ at the acyclic phase.  Just before
a first step making the triple all high there would be two high legs
of products $p,q$ and a low opposite product $m$.  In the acyclic
case \eqref{eq:dyK} would give at least eight.  On a cycle the equal
products in the two senses are $\sqrt{pqm}$, so
\[
 p+q+m-\sqrt{pqm}\ \ge\
 (1-\sqrt m/2)(p+q)+m\ \ge\ 8-4\sqrt m+m>4 ,
\]
again impossible.  Thus all states in this orbit have a low pair.
A reference to a representative's record is verified by matching
the given entry to one of its end states for the same triple.
Mutation is invertible on the internal triples and on each outside
row, so every subsequent terminal datum is covered.  Such a
representative's record is expanded independently by
\eqref{eq:dywords}, including all its exits.

\subsection{Wild triples on a chart}

Use $t$ for the real variable in a polynomial or a Laurent polynomial
on the chart.  In the first case the values of interest are integers
and in the second they are $t=\rho^k$ with $k$ integral and $\rho>1$
algebraic.

\begin{lemma}\label{lem:dyrect}
For a connected wild triple on a chart as above, there exist
$T_0,N_0$ such that at all chart values $t\ge T_0$ and all
$|n|\ge N_0$ the two rows
in all the end states of \eqref{eq:dywords} have matching signs
and both exits, whenever present, satisfy the pruning test.
These statements admit finite checks on this whole range.
\end{lemma}

\begin{proof}
There is a fixed word in the triple which ends with a low pair
in the triple and a low pair incident with $h$.  Indeed if the latter
pair is absent initially, all low pairs lie in $T$.  On the polygon
of a switching pair in $T$, a pair at $h$ must become low by the
definition of switching.  Among finitely many such words one works
at infinitely many actual values and hence on a tail.  This
observation also applies starting at the chosen acyclic phase, by
first undoing the word to that phase.

When the acyclic triple is fixed, only finitely many actual values
on the chart can have events.  From each of the finitely many event
matrices, Lemmas~\ref{lem:dywords} and \ref{lem:dylead} give only
finitely many end states with both kinds of low pair just described,
since the three entries of each row grow on both tails.  Undoing
the fixed word gives only finitely many chart matrices.  The chart
has an inverse parameter reading, hence these correspond to finitely
many values.  The unbounded case was settled before the affine
dichotomy.  We can now use the two-sided linear branch at all large
actual values.

Work in one direction, on one row.  For each pre-mutation coordinate
and each fixed row transformation after the turns, on a specified
linear branch the expression has the form
\begin{equation}\label{eq:dyexp}
 A_\lambda(t)\lambda(t)^n+
 A_\eta(t)\eta(t)^n+A_\mu(t)\mu(t)^n,\qquad n\ge0 .
\end{equation}
The coefficients come from the three projections
$\prod_{s\ne r}(C-sI)/(r-s)$, with $r,s$ among the roots in
\eqref{eq:dyspec}.  To return to the actual row first apply $I-L$.
At each actual value the leading vector is positive in pre-mutation
coordinates and has no zero component in any low end state, by
Lemmas~\ref{lem:dyturn} and \ref{lem:dylead}.  In using
\eqref{eq:dyexp} for a tail choose each branch in succession by the
sign of the leading coefficient at the mutated coordinate.  Every
intermediate state of the source and sink tail and the polygon arc
has a low pair.  For a source and sink prefix this follows because
those steps preserve the products.  Thus the leading terms are
nonzero at every step.  Their signs stabilize with $t$ since they
are real algebraic functions on the eventual branches.  In detail,
the roots are specified by the cubic and their ordering.  Each
comparison of such expressions gives a semialgebraic subset of the
real line, hence a finite union of intervals and points.  Nonvanishing
at an unbounded sequence of actual values implies nonvanishing on
a tail.  The signs for the two rows agree there, since for each
actual value they agree for arbitrarily large turn numbers.

First suppose the acyclic triple is fixed.  Let $D_0$ be the largest
power of $t$ in $x_0(t)$ for this row, and $V\ne0$ its coefficient.
Integrality and the nonzero row imply $D_0\ge0$.  For each fixed
integer $j$, taking limits along actual values gives $C^j V\ge0$.
If $D_0=0$, $V$ is an integral vector by convergence and integrality.
If its projection to $\lambda$ vanished, then its projection to
$\eta$ would vanish by alternation and $|\eta|>\mu$.  This would
leave a nonzero integral vector converging to zero under positive
powers of $C$, which is impossible.

For $D_0>0$, a vanishing projection to $\lambda$ would again leave
only the $\mu$ eigenspace.  On reversing the turns and negating,
this is the positive leading direction for the reversed system.
In fact the reverse pre-mutation values are the preceding forward
values in reverse order, by the sign flip at each mutation.  Their
multiplier is $1/\mu$, the large positive root of the reciprocal
cubic.  Connectedness in the eigenvector equations makes the
components positive.  Take the fixed word from the acyclic phase
to the state with both a low internal and a low outside pair
described at the start of the proof.  By Lemma~\ref{lem:dywords}
it acts, up to relabelling, by a
fixed number of turns and a low tail, now in the reversed system.
A fixed number of turns in either direction just rescales the
eigenvector.  By Lemma~\ref{lem:dylead} every terminal leading
coordinate is nonzero.  On dividing by $t^{D_0}$ this is also the
limit of the actual row transformed by the fixed word, by continuity
and positive homogeneity.  The coordinate incident with the low
outside pair is bounded by three before division, a contradiction.

The leading projection of $V$ is therefore positive in each
pre-mutation coordinate.  Lemma~\ref{lem:dylead} gives a nonzero
leading projection for each coordinate after every relevant tail
prefix.  With constants $c,K>0$ this proves
\[
 |A_\lambda(t)|\ge c t^{D_0},\qquad
 |A_\eta(t)|+|A_\mu(t)|\le K t^{D_0}.
\]
Here the two rows may have different $D_0$.  The relative error
after retaining just the leading term in \eqref{eq:dyexp} is at most
$(K/c)\theta^n$ for $\theta=\max(|\eta|,\mu)/\lambda<1$.

Now suppose the product $H(t)$ of the third pair tends to infinity.
The other two pairs are low and constant, so
$\alpha,\beta\asymp H(t)$, since each entry of the third pair is
at most $H(t)$ at actual values and the low entries are at most three.
Also $H(t)\ge c t$ eventually by its positive integral degree.
The cubic and its reciprocal give
\[
 \alpha<\lambda\le\alpha+\beta/\alpha,\qquad
 \beta<1/\mu\le\beta+\alpha/\beta,\qquad
 |\eta|=1/(\lambda\mu).
\]
Thus $\lambda\ge c' t$ and
$\max(|\eta|,\mu)/\lambda\le K'/t$ for positive constants $c',K'$.
Every algebraic function used as a coefficient has a polynomial
upper bound in $t$ and, if eventually nonzero, an inverse polynomial
lower bound for its absolute value.  Indeed take a polynomial
equation over the real algebraic numbers in $t$ and the function,
remove any common power of the function, and use the polynomial
root bound $1+\max_{i<d}|a_i/a_d|$ on $\sum_{i=0}^d a_i y^i$
and on the reversed polynomial.  Each nonzero coefficient polynomial
in $t$ has the sign and order of its leading term on a tail.
Consequently the relative error is bounded by
\begin{equation}\label{eq:dyerror}
 K_1 t^{K_2}(K'/t)^n .
\end{equation}
For any fixed positive integer $J$ take $T_0>(K')^2+1$ and
$N_0>2(K_2+J+1)$, increasing $T_0$ to absorb $K_1$.
This makes \eqref{eq:dyerror} less than $t^{-J}$ throughout the
stated range.

We give the precise exit checks.  In the fixed case the limiting
ratios through $w$ in Lemma~\ref{lem:dyexits} are independent of
the outside row, since the leading eigenspace is one-dimensional.
Their strict gaps below $1/2$ are therefore uniform.  In the varying
case each gap is an eventually positive algebraic function, by that
lemma at actual values and the one-variable sign test.  It is bounded
below by $c''t^{-j}$ for some $c''>0$ and integer $j\ge0$.
With relative errors at most $\epsilon<1/2$ the ratios increase by
a factor at most $(1+\epsilon)/(1-\epsilon)\le1+4\epsilon$.
Choose the fixed-case bound smaller than half the least gap,
or take $J>j$ and increase $T_0$ to achieve the same inequality.
This verifies the external triangles for a step at $w$.  The internal
triangle satisfies \eqref{eq:cut} by Lemma~\ref{lem:triangle} at
the chart indices since the triple is known to be TSSS by the
fixed acyclic phase and the legal steps to it.  For
the step at $h$ the absolute outside entries can be made larger
than twice the largest absolute internal entry plus two.  In the
fixed case this follows from the lower bound
$c t^{D_0}\lambda^n/2$.  In the varying case the internal entries
after bounded words have polynomial growth, whereas the lower
bound for each outside entry is of the form
$c t^{-j'}(c't)^n/2$.  Increase $T_0$ so $c't\ge\sqrt t$ and
then increase $N_0$.  These bounds make all required legs high and
give the half-product inequalities at $h$.

For verification one supplies the two cutoffs, bounds and branches.
One can take integer cutoffs and exponents in the polynomial bounds,
and positive rational constants in these bounds by weakening them.
All comparisons of the indicated coefficients, root bounds and gaps
on a real half-line are first-order tests over the real algebraic
numbers.  They are decidable by quantifier elimination for real
closed fields.  For $0\le n<N_0$ verify the actual pre-mutation
branches and all end signs and exit tests directly as functions of
$t$, in both directions.  At each fixed $n$ the linear branch for
the turns holds on a tail since it holds on unboundedly many actual
values.  One may increase $T_0$ to take care of these finitely many
turns.  For $n\ge N_0$ the bounds for the pre-mutation values prove
positivity and inductively validate the linear recurrence.  Those
for successive tail prefixes similarly validate every selected
branch.  The tests for the two rows are made separately, with the
signs then compared.  The finitely many parameter values below the
cutoff that are needed can be treated by individual records.
\end{proof}

\subsection{Matching the charts}

\begin{proposition}\label{prop:tables}
There is a finite choice of ordinary records covering the switching
states of $\mathcal R$ and closed under the required steps and
three-vertex references up to a finite set of ordinary states of
$\mathcal R$.  The same finite set and the switching records suffice
as targets for the unexcluded exits of individual triple records
starting anywhere in $\mathcal R$.
\end{proposition}

\begin{proof}
Take the charts of Proposition~\ref{prop:switch}, including the
finitely many relabellings needed in Lemma~\ref{lem:dywords}.
Discard a chart with only finitely many actual switching states,
keeping these as singletons.  For the matrix $P_i(k)$ at index $k$
on chart $i$, put
\[
 S_i=\{k:P_i(k)\in\mathcal R\}.
\]
Use increasing indices on each tail, reversing the original
parameter where necessary.  The switching test is eventually true
on each retained chart by the sign test on fixed words.  Each matrix
on a tail determines its parameter, so a fixed word has unbounded
image along the actual indices, by invertibility and integrality.

We first identify the references needed at large indices.  High
vertices at a switching state are excluded except for finitely
many actual states by Proposition~\ref{prop:retain}.  The exclusion
test then holds on the whole tail.  A source or sink of degree three
cannot occur on an unbounded sequence by Lemma~\ref{lem:invar}.
A step at an end of a switching pair stays on its polygon and is
a fixed-word reference to another switching state.  A nonswitching
low pair without an active vertex would be the only low pair at
this state, contrary to switching.  Thus the remaining steps can
be treated by triple records.  The disconnected case contributes
only finitely many exceptions, as shown above.

For a finite triple the end states are given by fixed words.
For a wild triple Lemma~\ref{lem:dyrect} leaves only finitely many
turn numbers to consider, again giving fixed words.  The same holds
for an affine triple with the two-turn identity.  For every such
word the exit tests stabilize.  At an exit left over, refer to
the state just before that step.  By Lemma~\ref{lem:dyactive} and
Proposition~\ref{prop:retain} this state must eventually be switching
along the actual indices, since the finitely many possible
nonswitching exceptions have only finitely many preimages under
the word.  All these statements about fixed words extend by the
sign test to the full tail.  The last kind of reference is from
an affine triple to the individual record of one of the finitely
many event representatives.  We handle it separately below.

\smallskip
\indent\emph{Fixed words between charts.}
Write $Q_i(k)$ for the image of $P_i(k)$ by one of the required
fixed words, allowing a symmetry.  The inverse parameter expressions
of the chart are still available, by applying the inverse word.
At least one target chart has infinitely many coincidences
$Q_i(k)=P_j(l)$ with actual indices, by the finite covering.
Consider any such target.

For two linear charts, the inverse readings give
$l=f(k)$ and $k=g(l)$ with integer polynomials $f,g$.  Indeed a
primitive integral direction admits an integral linear functional
with value one on that direction, and every fixed mutation branch
is integral polynomial.  Hence $g\circ f$ equals the identity on an
infinite set, so both polynomials are linear.  Their slopes are
reciprocal integers and positive, hence both one.  Consequently
for some integer $c$ we have polynomial identity and, for all
large indices, the equivalence
\begin{equation}\label{eq:dyshift}
 Q_i(k)=P_j(k+c),\qquad
 k\in S_i\quad\Longleftrightarrow\quad k+c\in S_j .
\end{equation}
For the reverse implication use the inverse word on a member of
$\mathcal R$.  The inverse branches are fixed on the tail.

A linear and a hyperbolic chart cannot coincide infinitely often.
Otherwise the two inverse readings of the hyperbolic variable and
its reciprocal give polynomials in the linear index whose product
is identically one.  Both would be constant.  For two hyperbolic
charts write $z=\rho^k$, $z'=\sigma^l$.  In the same way $z'$ and
its reciprocal are Laurent polynomials in $z$ with product one.
Comparing the highest and lowest powers gives $z'=a z^d$.
Reading the other way gives reciprocal integer exponents, positive
since both variables become arbitrarily large.  Hence $d=1$ and
$a>0$.  Two matches give positive integers $r,s$ with
$\rho^r=\sigma^s$.  Taking $r$ minimal, every two matching pairs
of indices differ by a multiple of $(r,s)$, by division with
remainder.  Conversely every sufficiently large pair in this
progression matches, since substitution of $z'=az$ gives a Laurent
identity.  Each hyperbolic chart here is a fixed image of an actual
two-vertex orbit by Proposition~\ref{prop:switch}, so all sufficiently
large indices are actual.  Thus the finitely many matching
progressions cover the tail of the domain.  Subdivision by a common
multiple of their steps gives the required references.

\smallskip
\indent\emph{References involving individual affine records.}
For a chart requiring the event representatives, all sufficiently
large actual entries lie in their finitely many individual affine
rays and singleton sets.  Conversely every entry on those rays is
actual, since each representative was chosen in $\mathcal R$.
A hyperbolic chart has only finite intersection with such a ray,
by the polynomial product argument above.  In a linear chart meeting
$A+lV$ infinitely often, $V\ne0$, read $l$ by any nonconstant
coordinate of the ray.  This gives a rational polynomial in $k$,
and the chart reading gives $k$ as a polynomial in $l$.  The
composition is the identity, so both are linear, of positive slope.
Requiring integral indices yields exactly a progression on the
tail.  Hence $S_i$ in this case is eventually a finite union of
residue classes, and on each class one may refer to the matched
representative and its full triple record.

In the other direction an individual affine record may have a
nonconstant ray of end states requiring an ordinary switching
reference.  This ray consists of actual states.  The same argument
covers its tail by affine index matches to the linear charts,
allowing a step larger than one.  Only the matched classes in the
target are thereby known to be actual.

\smallskip
\indent\emph{Simultaneous choice of tails.}
For each required fixed word from a linear chart, choose one
matching linear chart as above.  Make a finite graph of these
charts with each chosen edge labelled by $c$ in
\eqref{eq:dyshift}, and allow its reverse with label $-c$.
References involving individual affine records are kept out of this
graph.  If a closed walk has nonzero total label $d$, then for
large $k$ membership in $S_i$ is equivalent to membership after
translation by $d$.  Thus $S_i$ is eventually periodic, and
\eqref{eq:dyshift} propagates the property along every path.
The same conclusion holds throughout a component with a chart
requiring event representatives.  In either case retain just the
actual residue classes on sufficiently far tails.  Every reference
crossing below a chosen cutoff concerns one of finitely many actual
states, which can be included separately.

In every other component the sum of labels on each closed walk is
zero.  Choose a base vertex and let $v_i$ be the label sum along a
path to $i$.  This is well defined and an edge $i\to j$ has label
$v_j-v_i$.  Take a common sufficiently large integer $K$ and keep
\emph{all} indices $k\ge K+v_i$ in chart $i$.  Every chosen
translation now maps the retained tail exactly onto its target
tail.  The sign identities, the two-turn tests when used, and
Lemma~\ref{lem:dyrect} have already verified the required conditions
throughout these tails.  This construction works even if the actual
sets $S_i$ in this component are sparse.

Finally, every actual switching state omitted by the cutoffs belongs
to one finite set.  Include it among the singleton states, together
with all nonswitching states requiring references at triple exits,
which were shown finite independently of the starting member of
$\mathcal R$.  A reference from any individual record to a switching
ray can be subdivided as above.  Its finite unmatched prefix, if
not covered by the selected charts, is contained in the same finite
set of omitted switching states.  All matches used here are verified
by polynomial or Laurent identities, integer progression inclusions,
and, for two hyperbolic charts, equality of specified powers of
positive algebraic numbers.  No test for membership in $S_i$ is
needed.
\end{proof}
\section{Termination in order four}\label{sec:endfour}

We study the direct steps between ordinary records. We first
consider states in $\mathcal R$ with all pairs high and with no
source or sink. These are strongly connected tournaments. In the
order \eqref{eq:normal} the oriented triangles are $123,124$.
Call $1,2$ the central vertices and $3,4$ the side vertices.
Negation followed by the order $2,1,4,3$ interchanges the roles
of the two central vertices and of the two side vertices.

\subsection{Breaking a cycle at a side vertex}

\begin{lemma}\label{lem:side}
Only finitely many of these states admit a mutation at a side
vertex breaking its oriented triangle.
\end{lemma}

\begin{proof}
By symmetry take the vertex to be $3$. The two signed magnitudes
on $12$ after mutation are $a-Bd,A-bD$. Thus $a\ge Bd,A\ge bD$.
Put
\[
 \alpha=Bd/a,\quad \beta=bD/A,\quad \gamma=Ce/a,\quad
 \delta=cE/A,\quad V=bf/c,\quad W=BF/C.
\]
Then $\alpha,\beta\le1$, $\alpha\beta=rv/u$, $u\ge rv\ge16$ and
$r/u,v/u\le1/4$. Grouping \eqref{eq:MNZ} by the terms in $f,F$
gives
\begin{equation}\label{eq:sideparts}
\begin{aligned}
 M&=H-u(\beta+\delta)+V(s-u\delta+u\alpha\delta/r),\\
 N&=H-u(\alpha+\gamma)+W(s-u\gamma+u\beta\gamma/r),\\
 Z&=ut+rL+sv-u(\beta\gamma+\alpha\delta)\\
  &\qquad{}+uV(\alpha s/r-\delta)+uW(\beta s/r-\gamma).
\end{aligned}
\end{equation}
Legality of mutation at $2$ implies that $e-ac$ and $E-AC$
have the same sign, including zero.

Suppose first that $e\le ac,E\le AC$. Then
$\gamma,\delta\le s$. With $\xi=1+2/u$, subtraction gives
\[
\begin{aligned}
 \frac{Z-\xi(M+N)}u
 &=t(1-2\xi/u)-2\xi+\xi(\alpha+\beta+\gamma+\delta)
       -\beta\gamma-\alpha\delta\\
 &\quad +(rL+sv-2\xi(r+v+s+L))/u+V C_V+W C_W,\\
 C_V&=\alpha(s-\xi\delta)/r-\xi s/u+\delta(\xi-1),\\
 C_W&=\beta(s-\xi\gamma)/r-\xi s/u+\gamma(\xi-1).
\end{aligned}
\]
As $4/u\le\alpha/r=v/(u\beta)\le1/4$,
\[
 uC_V=\frac{u\alpha}{r}(s-\delta)-\xi s+2(1-\alpha/r)\delta
 \ge 4(s-\delta)-\xi s+3\delta/2\ge(1/2-2/u)s.
\]
The same bound holds for $uC_W$. The term with factor $\xi$
in the first line dominates $\beta\gamma+\alpha\delta$.
For $R,S\ge4$ use
\[
 RS-2\xi(R+S)=(R-4)(S-4)+(4-2\xi)(R+S-8)-32/u
\]
on $(r,L)$ and $(s,v)$. We obtain
\[
 \frac{Z-\xi(M+N)}u\ge
 2-\frac{12}u-\frac{80}{u^2}+
 (1-2\xi/u)(t-4)+\frac{4-2\xi}{u}(r+s+v+L-16).
\]
The first three terms sum to at least $15/16$. Since
$\xi\le9/8$, Lemma~\ref{lem:invar} bounds $u$ and then all
remaining products.

Now let $p=e/(ac)>1$, $q=E/(AC)>1$,
$x=V/p,y=W/q,g=xy/(ru)$ and $K=1+(r+s+v)/u$.
Here $\gamma=sp$, $\delta=sq$, $L=uspq$ and $t=Lg$ since
$VW=rt/s$. Thus \eqref{eq:sideparts} gives
\[
\begin{aligned}
 M/L&=(K-\beta)/(spq)+1-1/p+g-x(1-\alpha/r-1/(u q)),\\
 N/L&=(K-\alpha)/(spq)+1-1/q+g-y(1-\beta/r-1/(u p)),\\
 Z/L&=ug+r-\beta/q-\alpha/p+\alpha\beta/(rpq)\\
    &\qquad{}+x(\alpha/(rq)-1)+y(\beta/(rp)-1).
\end{aligned}
\]
Set $J=\max(|M|,|N|,|Z|)$. If $J<L/100$, then
\[
 g-0.01\le x\le(16/11)(1.01+g-9/(16p)).
\]
Indeed $K\ge1$, $K/s\le(1+1/4+1/4)/4+1/16=7/16$ and
$11/16\le1-\alpha/r-1/(uq)\le1$. The same bounds hold for
$y$ with $p$ replaced by $q$. Multiplication of the upper
bounds and $ru\ge64$ give $30.25g\le(1.01+g)^2$.
The right side minus the left is convex and negative at $0.04$
and $28$. If $g<0.04$, then
$x+\alpha/p\le16(1.05)/11+2/11<1.72$ and likewise
$y+\beta/q<1.72$. This gives $Z/L\ge r-3.44>0.01$.
If $g>28$, then $Z/L\ge ug-2-32(1.01+g)/11>0.01$.
Both contradict the assumption.

Consequently $L\le100J$, bounding $u,s,r,v$. Since
$x,y\ge g-J/L$, either $g\le2J/L$ or $g=xy/(ru)\ge g^2/(4ru)$.
Thus $t\le\max(2J,4Lru)$. This proves finiteness since each
magnitude is at most its pair product.
\end{proof}

\subsection{A triangle created at a middle vertex}

When a transitive triangle with all pairs high is mutated at its
middle vertex, mark the resulting oriented triangle at the vertex
just used. Allow subsequent steps within that triangle at any
vertex other than its current mark, moving the mark each time to
the vertex just used.

\begin{lemma}\label{lem:mark}
In such a marked triangle the pair opposite the mark has uniquely
largest product, at least $20$. At each unmarked vertex $i$ both
$c_i/p,c_i/q$ are strictly below $1/2$, so $\delta_i>0$.
With $H_3$ the sum of the three products, $H_3-p,H_3-q\ge12$.
\end{lemma}
\begin{proof}
Let $X,Y$ be the incident products of the initial middle vertex
and $Z_0$ the opposite product. If the old opposite magnitudes are
$z,Z'$ and the path magnitudes are $w,W'$, then $zZ'=Z_0$,
$wW'=XY$. Set $j=zW'$, $k=wZ'$. The new opposite product is
$XY+Z_0+j+k$ and the cycle products are $XY+j,XY+k$.
Thus the unmarked ratios are at most $1/4$ and both differences
are at least $X+Y+Z_0$. At a subsequent step at $i$, with other
vertices $l,m$, the two cycle products become
$c_l c_m(1-c_i/p),c_l c_m(1-c_i/q)$ in some order. Hence each
new unmarked ratio is bounded by
$1/(4(1-c_i/p))$ or $1/(4(1-c_i/q))$, both strictly below $1/2$.
Also
\[
 c'_i=c_l c_m(1-c_i/p)(1-c_i/q)>c_l c_m/4\ge\max(c_l,c_m).
\]
The old largest product occurs among $c_l,c_m$, and
\eqref{eq:tri} preserves the two differences up to order.
\end{proof}

\begin{lemma}\label{lem:centre}
Only finitely many of the all-high states under consideration admit
a central mutation breaking one triangle while the other is marked
at a different vertex and the resulting state is all high.
\end{lemma}
\begin{proof}
Take the mutation at $2$. Suppose first that $124$ breaks. Write
\[
\begin{gathered}
 \lambda=1/u,\quad\mu=1/r,\quad x=d/(ab),\quad y=D/(AB),\\
 P=ac/e,\quad Q=AC/E,\quad \pi=af/(Be),\quad \tau=AF/(bE).
\end{gathered}
\]
Then $0<P,Q<1$. By Lemma~\ref{lem:mark} we have $x,y<1/2$,
$\max(u,r)\ge20$ and
$\lambda+\mu-x(1-y),\lambda+\mu-y(1-x)>0$.
The last two quantities are the differences for $123$ divided by
$ur$. Using $v=urxy$, $us=LPQ$ and $ut=rL\pi\tau$, we get
\[
\begin{aligned}
 H/(rL)&=\mu+\lambda\pi\tau+(\mu+\lambda+xy)PQ/s+\mu\lambda PQ,\\
 M/(rL)&=H/(rL)-\mu P-yPQ/s+\pi(\lambda Q+x-1),\\
 N/(rL)&=H/(rL)-\mu Q-xPQ/s+\tau(\lambda P+y-1),\\
 Z/(rL)&=\pi\tau+(1-xP)(1-yQ)+\pi(xQ-1)+\tau(yP-1).
\end{aligned}
\]
Consequently
\[
\begin{aligned}
 \frac{Z-2M-2N}{rL}
 &=(1-4\lambda)\pi\tau+\pi[1-2x+Q(x-2\lambda)]\\
 &\quad+\tau[1-2y+P(y-2\lambda)]+R(P,Q),\\
 R(P,Q)&=(1-xP)(1-yQ)-2\mu(2-P-Q)\\
 &\quad-\frac{2PQ}{s}[2(\mu+\lambda)-x-y+2xy]-4\mu\lambda PQ .
\end{aligned}
\]
The coefficient of $\pi$ is positive at $Q=0,1$, being
$1-2x,1-x-2\lambda$. The same holds for $\tau$ at $P=0,1$.
The corner values of the separately affine function $R$ satisfy
\[
\begin{gathered}
 R(0,0)=1-4\mu\ge0,\quad R(1,0)=1-x-2\mu>0,\quad
 R(0,1)=1-y-2\mu>0,\\
 R(1,1)\ge1-(x+y)/2-\mu-\lambda-4\mu\lambda\ge3/20 .
\end{gathered}
\]
Indeed $s\ge4$, the square bracket in $R$ is positive and
$\min(\lambda,\mu)\le1/20$, $\max(\lambda,\mu)\le1/4$.
Interpolation gives $Z-2M-2N\ge3rLPQ/20=3rus/20$. This
bounds $r,u,s$, hence $a,A,b,B,c,C,d,D$.
The strictly positive corner values and linear coefficients above
now have a common positive lower bound, by finiteness of the
endpoint data. The terms with factors $rLP(1-Q)=rac(E-AC)$
and $rLQ(1-P)=rAC(e-ac)$ bound $e,E$. Then $rL\pi,rL\tau$
bound $f,F$.

If $123$ breaks, $d>ab,D>AB$ since the new pair is high. Now
\[
\begin{aligned}
 M&=(u+s+L-acE)+r+t+(d-ab)D+Cbf+Ef(d-ab),\\
 N&=(u+s+L-ACe)+r+t+(D-AB)d+cBF+eF(D-AB).
\end{aligned}
\]
Each parenthesis at the start of a line is at least $12$ by
Lemma~\ref{lem:mark} on $124$. Thus $d,D,r,t$ are bounded since
$d-ab,D-AB$ are positive integers. This bounds $a,A,b,B$ as well.
The last two terms in each line bound $c,C,e,E$.
\end{proof}

\subsection{Paths of direct steps}

Consider a path of direct steps in $\mathcal R$, without repeated
states up to relabelling. In particular it has no adjacent repeated
letters. At a high vertex use only retained steps. At other vertices
suppose the step is on a nonswitching pair without an active
outside vertex.

First, such a path cannot have an infinite tail with all pairs high.
Otherwise, after a finite prefix it consists of strongly connected
tournaments by Lemma~\ref{lem:invar}. Suppose only central steps
occur on this tail. Only the two products opposite the central
vertex in the two oriented triangles can change at such a step.
If both triangles always descend, the sum of the six products
strictly decreases at every step. Otherwise, at some step one of
the two triangles has a nonnegative increment. It remains oriented
and by Lemma~\ref{lem:triangle} and \eqref{eq:tri} its other two
directions now have nonnegative increments. Every subsequent central
step belongs to this triangle and avoids the last letter. Hence this
fixed triple persists with nonnegative increments. The other triangle
must descend. Of the three products incident to the vertex outside
the fixed triple, one strictly decreases and two stay unchanged.
This is true also when the other triangle breaks, since the two
magnitudes on its opposite pair decrease. Either decrease of an
integer sum gives a contradiction.

Once a side step occurs, it creates a marked triangle by mutation
in the transitive triple $2\to3\to4$ or $3\to4\to1$.
Thereafter each central step continues the mark and each side step
creates a new one, replacing the old one. Thus at each state a
triangle is marked at the last letter. By Lemma~\ref{lem:mark}
it cannot descend at the next step. A cycle-breaking step at a
central vertex must therefore break the other triangle.
Lemmas~\ref{lem:side} and \ref{lem:centre} and nonrepetition
exclude all cycle breaks after a further finite prefix.
The descending triangle now stays oriented at each step. At a
central step the marked triangle persists as well. At a side step
the new mark arises on a formerly transitive triple. In either
case the descending triangle is again the unique unmarked oriented
triangle after the step. Thus one fixed triple descends forever,
which is impossible.

Next suppose a low pair is present and every subsequent retained
high step in the presence of a low pair starts from a uniform
state. In an infinite path, the low pair must stay unique and
unchanged as a pair of vertices. In fact a nonswitching pair
without active outside vertices is the only low pair throughout
its polygon. A high step from a uniform state leaves the low pair
unchanged, since its ends lie on the same side of the vertex
mutated. A state with additional low pairs could therefore have
no allowed next step. If there are only finitely many high steps
the path eventually stays in a single finite polygon.

Consider two successive high steps with a nonempty intervening
segment of low steps. Write the starting state of the first step
as in \eqref{eq:normal}, with $t<4$ and the first letter $2$,
using negation and the order $2,1,4,3$ if necessary. Just after
this step row $2$ on $34$ is $(-b,-c)$. At the next uniform state
these coordinates must again have like signs. For $t>0$ the sine
formula in Lemma~\ref{lem:polygon} shows that the only such
phases are the starting phase and the phase two steps forward
along $3,4,3,4,\ldots$. Indeed the negative phase has
$U_h=-u,U_{h-1}=v$ in the normalized recurrence of that lemma,
and the positive phase follows at $h+2$. The starting phase
would repeat a state up to relabelling. The other direction
around the polygon gives the same terminal matrix up to
relabelling by the full polygon identity. When $t=0$ the two
mutations commute and both coordinates must be flipped.
Thus it suffices to compute the word $234$.

After these steps row $2$ on $34$ is $(b,c)$, since at each of
the last two steps its negative coordinate is flipped without
correction to the other. Row $1$ is $(-p,-q)$ with dual row
$(-P,-Q)$ for positive $p,q,P,Q$. Write $a',A'$ for the new
magnitudes on $1\to2$, as required by uniformity. Just before
mutating $4$ the first row on $34$ was $(-p-Fq,q)$.
Immediately after the first step it was $(ab-d,ac-e)$.
Comparing first coordinates across the step at $3$, then adding
the corrections to $12$ from the two steps at $3,4$, gives,
together with the dual computation,
\[
\begin{aligned}
 ab-d&=p+Fq,& AB-D&=P+fQ,\\
 a+a'&=B(p+Fq)+Cq,& A+A'&=b(P+fQ)+cQ .
\end{aligned}
\]
If the next high step descends in $123$, the increment at $3$
is strictly positive by Lemma~\ref{lem:triangle}, since its sum
with the increment at the descending vertex is nonnegative. Hence
$a'/(Bp)+A'/(bP)<1$. If it descends in $124$, the denominators
are $Cq,cQ$. The two denominators are at most $a+a',A+A'$,
respectively, by the displayed identities. Either inequality gives
\[
 \frac{a'}{a+a'}+\frac{A'}{A+A'}<1,\qquad a'A'<aA.
\]
With no intervening low step the product on $12$ is unchanged.
There can therefore be only finitely many nonempty gaps.
Thereafter the two outside vertices alternate and both triangles
remain oriented by uniformity. Once either has a nonnegative
increment its subsequent increments are nonnegative by
\eqref{eq:tri} and Lemma~\ref{lem:triangle}. Since every step
has a descent, a fixed triangle must descend forever. This
finishes the path argument.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Failure is recursively enumerable. We show the same for membership.
Disconnected legal matrices reduce to their components, using
Corollary~\ref{lem:three} in order three. Skew-symmetrizable
matrices and matrices admitting a legal word to an acyclic matrix
are covered by \cite{FZ,HL}. For a remaining positive instance
take $\mathcal R$ as in Lemma~\ref{lem:invar}.

Use the switching records of Proposition~\ref{prop:tables}.
Take its finite exceptional set, the input and all nonuniform states
with a low pair and a retained high vertex, together with the
switching states admitting a retained high vertex. This is a finite
list by Proposition~\ref{prop:retain}. Include its members as
singleton records, allowing all simultaneous relabellings throughout.
Expand any outstanding directions at these states and subsequent
singletons by the rules of Section~\ref{sec:records}, referring to
existing records whenever possible. Every individual triple record
needed in this expansion has its unexcluded exits covered by the
switching records and the same finite list, by
Proposition~\ref{prop:tables}.

If infinitely many additional singleton records were needed,
they would be reachable by direct steps from the finite list.
Identify relabelled states and take a forest of shortest such
paths, choosing one predecessor at the preceding distance for
each new state. Finite branching gives an infinite ray, which
lifts to the four original labels by transporting each next
letter under the current permutation. Off the finite list and
the switching records, a direct step at a low pair uses a pair
without active outside vertices, since the case of a unique
active vertex is handled by a triple record. Every retained high
step in the presence of a low pair starts from a uniform state.
The two path arguments just given exclude this ray, whether or
not a low pair occurs. Thus the table is finite.

All these tables have finite encodings and effective checks, as
proved in Section~\ref{sec:records} and the construction of
Proposition~\ref{prop:tables}. Soundness follows from the shortest
failure argument in Section~\ref{sec:records}. Enumeration of the
tables and the preceding positive witnesses therefore recognizes
membership. The two complementary recognitions give decidability.
\end{proof}
\section{Three pairs of involutions}\label{sec:pairs}

We now turn to Theorem~\ref{thm:B}. Write $C_m$ for the cyclic
group of order $m$. By the normal form theorem \cite{LS}, both
factors embed in $A*_D B$, and any nonempty alternating product of
elements of $A\setminus D$ and $B\setminus D$ is nontrivial.
Write $g^h=h^{-1}gh$ and
$[g,h]=g^{-1}h^{-1}gh$. The Cayley graph of a free product of copies
of $C_2$ on its distinguished involutions is a tree with unit edges.
For left translation by $gsg^{-1}$, with $s$ a distinguished
involution, the fixed point is the midpoint of the edge from $g$ to
$gs$. Indeed this edge is interchanged and deleting its interior
separates the two interchanged components.

\begin{proposition}\label{prop:pairs}
Let $\mathcal U$ be the recursively enumerable complete set of
codes of accepting machine-input pairs. There are a free product $F$ of finitely many copies
of $C_2$ and three fixed pairs $(a_i,b_i)$ of conjugates of
distinguished involutions such that the distance between the two
fixed midpoints of each pair is positive and even. Put
\[
 H=\langle(a_i,b_i),(b_i,a_i):1\le i\le3\rangle\le F\times F.
\]
From a string $\omega$ one can compute a freely nontrivial word $w$ in
$F$ satisfying
\[
 \begin{array}{ll}
 \omega\in\mathcal U&\Longrightarrow (w^{-1},1)\in H,\\
 \omega\notin\mathcal U&\Longrightarrow B^{-1}Aw\ne1
                         \quad\text{for every }(A,B)\in H .
 \end{array}
\]
\end{proposition}

\subsection{Five cyclic generators}
Use a binary coding of machine-input pairs \cite{Turing}.
The map taking $\omega$ to the code of a fixed recognizer
together with $\omega$ reduces its accepted language to
$\mathcal U$. Let $F_2$ be free on $t_0,t_1$.
For $\omega=\omega_1\cdots\omega_s$ put
$u_\omega=t_1t_{\omega_1}\cdots t_{\omega_s}$.
Form the group on generators $b_g$, $g\in F_2$, with commuting
relations $[b_g,b_{g u_\omega}]=1$ for $\omega\in\mathcal U$ and all $g$.
Left translation acts by automorphisms. The semidirect product by
$F_2$ has the two free generators and $b=b_1$ with relations
$[b,u_\omega b u_\omega^{-1}]=1$ for $\omega\in\mathcal U$. Indeed
$b_g=g b g^{-1}$ recovers the first presentation with the action.
For $\omega\notin\mathcal U$, killing all generators of the first group
except $b_1,b_{u_\omega}$ retracts onto a free group on these two
generators. Indeed no $u_\eta$ with $\eta\in\mathcal U$ equals
$u_\omega$ or its inverse, by positivity and uniqueness of the
letter sequence. Thus this commutator detects membership exactly.
By Higman's embedding theorem \cite{Higman} the finitely generated
recursively presented semidirect product embeds in a fixed group
\[
 G=\langle g_1,\ldots,g_d\mid R_1,\ldots,R_e\rangle
\]
with a finite presentation. Fixing words for the three images gives
a computable word $Q$ trivial in $G$ precisely on $\mathcal U$.

Put $p=64$, $q=p+1=65$. Consider presentations
\begin{equation}\label{eq:five}
 \mathcal T=\langle Y_0,\ldots,Y_4\mid Y_i^q=1,\
 [Y_i,M(Y_{i+1},\ldots,Y_4)]=1\rangle
\end{equation}
with a prescribed finite list of commutators. To encode $Q$, take
$U=C_q*C_q$ on $y,z$, and $z_j=z^{y^j}$, $0\le j<q$.
The subgroups $\langle z_j\rangle$ generate their free product,
since successive different indices leave a nonzero power of $y$
between nontrivial powers of $z$. The nonzero powers of $a=z_0 z_1$
and $b=z_2 z_3$ have nonempty reduced forms on disjoint sets of
factors. Thus $a,b$ freely generate a free group. The words $f_i=b^i a b^{-i}$,
$1\le i\le d$, freely generate a free subgroup of rank $d$. Indeed,
after collecting adjacent equal indices every two consecutive
nonzero powers of $a$ are separated by a nonzero power of $b$.

Use $Y_1,Y_2$ and $Y_3,Y_4$ for two copies of $U$, with the four
cross commutators, obtaining $P=U\times U$. Following
Miha\u{\i}lova \cite{Mih}, take
\[
 E=\langle (f_i,f_i),(R_j(f),1):1\le i\le d,\ 1\le j\le e\rangle .
\]
Then $D=(Q(f),1)\in E$ precisely when $Q=1$ in $G$. Indeed the
maps of the two free subgroups to $G$ send $E$ into the diagonal.
Conversely any product of conjugates of relators and their inverses
in the first coordinate is obtained using the diagonal generators.
Make $Y_0$ commute with these generators of $E$. The resulting
presentation \eqref{eq:five} presents $P*_E(E\times C_q)$,
by adjoining the cyclic generator to $P$ with exactly these
relations. If $D\notin E$, $[Y_0,D]$ is a reduced amalgam word
of length four. Hence
\begin{equation}\label{eq:probe}
 [Y_0,D]=1\text{ in }\mathcal T\quad\Longleftrightarrow\quad \omega\in\mathcal U .
\end{equation}

\subsection{A single relation and its translates}
On the group generated by $v_i$, $i\in\Z$, subject to
$v_i^p=v_{i+1}^{-q}$, write $[j]$ as a superscript for translation
of subscripts by $j$. Let $\alpha$ invert each generator, preserving
the order of letters. Both operations preserve the presentation.
For a word $W$ let $\mathcal D_W$ denote the quotient by
$W=\alpha(W)$ and all translates. We will embed \eqref{eq:five}
in such a quotient. We use the idea of nesting relations with
coprime exponents described in the abstract of \cite{Two}. The specific symmetric relation
required here is constructed below.

For $i\le h\le j$ the power relations give
\[
 v_i^{p^{j-i}}=v_h^{(-q)^{h-i}p^{j-h}}=v_j^{(-q)^{j-i}} .
\]
This element is central in the subgroup on $[i,j]$.
Let $\delta$ be supported on $[0,1]$ and $R$ on
$[1,l]$, $l\ge1$. For
\[
 W=\delta R(\delta^{[l]})^{-1},\qquad Z=\alpha(\delta)^{-1}\delta
\]
the equation $W=\alpha(W)$ reads $ZR=\alpha(R)Z^{[l]}$.
Thus $Z$ can be written on $[1,l+1]$ and, by shifting this equation
by $-l$, also on $[-l,0]$. For $i=0,1$ it commutes with
$v_i^{p^{l+1-i}}$ and $v_i^{(-q)^{l+i}}$. Coprimality shows that
it commutes with $v_0,v_1$.

Suppose each of a finite list of local relations admits a word
$\delta$ on $[0,1]$ such that, given the preceding relations,
centrality of $Z$ on that interval implies both the relation and
$Z=1$, and conversely the relation implies $Z=1$.
Starting at the end with the empty word, put the previous construction
around the inner word shifted one place to the right, choosing $l$
large enough for its support. Read from the outside in, the equation
and its translates give centrality, hence the first relation and all
its translates, and then $R=\alpha(R)$ and all its translates.
Iteration proves equivalence with the full list, the reverse direction
following by substitution.

\subsection{The local relations}
Write $a=v_0,b=v_1$, $z=a^p=b^{-q}$, central in $\langle a,b\rangle$.
We use the symbol $Y_i$ also for the word representing the
corresponding generator of \eqref{eq:five}. For $0\le i\le4$ put
\[
 h_i=p/2^{i+1},\quad A_i=a^{h_i},\quad C_i=a^{h_i/2},\quad
 P_0=b,
\]
\[
 P_{i+1}=P_i P_i^{A_i},\quad
 X_i=P_i(P_i^{A_i})^{-1},\quad Y_i=X_i^{C_i}.
\]
First impose, in order,
\begin{equation}\label{eq:diam}
 [P_i,P_i^{A_i}]=1\qquad(0\le i\le4).
\end{equation}
At step $i$ write $B=P_i,A=A_i,C=C_i$. The induction assumptions
are $C^2=A$, $[A^2,B]=1$, $B^q=z^{-2^i}$, $\alpha(B)=B^{-1}$.
They hold at $i=0$. Take
\[
 \delta=C^{-1}A^{B^{-1}}C^{-1},\qquad
 Z=C^{-1}A^B A^{-1} A^{B^{-1}} C^{-1}.
\]
The expression for $Z$ follows by inverting $\alpha(\delta)$ and
multiplying by $\delta$. If $Z$ is central then
$A^B A^{-1} A^{B^{-1}}=ZA$. Write $A_j'=A^{B^j}$ and
$D_j=A_{j+1}'(A_j')^{-1}$. Conjugation by $B^j$ gives
$D_j=Z D_{j-1}$. The squares of all $A_j'$ equal $A^2$ and
commute with each $A_k'$. For elements $u,v$ with $u^2=v^2$,
conjugation of $uv^{-1}$ by either $u$ or $v$ gives
$v^{-1}u=vu^{-1}$. Thus conjugation by $A_j'$ inverts both
$D_j$ and $D_{j-1}$. These commute by $D_j=ZD_{j-1}$, so the
same conjugation inverts $Z$ and $Z^2=1$. As $B^q$ is central,
$D_{j+q}=D_j=Z^q D_j$. Hence $Z=1$.
Now constancy of $D_j$ is equivalent to $[D_0,B]=1$. Since
$D_0=B^{-1}ABA^{-1}=B^{-1}B^A$, this is \eqref{eq:diam}.
Conversely constancy gives $Z=1$ by the same product formula.
The commuting factors in $P_{i+1}$ are interchanged by $A_i$,
have the same $q$-th power, and are inverted by $\alpha$ since
$B^{A^{-1}}=B^A$. This gives the next induction assumptions.

It follows that
\[
 X_i^q=Y_i^q=1,\quad X_i^{A_i}=X_i^{-1},\quad
 \alpha(X_i)=X_i^{-1},\quad Y_i^{A_i}=Y_i^{-1},\quad\alpha(Y_i)=Y_i.
\]
For instance $(X_i^{-1})^{C_i^{-1}}=X_i^{C_i}$. If $j>i$ then
$A_i$ is a power of $A_{j-1}$, which commutes with $P_j$ and
therefore with $Y_j$. For a required commutator in \eqref{eq:five}
take $H=X_i$, $V=M^{C_i^{-1}}$, $\nu=(q+1)/2$. Since $M$ is fixed by
$\alpha$ and $A_i$, we have $V^{A_i}=V$ and
$\alpha(V)=M^{C_i}=M^{A_i C_i^{-1}}=V$. Put
\[
 \delta=(H^\nu)^V H^{-\nu},\qquad
 Z=H^{-\nu}H^V H^{-\nu}.
\]
Here $2\nu\equiv1\bmod q$. Centrality gives $H^V=HZ$.
Conjugation by $A_i$ inverts $H$ and fixes $V$, giving $Z^2=1$
on comparison with the inverse equality. Also $Z^q=1$, hence
$Z=1$. This is precisely $[H,V]=1$, equivalent by conjugation
to $[Y_i,M]=1$. The converse follows by substitution. Thus a
single $W$ imposes exactly the listed local relations on every
consecutive pair, in addition to the power relations.

\subsection{An inverse on the five generators}
Let $K$ be the group on $a,b$ with $a^p=b^{-q}$,
\eqref{eq:diam} and the prescribed commutators. We check that
the map $\mathcal T\to K$ is injective. In an auxiliary group
take symbols $X_{i,j}$ for $0\le i\le4$ and $j\bmod 2h_i$,
with $X_{i,j}^q=1$ and $X_{i,j+h_i}=X_{i,j}^{-1}$.
Put $P_{5,j}=1$ and proceed downwards, imposing and defining
\[
 [P_{i+1,j},X_{i,j}]=1,\qquad
 P_{i,j}=(P_{i+1,j}X_{i,j})^\nu .
\]
Each $P_{i,j}$ has $q$-th power one. Since the next level has
period $h_i$, the terms $P_{i,j},P_{i,j+h_i}$ commute and their
product and quotient are $P_{i+1,j}$ and $X_{i,j}$, respectively.
Indeed the exponents in these two products are $2\nu$ on the common
factor and on $X_{i,j}$, respectively. Finally impose all the
prescribed commutators with $Y_i$ replaced by $X_{i,h_i/2+j}$,
using the same shift $j\bmod p$ at every level.

Shift by one preserves these relations and its $p$-th power is
the identity. Adjoin a cyclic group of order $p$ acting by this
shift under right conjugation, with generator $d$. Sending $a$ to
$d$ and $b$ to $P_{0,0}$ gives a homomorphism from $K$ into the
semidirect product. Indeed the product and quotient identities
send $P_i,X_i,Y_i$ to $P_{i,0},X_{i,0},X_{i,h_i/2}$, respectively.
Thus the image of $\mathcal T$ lies in the auxiliary group.

Map the auxiliary group back to $\mathcal T$ by sending
$X_{i,h_i/2}$ to $Y_i$, $X_{i,3h_i/2}$ to $Y_i^{-1}$ and all
others to one. If $X_{i,j}$ survives, $j$ is a multiple of $h_k$
for every $k>i$. Hence $X_{k,j}$ maps to one for $k>i$,
and so does $P_{i+1,j}$ by the downward recursion. If the initial
letter $X_{i,h_i/2+j}$ in a shifted commutator survives, then
$h_i\mid j$, so $2h_k\mid j$ for every $k>i$. The word $M$ is
therefore unchanged and its partner is $Y_i^{\pm1}$. These checks
prove all the relations. The composite on $\mathcal T$ is the
identity, proving injectivity.

The map $K\to\Z$ sending $a,b$ to $q,-p$ respects the power
relation and all commutators. Both generators have infinite order.
Thus the consecutive copies of $K$ along the chain amalgamate over
infinite cyclic subgroups. Each embeds over every finite interval
by normal form, and these intervals embed in one another under
enlargement. Their union is $\mathcal D_W$. In particular
\eqref{eq:probe} holds in $\mathcal D_W$ as well.

\subsection{Passage to pairs}
\begin{proof}[Proof of Proposition~\ref{prop:pairs}]
In the free product $F_0$ on three involutions $x,r,s$ put $b=rs$, $a=xx^b$,
$y=a^p x$. Since $a^x=a^{-1}$, $y$ is an involution. Take the pairs
\begin{equation}\label{eq:pairs}
 (r,s),\qquad (x^r,y),\qquad ((x^W)^r,y).
\end{equation}
Here $W$ will be written in $x,b$ by the substitution below.
Adjoin to $F_0$ an
involution $\sigma$ conjugating the first entry of each pair to
the second. Call the resulting group $J$. With $c=r\sigma$,
we have $c^2=rs=b$. Eliminating $s,\sigma$ gives
\[
 J=\langle c,x,r\mid x^2=r^2=1,\ c^r=c^{-1},\
       x^c=(x x^{c^2})^p x,\ [x,W]=1\rangle .
\]
Indeed $\sigma=rc$, $s=rc^2$, and $c^r=c^{-1}$ gives $s^2=1$.
The second pair gives $x^c=y$, and the third gives $(x^W)^c=x^c$.

First omit $r$ and the last relation. Put $t=p/2$, $d=ca^t$.
From $a=xx^{c^2}$ and $a^x=a^{-1}$ we get
\[
 x^d=(a^p x)^{a^t}=a^{p-2t}x=x,\qquad
 (a^c)^p a^p x=x^{c^2}=xa=a^{-1}x .
\]
Thus $(a^c)^p=a^{-q}$ and conjugating by $a^t$ gives
$(a^d)^p=a^{-q}$. Conversely start from the presentation
\[
 \langle a,d,x\mid x^2=1,\ a^x=a^{-1},\ [d,x]=1,\ (a^d)^p=a^{-q}\rangle .
\]
For $c=da^{-t}$ we have $x^c=x^{a^{-t}}=a^p x$ and
$(a^c)^p=(a^{-q})^{a^{-t}}=a^{-q}$. Thus $x^{c^2}=a^{-1}x$,
recovering $a=xx^{c^2}$. The substitutions are inverse.

Set $v_i=a^{d^{-i}}$ for $i\in\Z$. Conjugating $(a^d)^p=a^{-q}$
by $d^{-i-1}$ gives $v_i^p=v_{i+1}^{-q}$. Also $v_i^x=v_i^{-1}$
and $v_i^d=v_{i-1}$. Conversely these relations with $x^2=1$ and
$[d,x]=1$ recover the preceding presentation on taking $a=v_0$
and eliminating the other $v_i$. Thus we have the semidirect
product of the chain group by $C_2\times\Z$ acting by $\alpha$
and the shift down by one.

To read the words in $F_0$ use the following recursion for all
$j\in\Z$, starting at $g_0=1$ and proceeding in both directions.
\[
 x_{2j}=x^{b^j},\quad x_{2j+1}=y^{b^j},\quad
 g_{j+1}=(x_j x_{j+2})^t g_j,\quad
 v_{-j}=(x_jx_{j+2})^{g_j}.
\]
Indeed $x_j=x^{c^j}$ and $a^{c^j}=x_jx_{j+2}$ in the presentation.
Since $d c^j g_j=c^{j+1}(a^{c^j})^t g_j=c^{j+1}g_{j+1}$,
we have $d^j=c^j g_j$, which proves the substitution for $v_{-j}$.
Each $x_j$ has odd length, so each $v_i$ has even length.

Reinstating $[x,W]=1$ gives precisely
$J_0=\mathcal D_W\rtimes(\langle x\rangle\times\langle d\rangle)$,
since the translates of $W=\alpha(W)$ are preserved by both
actions. Here $d$ has infinite order, as does $c$ by projection to
$\langle d\rangle$. Consequently
\[
 J=J_0*_{\langle c\rangle}
 \langle c,r\mid r^2=1,\ c^r=c^{-1}\rangle .
\]
Let $w$ be the substitution for $[Y_0,D]$ in \eqref{eq:probe}.
If $w\ne1$ in $\mathcal D_W$, then $w\notin\langle c\rangle$
by projection to $\langle d\rangle$. Thus
$w^\sigma w=(c^{-1}r)\,w\,r\,(cw)\ne1$ by amalgam normal form,
since $c^{-1}r,r$ lie outside $\langle c\rangle$ in the second
factor and $w,cw$ lie outside it in the first.

For the subgroup $H_0\le F_0^2$ generated by \eqref{eq:pairs} and
their reversals both projections are onto, since the entries include
$r,s,x^r$. Thus $K_0=\{g:(g,1)\in H_0\}$ is normal in $F_0$
by conjugation in $H_0$, and symmetry gives the same subgroup
on the right. For $(A,B),(A',B')\in H_0$, if $A^{-1}A'\in K_0$,
then multiplying $(A^{-1}A',B^{-1}B')$ by $((A')^{-1}A,1)$
gives $(1,B^{-1}B')\in H_0$. Thus $AK_0\mapsto BK_0$ defines
a homomorphism on $F_0/K_0$, whose square is the identity by
symmetry. Map $J$ to the semidirect product of $F_0/K_0$ by
$C_2$ acting by this automorphism, using the quotient on $F_0$
and the cyclic generator for $\sigma$. All three conjugation
relations hold, so $\ker(F_0\to J)\subseteq K_0$.
The reverse inclusion follows from $A^\sigma=B$ in $J$ for every
$(A,B)\in H_0$. Hence a trivial query gives $(w^{-1},1)\in H_0$.
In the other case $B^{-1}Aw=1$ would give $w=A^{-1}A^\sigma$
and $w^\sigma w=1$, a contradiction.

It remains to arrange the distances. The word $L=a^q(x_1x_3)^p$
is trivial using the first two pairs alone, since $(a^c)^p=a^{-q}$.
It is freely nontrivial. Indeed $a=xsrxrs$ is cyclically reduced,
so $a^q$ has cyclically reduced length $390$. If $L=1$ in $F_0$,
then $a^q$ is a $64$-th power. Removing inverse end letters from
its base gives a cyclically reduced word of length at least two,
since $a^q$ has infinite order. Its $64$-th power has no
cancellation, contradicting $64\nmid390$. If $w$ freely reduces
to one, replace it by $L$. Conjugates of $L$ can be made to start and
end with any specified letter by conjugating its reduced form first
by a letter avoiding its two ends and then, if needed, by the
specified letter. Multiply the reduced $W$ on both sides by such conjugates to
make its first and last letters $s,x$. To avoid cancellation insert
an intervening conjugate whose ends avoid both adjacent letters.
For the empty word concatenate the two desired conjugates. Denote
the resulting even word by $W'$. It equals $W$ in the group
defined by the first two pairs. Thus replacing $W$ by $W'$ in
the third pair preserves $J$ and both projections remain onto.
The preceding kernel argument applies to the modified subgroup.

Finally embed $F_0$ into the free product on $x,r,s,z$ by replacing
$s$ by $zsz$ and fixing $x,r$. Reduced words stay reduced and retain
length parity. Apply this embedding to both coordinates and the
query. It preserves the two conclusions. The first distance is two.
Since $y=a^t x a^{-t}$, the conjugating prefixes of the second
pair in the convention $g x g^{-1}$ are $r$ and the image of $a^t$.
The latter starts in $x$, ends in $z$ and has length $10t=5p$.
The distance is $2+5p$. For the third pair
the first prefix is the image of $r(W')^{-1}$, reduced, of odd length,
starting in $r$ and ending in $z$. The second prefix is unchanged.
The paths from the identity diverge immediately, and the distance
is the sum of the prefix lengths plus one. It is positive and even.
All substitutions are fixed finite words, which completes the proof.
\end{proof}

\section{An integral realization of the pairs}\label{sec:phys}

We use the three pairs $(a_i,b_i)$ of Proposition~\ref{prop:pairs}.
Write $F$ for the free product there, $H\subset F\times F$ for
the group generated by the pairs and their reversals, and $w$ for
the nontrivial input word. We shall prove the following result.

\begin{theorem}\label{prop:physical}
There is a computable map $\omega\mapsto B_\omega$ to
sign-skew-symmetric integer matrices of order $25$ such that
$B_\omega\notin\TSSS_{25}$ if and only if $\omega\in\mathcal U$.
\end{theorem}

We give the construction first. Its principal submatrix $Q$ of
order $24$ is skew-symmetric. The remaining vertex is denoted by $d$.
At any stage before using $d$, put
\[
 z_i=b_{di},\qquad \hat z_i=-b_{id}/1000,\qquad w_{ij}=|Q_{ij}|
 \quad(i,j\ne d).
\]
As long as the two rows have the same strict signs, both obey
the row mutation rule
\begin{equation}\label{eq:phrow}
 z'_k=-z_k,\qquad
 z'_j=z_j+[z_k]_+[Q_{kj}]_+-[-z_k]_+[-Q_{kj}]_+\quad(j\ne k).
\end{equation}
Indeed, transposition followed by negation commutes with mutation,
and the row rule is positively homogeneous. We may run the two
row rules independently on the skew-symmetric part and stop at the
first disagreement of signs. On negative inputs we shall show, after
every word avoiding $d$, strict agreement, absolute values at least
$4$ and
\begin{equation}\label{eq:phD}
 2w_{ij}\le\min\{|z_i\hat z_j|,|\hat z_i z_j|\}
 \qquad (z_i>0,\ Q_{ij}>0,\ z_j<0).
\end{equation}
This suffices by Corollary~\ref{lem:thaw}.

\subsection{The four reflections}

Give the distinct free letters distinct positive integer indices.
Put
\[
 T(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 W_j=T(Nj)JT(-Nj).
\]
The parameter $N$ is a large integer. A tilde on a word denotes
the product of its $W_j$'s. Free reduction changes this product
only by a sign, since $W_j^2=-I$. In the space of real matrices of
order two let $(X,Y)$ be the polarization of the determinant, with
$(X,X)=\det X$. Thus
\[
 2(X,Y)=x_{11}y_{22}+x_{22}y_{11}-x_{12}y_{21}-x_{21}y_{12}.
\]
For each pair write $a_i=VjV^{-1}$, $b_i=UkU^{-1}$ in reduced
form, using the indices $j,k$ also for the free letters. In this
paragraph put
\[
 P=\widetilde V T(Nj)J^{-|V|},\qquad
 P'=\widetilde U T(Nk)J^{-|U|}.
\]
The frame $A_i$ has columns $P(P')^{-1},PJ(P')^{-1}$.
The fourth frame, indexed by $0$, has the single column $I$.
We regard each frame as a linear map, with adjoint $A_i^\dagger$
for the determinant form and the usual dot product on its domain.
Indeed $I,J$ are orthonormal and both multipliers have determinant
one. In particular $G_{ij}=A_i^\dagger A_j$ satisfies
$G_{ii}=I$ and $G_{ji}=G_{ij}^t$.

For a positive integer $m$ put $\xi_i(X)=2mA_i^\dagger X$.
The reflection $X\mapsto X-2A_i A_i^\dagger X$ acts by
\begin{equation}\label{eq:phref}
 \xi_j\longmapsto \xi_j-2G_{ji}\xi_i .
\end{equation}
In local coordinates $P^{-1}XP'$ the map negating the $I,J$
components is $X\mapsto-JXJ^{-1}$, as follows by multiplying
the entries. Thus the action for $i\ne0$ is
\[
 X\longmapsto -(PJP^{-1})X(P'J(P')^{-1})^{-1}.
\]
This represents the pair $(a_i,b_i)$ up to sign. The action at
$0$ is $S(X)=X-\tr(X)I=-\adj(X)$. Start the two systems at
\[
 X=\widetilde w R,\qquad
 \widehat X=\widetilde w(R+I/1000),\qquad
 R=\begin{pmatrix}1&2\\3&-1\end{pmatrix}.
\]
For determinant-one matrices $C,E$ we have
\[
 S\big(C(R+tI)E^{-1}\big)=E(R-tI)C^{-1}
\]
by the adjugate identity and $\tr R=0$. Thus the swap interchanges
the factors. Moving all swaps to the end gives, up to a common sign,
the two matrices
\begin{equation}\label{eq:phstate}
 \widetilde C R\widetilde E^{-1},\qquad
 \widetilde C(R\pm I/1000)\widetilde E^{-1},
\end{equation}
where $(C,E)=(Aw,B)$ for $(A,B)\in H$, with the plus sign,
or $(B,Aw)$ with the minus sign. All pairs in $H$ can be used,
since a reversed pair is obtained by conjugating by the swap.
At $(A,B)=(w^{-1},1)$ and with no terminal swap the first trace
is zero and the second has absolute value $2/1000$.

\subsection{The entries}

For each of the four indices take a block of six vertices in two
layers of three, denoted by $+$ and $-$. An index $i\ne0$ is called
ordinary. At each layer use a positive column $l$ and a matrix
$D$, both with three rows. In an ordinary block the two layers
have the same data
\begin{equation}\label{eq:phordinary}
 l=(2232,2123,1164)^t,\quad D=(g/89,v/37),\quad
 g=(8,36,-81)^t,\quad v=(27,-24,-8)^t .
\end{equation}
The data in the swap block are
\begin{align*}
 517 l_+&=(8596,41225,20163)^t,&89D_+&=(15,36,-80)^t,\\
 517 l_-&=(41360,5761,20883)^t,&89D_-&=(39,-48,-64)^t .
\end{align*}
In each layer $D^tD=I$, $l^tD=0$, and $l^tl$ agrees on the
two layers of a block. In fact the Gram matrix of $(l,g,v)$ in
\eqref{eq:phordinary} is $\diag(10843849,7921,1369)$, and that
of $(517l_\pm,89D_\pm)$ is $\diag(2179938410,7921)$.

Initially the restrictions of $z,\hat z$ to a layer of block $i$
are $D\xi_i(X),D\xi_i(\widehat X)$, respectively. Within each
block $Q$ is zero. For $i<j$ the submatrix between their layers
of signs $\epsilon,\eta\in\{1,-1\}$ is $\epsilon\eta W$, where
\begin{equation}\label{eq:phW}
 W=\lambda_{ij}l_{i,\epsilon}l_{j,\eta}^t
       -2D_{i,\epsilon}G_{ij}D_{j,\eta}^t .
\end{equation}
Use negative transposes in the reverse order. For a fixed pair of
layers write $W_{ij}$ for the unsigned rectangle with rows in $i$
and columns in $j$, so $W_{ji}=W_{ij}^t$. The $\lambda_{ij}$
are chosen within a bounded distance of a large number $L$.
For ordinary pairs require
$\lambda_{ij}+2/10843849\in\Z$. For pairs involving the swap
require
\[
 7921\lambda_{0j}\in 3052368+517\cdot7921\Z.
\]
Use a nearest choice in each case. Take $N$ divisible by
$2(89\cdot37)^2$ and $m$ divisible by $89\cdot37$.

All entries are integers, including $1000\hat z$. Indeed the
matrices $P,P'$ are congruent to $I$ modulo $N$, so $2G_{ij}$
is congruent modulo $N$ to its value at $P=P'=I$ in both frames.
The change in \eqref{eq:phW} is integral. At the reference frames,
$DD^t=I-ll^t/10843849$ gives the ordinary assertion.
For the swap, write $f=517l_\pm$ and $h=89D_\pm$ in the
appropriate layer. At the indicated first value of $7921\lambda_{0j}$
the two transposed rectangles, juxtaposed, are obtained from
$(5904\,l f^t-2gh^t)/7921$, since $3052368=517\cdot5904$.
They are
\begingroup\scriptsize
\[
\setlength{\arraycolsep}{3pt}
\begin{pmatrix}
14300688&68583744&33544064&68808336&9584256&34741888\\
13602312&65234448&31905936&65448072&9116208&33045264\\
7457886&35766792&17493408&35883918&4998240&18118080
\end{pmatrix}.
\]
\endgroup
Increasing $\lambda_{0j}$ by $517$ adds $l f^t$.
We take $L$ so large relative to $N$ that all $W$ are positive,
with each entry asymptotic to the corresponding entry of $Lll^t$
using the two relevant columns.

\subsection{Mutating a block}

In this subsection an outside vertex is a vertex of $Q$ outside
the block being mutated. The vertices in one block are independent,
so their mutations
commute. For a fixed outside vertex the weights to a layer form a
column of the shape $\lambda c l-2D u$ with $c,u$ independent of
the layer. The scalar product of two such columns in one layer
is independent of the layer, by the Gram identities above.
For two vertices outside a block the directions to the block
are identical or opposite. In the former case there is no path
through it. In the latter the two layers contribute these same
scalar products with opposite signs. Thus mutating a whole block
only reverses its incident edges in $Q$.

For an ordinary block, each of the three coordinates has two
equal readings on vertices with opposite directions to each outside
vertex. Exactly one contributes for a nonzero reading. Thus the
increment at any outside layer $j$ is
\[
 W_{ij}^tD_i\xi_i=-2D_j G_{ji}\xi_i .
\]
For the swap block label the six positions by $+1,+2,+3,-1,-2,-3$.
For a fixed outside vertex the contributing set is one of
\[
 \{+1,+2,-2,-3\},\qquad \{+3,-1\}
\]
when $\xi_0\ne0$. In either set $\sum h_s^2=7921$ and
$\sum f_sh_s=0$. The latter products, in the orders shown, are
\[
 (128940,1484100,-276528,-1336512),\qquad(-1613040,1613040).
\]
No proper nonempty subsum is zero, by comparing the positive
and negative subsums. These identities give the same increment
formula. Zero readings contribute zero. The readings in the
mutated block are negated. These verifications work for either
row, for arbitrary prior reversals of whole blocks, and give
\eqref{eq:phref}. We call a state reached by whole blocks
\emph{complete}.

Here are also the square sums needed for partial selections.
In an ordinary layer the distinct proper nonzero subsums of
the squared entries of $l$ are
\[
 1354896,\ 4507129,\ 4981824,\ 5862025,\ 6336720,\ 9488953 .
\]
For the two swap layers the corresponding lists for $517l$ are
\[
\begin{gathered}
 73891216,\ 406546569,\ 480437785,\ 1699500625,\ 1773391841,\ 2106047194,\\
 33189121,\ 436099689,\ 469288810,\ 1710649600,\ 1743838721,\ 2146749289 .
\end{gathered}
\]
The two lists are disjoint. Thus equality of the two selected
square sums requires matched pairs of positions in an ordinary
block, and the empty or full selection in the swap block.

\section{Estimates at complete states}\label{sec:phsizes}

On a negative input the relative word $E^{-1}C$ in
\eqref{eq:phstate} is $B^{-1}Aw$ or its inverse according to the
parity of the swaps. It is nontrivial by Proposition~\ref{prop:pairs}.
On either input the initial relative word is $w\ne1$.
We use the estimates at subsequent states only for negative inputs.
Write $\Phi(u)=\|\widetilde u\|_\infty$ for the maximum absolute
entry. Put
\[
 R_0=m\Phi(C)\Phi(E),\qquad
 R_i=m\|P^{-1}\widetilde C\|_\infty
       \|(P')^{-1}\widetilde E\|_\infty,\qquad
 \tau=m\Phi(E^{-1}C).
\]
Here $P,P'$ depend on the ordinary block $i$. We call $\tau$ the
trace scale. A prime on a scale will refer to the state after
one further whole ordinary block.

All estimates below are uniform in the input and the word. We write
$u\asymp v$ for positive quantities whose ratio is bounded above
and below by positive constants depending only on the fixed data.
We write $u\prec v$ if $u/v$ tends to zero as $N$ grows. When
alternatives are used we can equivalently work along arbitrary
sequences $N\to\infty$, passing to subsequences on which each
of finitely many ratios has a limit in $[0,\infty]$. A contradiction
on every such sequence proves the assertion for all sufficiently
large $N$.

\begin{lemma}\label{lem:phgaps}
There are fixed integers $d_0,d_1>0$ with the following properties.
\begin{enumerate}
\item In an ordinary block the two readings have the same strict
sign at each position and absolute values $\asymp R_i$.
Up to a positive factor and an overall sign, their three products
with the entries of $l$ approach one of the directions
\begin{equation}\label{eq:phaxes}
 (17856,76428,-94284),\qquad (60264,-50952,-9312).
\end{equation}
The choice of signed direction agrees for both rows. In the swap
block the signs also agree and the absolute values are $\asymp\tau$.
Every scale is at least $m$.
\item The ordinary scales before and after any one further block
are between $N^{-d_0}R_0$ and $N^{d_0}R_0$, and both trace scales
are at most $N^{d_0}R_0$. If $\tau,\tau'<N^{-d_1}R_0$ for an
ordinary step, then its block has the second direction in
\eqref{eq:phaxes}.
\item Given an integer $b>0$, take
\begin{equation}\label{eq:phpar}
 L=\lceil N^{q+1/(b+1)}\rceil,\qquad m=89\cdot37 L^{1000},
\end{equation}
where $q$ is any sufficiently large fixed integer.
For any two scales $u,v$ among those in (2), including $R_0$,
and $1\le k\le b$, either $L^ku\prec v$ or $v\prec L^ku$,
after passage to a subsequence. In particular no such ratio
can stay bounded above and bounded away from zero.
\end{enumerate}
\end{lemma}

\begin{proof}
For $|x_i|\ge N$ the upper right entry of
$T(x_1)J\cdots JT(x_e)$ is the continuant given by
$p_0=1$, $p_1=x_1$, $p_j=x_jp_{j-1}-p_{j-2}$. The upper left
and lower right entries are obtained by omitting the last and
first arguments respectively, the lower left by omitting both
(with value zero for $e=1$). This follows by multiplication.
The determinant of the tridiagonal matrix with diagonal $x_i$
and both adjacent diagonals equal to $1$ gives the same recurrence
and proves invariance under reversal. Thus
$|p_j|\ge(N-1)|p_{j-1}|$, and normalization by the largest entry
in absolute value gives $\pm E_{12}+O(1/N)$, where $E_{ij}$
is a matrix unit.

A nonempty reduced word $u$ gives such a product with
$h(u)=|u|+1$ translations. Indeed adjacent translations combine
by taking differences of distinct letter indices multiplied by
$N$, and the two end translations are nonzero. Put $h(1)=0$.
Then $\Phi(u)\ge(N-1)^{h(u)}$. If $uv$ is reduced,
\begin{equation}\label{eq:phconcat}
 \Phi(uv)\asymp \Phi(u)\Phi(v)N^{h(uv)-h(u)-h(v)} .
\end{equation}
For nonempty factors remove the last $JT(-Ni)$ of the first
and the first $T(Nj)J$ of the second. Both remaining products
have at least one translation and their norms have each decreased
by a factor $\asymp N$. Between them the new middle factor is
$JT(N(j-i))J$. Multiplying on both sides by $E_{12}$ gives
$N(j-i)E_{12}$. The errors after normalization contribute $O(1)$.
This proves \eqref{eq:phconcat}, also immediate for empty factors.
Consequently multiplying a variable word by any fixed word on
either side changes its norm by a factor comparable to one of
finitely many integral powers of $N$. It suffices to split off
the bounded part that cancels and apply \eqref{eq:phconcat} to
the remaining reduced products.

The same estimate holds on adjoining the translation $T(-Nj)$
at the left. The first translation either remains nonzero and of
order $N$, or disappears and leaves a leading $J$ and at least
the nonzero translation at the far end. For an empty word the
adjoined translation itself remains. Hence each local multiplier
$P^{-1}\widetilde C$ or $(P')^{-1}\widetilde E$ is, upon
normalization, within $O(1/N)$ of a signed matrix unit. Powers of
$J$ only permute rows or columns with signs. Taking the inverse
has the same property, since it is the adjugate here. All entries
of $R$ have absolute value at least one and $R\pm I/1000$ has
the same entry signs. Therefore the normalized local product has
one entry bounded away from zero, of the same sign for both
systems, and all other entries $O(1/N)$. The two local readings
before applying $D$ are $m$ times the trace and the difference
of the lower left and upper right entries. Multiplying the
dominant column of $D$ coordinatewise by $l$ gives
\eqref{eq:phaxes}, with denominators $89$ and $37$ respectively.
In the swap block use cyclicity of the trace and
$\tr((R+tI)E_{12})=3$. This proves (1), including the lower
bound since all the factors defining the scales are invertible
integer matrices. The ordinary bounds of (2) follow as above,
and $\tau\le2R_0$.

For the remaining comparisons, if $C=ZC_1,E=ZE_1$ with longest
common prefix $Z$, cancellation and \eqref{eq:phconcat} give
\begin{equation}\label{eq:phprefix}
 \frac{\Phi(E^{-1}C)}{\Phi(C)\Phi(E)}
       \asymp \frac{N^e}{\Phi(Z)^2},\qquad |e|\le2 .
\end{equation}
Indeed each nonempty reduced junction costs one power of $N$.
Under an ordinary step $R'_0/R_0$ is comparable to one of finitely
many integral powers of $N$ by the fixed multiplier estimate.
Under a swap $R'_0=R_0$. Applying \eqref{eq:phprefix} at the new
state with $R'_0$ and then comparing with $R_0$ gives the stated
trace upper bound after a step, enlarging $d_0$.
It also shows that either trace, divided by
any ordinary scale, if between $N^{-D}$ and $N^D$ for fixed $D$,
is comparable to one of finitely many integral powers of $N$.
For then the prefix length is bounded, and a fixed length permits
only finitely many words.

For any two trace scales the norm arguments, up to inversion,
are $E^{-1}h_1 C,E^{-1}h_2 C$, where $h_1,h_2$ belong to
$\{1\}\cup\{b_i^{-1}a_i:1\le i\le3\}$. Replacing $C$ by $h_1 C$
and putting $h=h_2 h_1^{-1}$ gives $E^{-1}C,E^{-1}hC$.
By simultaneous
left translation and conjugation of $h$ we may suppose it is
cyclically reduced. Simultaneously translate $C,E$ by a power
of $h$ minimizing $|C|+|E|$. Neither argument changes. At least
one of the common prefixes of $E$ with $C$ and with $hC$ now
has length at most $|h|$. Indeed, if both are longer, partial
cancellation of a nonempty proper suffix of $h$ against $C$
would make the first letters of $hC$ and $C$ different, since
the first and last letters of $h$ are distinct. With full
cancellation both $E,C$ start with $h^{-1}$, and with no
cancellation both start with $h$. Either case contradicts
minimality. For a single letter the two first letters already
differ, or one word is empty, and $h=1$ gives identical scales.
Apply \eqref{eq:phprefix} twice with these translated words.
The factor $\Phi(hC)/\Phi(C)$ is comparable to a bounded integral power
of $N$. If the trace ratio stays in $[N^{-D},N^D]$, the other
prefix also has bounded length, proving the same assertion about
integral powers for this ratio. Taking $D>b(q+1)+2$ now proves
(3), since the exponent $kq+k/(b+1)$ has distance at least
$1/(b+1)$ from every integer.

It remains to distinguish the two directions in (2).
Let $x,y$ be the midpoints of the edges inverted by $a_i,b_i$
in the Cayley tree. Fix an integer $h_0>|V|+|U|+4$.
By \eqref{eq:phprefix}, for sufficiently large fixed $d_1$,
the two strict inequalities in (2) imply that $C,E$ have a
common prefix of length at least $h_0$, and so do $a_iC,b_iE$.
Here multiplication by $a_i,b_i$ only costs bounded powers of
$N$. Thus $C,E$ lie on the same side of each midpoint and the
same holds for $a_iC,b_iE$. A path joining the two vertices with such a
prefix stays outside the ball of radius $h_0-1$ about the identity.
If $C,E$ were both between the cuts, namely on the side of $y$
at $x$ and on the side of $x$ at $y$, the path between $a_iC$
and $b_iE$ would cross both cuts. Hence
$|d(C,x)-d(C,y)|=d(x,y)$, a positive even integer.
Write $\epsilon_x(C)=1$ on the side containing $Vj$ and $0$
on the other side, and define $\epsilon_y$ using $Uk$.
Since $d(C,x)=d(C,V)+1/2-\epsilon_x(C)$ and
$\epsilon_y(C)=\epsilon_y(E)$, parity of tree distances gives
\[
 |V|+\epsilon_x(C)\equiv |U|+\epsilon_y(E)\pmod 2.
\]
In $J^{|V|}T(-Nj)\widetilde{V^{-1}C}$ the leading translation
cancels exactly when $\epsilon_x(C)=1$. Thus the principal row
is the one containing $J^{|V|+\epsilon_x(C)}e_1$, and similarly
for the second multiplier before inversion. These rows agree.
The adjugate places the principal entry in the opposite column,
so the local product has its dominant entry off the diagonal.
This gives the second direction.
\end{proof}

Fix $b=10^9$. Increase $d_0$ so that it bounds also the powers
of $N$ in the finitely many frame entries and the $G_{ij}$,
and take $q>100(1+d_0+d_1)$. In particular all ordinary scales
being compared at a complete state or its one-step neighbors
have ratios at most $N^{2d_0}$. The same upper bound holds for
a trace divided by an ordinary scale. All constants in the
construction will be fixed independently of the input.

\section{Zero coordinates under row mutation}\label{sec:phwall}

We give two facts about a skew-symmetric integral matrix $Q$.
Use a real initial row $x$. At a point where every successive
mutated coordinate is nonzero just before mutation, the row
after a fixed word is locally an invertible linear function of
$x$, by \eqref{eq:phrow}. If a final coordinate vanishes at
this point, write its local linear expression as $xv$. We call
the corresponding local hyperplane a \emph{wall}, and $v$ its
normal, defined here up to sign.

\begin{lemma}\label{lem:phwall}
The normal can be chosen nonnegative. For this choice the quiver
with $[Q_{ij}]_+$ arrows $i\to j$ has a complex representation
of dimension vector $v$ such that
\[
 xv=0,\qquad x\dim A\le0\quad\text{for every subrepresentation }A .
\]
\end{lemma}

\begin{proof}
Mutate the rectangular matrix $\binom{Q}{I}$ along the word,
writing $\binom{Q_t}{C_t}$ for its current value. The
$F$-polynomials in the variables $y_i$ start at $F_j=1$.
At $k$ only $F_k$ changes, by \cite[(2.4)--(2.6)]{DWZ},
\[
 F'_kF_k=\sum_{\epsilon=\pm1}
 y^{[\epsilon(C_t)_{\bullet k}]_+}
 \prod_i F_i^{[\epsilon(Q_t)_{ik}]_+},
 \qquad y^u=\prod_i y_i^{u_i}.
\]
For each current polynomial put
$f_j=\min\{xu:y^u\text{ has nonzero coefficient in }F_j\}$.
The tropical row at this seed is $xC_t+fQ_t$ on the strict
branch under consideration. To see this, start with $C_t=I$
and $f=0$. At $k$ the two summands above have minimum weights
\[
 U_\pm=x[\pm (C_t)_{\bullet k}]_+
                +\sum_i f_i[\pm(Q_t)_{ik}]_+ .
\]
Minimum weights add under multiplication because the product of
the two initial forms is nonzero. The difference $U_+-U_-$ is
the current row coordinate. When it is nonzero we thus have
$f'_k=\min(U_+,U_-)-f_k$. Substitution in the matrix mutation
rule negates coordinate $k$ and adds in coordinate $j\ne k$
\[
 U_+[(Q_t)_{kj}]_+-U_-[-(Q_t)_{kj}]_+-
          (Q_t)_{kj}\min(U_+,U_-),
\]
which is \eqref{eq:phrow}. All $f_j$ are linear near the given
point up to the last seed.

Append a mutation at the zero coordinate. On both open sides of
its wall the same minimum formula applies, and it extends across
the wall by continuity. Locally the minimum weight of the new
$F$-polynomial is therefore the minimum of two linear forms whose
coefficient vectors differ by $v$. Both vectors are exponents,
by restricting to generic weights on each open side. The exposed
minimum face of its Newton polytope at $x$ is exactly their segment.
In fact a minimizing exponent outside the segment could be strictly
separated from it and would give a smaller value under an arbitrarily
small perturbation.

By \cite[Theorem~5.1 and (1.4), (1.6)]{DWZ}, this polynomial is
$\sum_u\chi(\operatorname{Gr}_u M)y^u$, where the arrows of $M$
go from $j$ to $i$ with multiplicity $[Q_{ij}]_+$.
Here $\chi$ is the Euler characteristic and $\operatorname{Gr}_u M$
parametrizes subrepresentations of dimension vector $u$.
The convex hull of all subrepresentation
dimension vectors equals the Newton polytope. Indeed any vertex
of the hull is uniquely minimizing among dimension vectors for
some weight. Two minimizing subrepresentations have minimizing
sum and intersection by dimension additivity. They must then agree
since both the sum and the intersection have that same dimension
vector. The Grassmannian at the vertex is a point and contributes
coefficient $1$.

Take minimizing subrepresentations at the two endpoints of the
exposed segment. Their sum and intersection are again minimizing.
Thus the endpoints are comparable coordinatewise, since otherwise
the intersection would lie off the segment. In increasing order
the subrepresentations themselves satisfy $A\subset B$, since
their intersection has the smaller dimension vector. The quotient
$B/A$ has the stated dimension $v$ after choosing the sign, and
all its subrepresentations have nonnegative weight, by lifting to
$B$ and comparing with $A$. Taking the linear dual reverses arrows
and converts quotients to subrepresentations. The total weight
being zero, this proves the assertion.
\end{proof}

We use three consequences. First, whenever $x_i\ne0$,
\begin{equation}\label{eq:phsingle}
 v_i\le\sum_{j:x_iQ_{ij}>0}w_{ij}v_j .
\end{equation}
For $x_i>0$ the common kernel of the outgoing maps at $i$ must
be zero. For $x_i<0$ the incoming images must span, by the
nonnegative weight condition on quotients. Equivalently one may
move the wall by mutating $i$. Its new normal has all the old
coordinates except at $i$, where it equals the right side of
\eqref{eq:phsingle} minus $v_i$. This follows by precomposing
with the inverse move, whose pivot is strict. It gives a wall
again and leaves a positive coordinate elsewhere unless the
normal is supported on $i$, impossible for $x_i\ne0$.

Second, on a sequence of independent classes with all arrows
directed forward, for $i$ in class $C$,
\begin{equation}\label{eq:phclass}
 |x_i|v_i\le \sum_{j\notin C}|x_j|v_j .
\end{equation}
For a positive $x_i$ take the full spaces at $i$ and all later
classes as a subrepresentation. For a negative $x_i$ use the
quotient on $i$ and all earlier classes. Missing edges are allowed
here.

Third, restrict attention to a union $E$ of such classes.
To obtain a subrepresentation supported in $E$, intersect at
each $i\in E$ the kernels of all paths from $i$ up to their
first exit from $E$. The spaces so obtained form a subrepresentation
by composition. The dimension at $i$ is at least
\begin{equation}\label{eq:phloss}
 v_i-\sum_{\pi:i\leadsto j,\ j\notin E}v_j ,
\end{equation}
counting parallel arrows separately. We can then retain only $i$
and the later classes of $E$, taking zero elsewhere. In the dual
representation the same argument with reversed paths gives a
quotient on $i$ and earlier classes of $E$. In particular, even
large weights $x_j$ outside $E$ do not enter these estimates.

\subsection{Roots of ordered graphs}

On an ordered list of independent classes with all edges between
different classes present and pointing forward, give the simple
vectors $e_i$ the Gram matrix with diagonal $2$ and off-diagonal
entries $-w_{ij}$. Write $s_i u=u-(u,e_i)e_i$ for a simple
reflection and $s_T=\prod_{i\in T}s_i$ for a subset of one
class. A root is the image of a simple vector under these
reflections. The same definitions apply to any system of
nonnegative symmetric edge weights, independently of orientation.
For an ordered graph call a pair of rows \emph{safe} at radius
$r$ if no wall with a root as normal meets the open
$\ell^\infty$ neighborhood of radius $r$ of their segment.
Safety passes to every induced subgraph. A word there can be
used in the larger graph, with exactly the same restrictions of
the matrix and rows and with the normal extended by zeros.
Such extension preserves its expression as a root. The row at
the smaller graph can be extended using the same parameter on
the segment and zero perturbation on deleted coordinates.

Suppose weights between classes $i,j$ are $\asymp L^{p_{ij}}$
for symmetric integers $1\le p_{ij}\le P$, satisfying the triangle
inequalities. Here and below class indices on $p$ may be replaced
by vertex indices in the classes. Let $aL$ be a lower bound
for all positive weights with $a>0$ fixed. A root can be written
up to sign as
\begin{equation}\label{eq:phroot}
 s_{T_1}\cdots s_{T_h}e_j ,
\end{equation}
with nonempty sets in successive different classes, counting
$\{j\}$ as the last set. Indeed combine consecutive sets in one
class by symmetric difference, and a final reflection in the class
of $j$ can only change the overall sign. Reading from right to
left, the vectors are nonnegative. If $d$ is the previous vector,
its maximum $M$ occurs in the previous class, so each newly
selected coordinate becomes
\begin{equation}\label{eq:phrootgain}
 (s_Td)_i=\sum_k w_{ik}d_k-d_i\ge(aL-1)M>M .
\end{equation}
Thus the support is exactly the union of the sets. All newly
selected coordinates are comparable to the new maximum, as are
their increments. More precisely, if the previous class is $j$
and the new one $i$, the new maximum is $\asymp L^{p_{ij}} M$.
For the upper bound, when $d=s_J f$ with $J$ in class $j$,
any $r\in J$ satisfies $\sum_k w_{rk}d_k=d_r+f_r\le2M$.
Consequently each coordinate outside $j$ is $O(M/L^{p_{jk}})$.
This also holds for a simple $d$. The triangle inequalities
bound every term in \eqref{eq:phrootgain} by $O(L^{p_{ij}}M)$,
while the term from a maximum gives the lower estimate.

Here is a useful finite comparison. Suppose in each class $i$
all absolute row entries at the proposed wall are comparable to
a scale $S_i>0$. Use at most $n$ vertices and put
$B_1=n(nP+3)P$. If for different classes
\begin{equation}\label{eq:phgaptest}
 L^k S_i/S_j\longrightarrow 0\quad\text{or}\quad\infty
 \qquad(1\le k\le B_1),
\end{equation}
then a root wall is impossible for large parameters. We give the
slightly more general version needed when some comparisons tie.

Mark the first occurrence of each class in \eqref{eq:phroot}
from left to right, including the final simple vector. Retain the
marks up to the first gap of more than $nP+2$ positions between
successive marks, keeping all if there is no such gap. Let $E$
be the retained classes. Write $M_i$ for the maximum of the root
in class $i$. It is reached in the marked set of that class.
For two retained classes, ordered by their marks, $M_i/M_j$ is
comparable to $L^k$ for the sum of the successive exponents
between the marks, with $1\le k\le B_1$. This uses a bounded
number of the preceding estimates. For an omitted class $j$
and a retained class $i$,
$M_j=O(L^{-nP-2}M_i)$ by the lower bound in
\eqref{eq:phrootgain} for just the first $nP+2$ intervening steps.
There are at most $O(L^{nP})$ first-exit paths from any one
vertex, since they use at most $n$ arrows. Thus in
\eqref{eq:phloss} and its dual the dimension lost is $o(M_i)$.

Divide each $S_i M_i$ for $i\in E$ by the maximum of these
numbers and take a subsequence with all the ratios converging.
Call a class with positive limit dominant. In each such class
only vertices in its marked set matter, since every other coordinate
is $O(M_i/L)$. In the first dominant class $i$ in graph order,
all marked readings must be positive. Indeed, at a negative one
the quotient from the dual of \eqref{eq:phloss} retains dimension
$\asymp M_i$, since the loss is $o(M_i)$. All earlier classes
of $E$ together contribute only $o(S_i M_i)$, giving a negative
quotient weight. Dually all marked readings of the last dominant
class must be negative, using a subrepresentation on that vertex
and later classes of $E$. Hence there are at least two dominant
classes, with a positive marked reading followed by a negative
one. This proves the comparison, including
\eqref{eq:phgaptest}.

\section{Mutation outside a block}\label{sec:phfork}

\subsection{Independent sets and orientations}

Until $d$ is used we may work with the skew-symmetric matrix and
the two independent row recursions. Mutations in an independent
set commute and square to the identity, also for real rows.
Thus a shortest word giving a specified violation of strict signs,
the lower bound or \eqref{eq:phD} can be divided into consecutive
maximal runs in independent classes. Each run selects a nonempty
subset once. We call such a run a step. A violation in the middle
of a proposed step would itself give a word ending there. This
convention therefore tests all stopping positions.

A step among vertices of a block, before the first change of absolute
weights, is \emph{balanced}
if its selected squared weights $l_i^2$ have equal sums in the two
opposite layers. In an ordinary block this means choosing matched
pairs. Their two weight columns to other vertices are equal,
with opposite directions. Thus a balanced step preserves the
absolute weights and only reverses incident edges. After any
number of balanced steps we can still label a vertex by its
current layer sign, reversing the sign when it is selected.
Each ordinary pair still has opposite signs and identical weights.
The swap layers are either both reversed or both unchanged.
The orientation between blocks $i<j$ is still the product of
the current signs. All of this also follows by the calculation
of whole blocks in Section~\ref{sec:phys}.

Consider the first unbalanced step in a block $P$. The remaining
blocks split into two sides according to their directions towards
$P$. Each side contains one member of each ordinary pair outside
$P$, and one entire swap layer if $P$ is ordinary. Within a side
the blocks in the original order after $P$ come first, followed
by those before $P$. Indeed the signs are constant on either
part, and opposite between the parts. Thus the classes on a side
are ordered. Label the two layers of $P$ for this step by $+$ and
$-$ so that the selected subset $S_+$ has larger sum of $l_i^2$
than $S_-$. Name the sides $O,I$ so that before the step
$O\to P_+\to I$, $I\to P_-\to O$. A cross entry from $o\in O$
to $i\in I$ has increment
\[
 L^2l_ol_i\left(\sum_{s\in S_+}l_s^2-
                         \sum_{s\in S_-}l_s^2\right)+o(L^2).
\]
This follows from \eqref{eq:phW}, since all frame corrections
are $o(L)$ and there are at most six summands. The difference
of square sums is from a finite set of strictly positive values.
The original entry is $O(L)$. No within-side edge changes.
Consequently at the end of this step there is an orientation
\begin{equation}\label{eq:phfork}
 O\longrightarrow U\longrightarrow I,\qquad
 O\longrightarrow I,\qquad I\longrightarrow D\longrightarrow O ,
\end{equation}
where $D=S_+\cup(P_-\setminus S_-)$ and
$U=(P_+\setminus S_+)\cup S_-$. From now on $D$ in this
orientation denotes the return set, disjoint from $U$ and
independent together with it. It is nonempty because $S_+$ is.
The two nonempty sides $O,I$ consist of ordered independent
classes as above. All different classes are fully joined, counting
$D,U$ as a single class. Every nonzero weight is at least $aL$,
and every $O,I$ weight exceeds both legs through any vertex of
$D$. At present the cross weights are $\asymp L^2$ and all
other positive weights $\asymp L$.

These last orientation and strict inequality properties persist.
The next step must choose $T$ in a class $H$ in $O$ or $I$.
Write $X,Y$ for its old in- and out-neighbors, $J=H\setminus T$.
If $H$ is in $O$, then $X$ is $D$ followed by the classes before
$H$ in $O$, and $Y$ is the rest of $O$ followed by $U,I$.
If $H$ is in $I$, they are respectively $O,U,I_{<H}$ and
$I_{>H},D$. The new lists and return set are
\begin{equation}\label{eq:phstep}
 O'=X,\quad U'=J,\quad I'=Y,\quad D'=T,\qquad
 w'_{xy}=Q_{xy}+\sum_{t\in T} w_{xt}w_{ty}
 \quad(x\in X,\ y\in Y).
\end{equation}
In fact, for a negative $Q_{xy}$ the old triangle through $t$
involves $D$, and $|Q_{xy}|$ is smaller than one of the two
legs, by the cross inequality. Since all legs are at least $aL$,
the new weight exceeds each contributing leg and is at least
half the sum of products. This proves the assertion and shows
also that $D,U$, when both present, become separate classes.
The row formulas are
\begin{equation}\label{eq:phtransfer}
 z'_x=z_x+\sum_{t\in T:z_t<0}w_{xt}z_t,\qquad
 z'_y=z_y+\sum_{t\in T:z_t>0}w_{ty}z_t .
\end{equation}
The selected readings change sign and those on $J$ are fixed.

For a bounded number of steps the exponents of the weights still
satisfy the triangle inequalities. Initially they are $1,2$.
At \eqref{eq:phstep} the cross exponent becomes the sum of the
leg exponents. The old exponent is at most this sum and the
lower estimate just proved excludes cancellation. Treat $D,U$
as copies with old distance zero and equal old distances to all
other classes. For a new cross pair and a third class on the
first side, add the unchanged distance from $H$ to the far end
to the old triangle inequality on the first side. This gives
the required inequality, and the second side works in the reverse
order. Through $H$ it is equality. For an unchanged pair the
distances on the other two legs have not decreased. This proves
the claim, with the maximum exponent at most doubling each step.

\subsection{Continuation from ordered subgraphs}

In a state \eqref{eq:phfork} with sign agreement call a choice
$T$ \emph{strong} if for every $t\in T$ and each opposite-sign
correction in \eqref{eq:phtransfer} from $t$ to $i$ we have
\begin{equation}\label{eq:phstrong}
 w_{it}|z_t|\ge2|z_i|
\end{equation}
for each row separately. A choice failing this condition is weak.
Use the three ordered subgraphs
\begin{equation}\label{eq:phthree}
 (O,U,I),\qquad(D,O),\qquad(I,D).
\end{equation}
The first will be called the middle graph.

\begin{lemma}\label{lem:phcontinue}
Suppose at a state \eqref{eq:phfork} both rows agree strictly in
sign and have absolute values at least $4$. Assume every nonzero
weight is at least three and every weight between $O$ and $I$
exceeds both legs through each vertex of $D$. Suppose the graphs
in \eqref{eq:phthree} are safe at radius $r\ge4$, with
$r^2\ge2\max(2,\max w_{ij})$.
After every nonempty word beginning with one of the following
steps the two rows agree strictly in sign and satisfy the lower
bound $4$ and \eqref{eq:phD}.
\begin{enumerate}
\item The choice is strong.
\item $D$ is all negative and $H$ is in $O$, or $D$ is all
positive and $H$ is in $I$.
\end{enumerate}
Here and in this lemma words follow the independent-class
convention above.
\end{lemma}

\begin{proof}
We describe a more general induction that will also apply when
the initial active graph is chosen differently. A vertex outside
$D$ is either active or assigned to a negative set $N_-$ or
a positive set $N_+$. After deleting active vertices, $N_-$
precedes $N_+$ in $(O,U,I)$, with either order possible inside
an independent class. The signs agree with these assignments.
A return vertex is active or external. For an external positive
return vertex $s$, all of $O$ is in $N_-$ with
$|z_i|\ge w_{si}|z_s|/2$ there. For an external negative one,
all of $I$ is in $N_+$ with the analogous bound. Every estimate
is required for both rows.

Each active vertex carries a root in a fixed initial system,
with its two evaluations equal to the current readings. Two
active nonreturn vertices have inner product $-w_{ij}$ if distinct.
Active return roots are mutually orthogonal. An active positive
return root has inner products $-w$ with active $O$, $+w$ with
active $I$, and zero with active $U$. For a negative return root
reverse the signs. Only distinct vertices are used in these rules.

Order the active vertices by
\[
 \big(D^{\rm act}_+,\ O^{\rm act},\ U^{\rm act},\
                    I^{\rm act},\ D^{\rm act}_-\big),
\]
where $+,-$ on $D$ denote signs. For any $n\in N_-$ insert it
at its position between the two ends of this list. Require, for
each row and every choice of real numbers at earlier active
vertices obeying
\begin{equation}\label{eq:phallow}
 0\le f_i\le\left[z_i+\sum_{j<i} f_j Q_{ji}\right]_+ ,
\end{equation}
the bound
\begin{equation}\label{eq:phbudget}
 z_n+\sum_{i<n}f_i Q_{in}\le-4 .
\end{equation}
The entries $Q_{ji}$ retain their signs. For $N_+$ impose exactly
the reversed condition, negating the rows and the matrix and
reversing the order. Independent ties do not matter. All readings
are required to have absolute value at least $4$.

First we prove that the combinatorial conditions propagate, subject
to the verification of active evaluations below. In
\eqref{eq:phstep} each selected vertex changes sign and becomes
an active or external return according as it was active or
assigned to $N_\pm$. The set $J$ keeps its assignments.
If $T$ meets $N_-$, place all of $X$ in $N_-$. Otherwise in
$X$ put the old negative returns in $N_-$ and keep all other
assignments. If $T$ meets $N_+$, place all of $Y$ in $N_+$.
Otherwise in $Y$ put the old positive returns in $N_+$ and keep
all other assignments. If an old external positive
return vertex lies in $X$, the selected set is
entirely in $N_-$ by its return bound. The reversed case in $Y$
is identical. These rules exhaust the vertices. The asserted
order of the two external sets follows from the old order since
one only adds an initial negative or a final positive part, with
old returns entering at the corresponding ends.

The active roots in $X$ which remain active are reflected in all
the selected negative active roots, and those in $Y$ in the
selected positive active roots. These are orthogonal families.
Their inner products with the vertices they change are $-w$,
including the retained old returns by their prescribed signs.
Thus reflection adds precisely the terms of
\eqref{eq:phtransfer}. Negate the selected roots and leave $J$
fixed. Within each side the inner products are preserved. If
both sides retain active vertices all of $T$ is active, and for
$x,y$ retained on opposite sides the old inner product is
$-Q_{xy}$, also when an old return is involved. Expanding the
new product subtracts $\sum_{t\in T}w_{xt}w_{ty}$, as the two
families of reflecting roots are disjoint and orthogonal. This
gives $-w'_{xy}$. With a selected root the sign of the product
changes on negating it and changes once more on the side it
reflects, giving the stated return rule. Reflections in roots
preserve the system of roots, by conjugation of simple reflections.

Suppose $T$ meets $N_-$, and take $t$ in that intersection.
There is no old $N_+$ in $X$. For every positive active $i$ in
$X$, taking only $f_i=z_i$ in the old bound for $t$ gives
$|z_t|\ge4+w_{it}z_i$. For an external positive return vertex
the return bound applies instead. In either case
$w_{it}|z_t|\ge2z_i$ since $w_{it}\ge2$. Hence for every $i\in X$,
even omitting all active contributions,
\[
 z_i+\sum_{s\in T\cap N_-} w_{is} z_s
        \le -w_{it}|z_t|/2\le-4.
\]
This holds for each $t\in T\cap N_-$, giving the new
external return bounds. The only possible earlier active vertices
for the new $N_-$ in $X$ are the newly positive returns. Their
total allowed input is at most the sum of the absolute values
of the negative active contributions just made, proving
\eqref{eq:phbudget} on $X$. The argument for $T$ meeting $N_+$
is obtained by reversing all arrows and signs.

For the remaining negative bounds, if $X$ retains active vertices,
the new positive returns can restore at most the previous readings
on $X$. An old negative return put in $N_-$ at the start of $X$
is independent of all old positive returns there, and its restored
reading is at most $-4$. At any other old $N_-$ in $X$ or $J$
the earlier allowed values, after dropping the new returns, can
be used in the old list, with omitted vertices assigned zero.
Indeed the surviving active vertices there form a sublist of the
old list, the edges within $X,J$ are unchanged and $J$ receives
nothing from $T$. This proves the bounds there, also when no
active vertex remains in $X$.

Consider finally $n\in Y\cap N_-$. It is an old negative exterior
vertex and $T$ has no member of $N_+$. Write $T_-,T_+$ for the
old negative and positive active selections. Only the new positive
returns $T_-$, the active vertices of $X,J$, and the active part
of $Y$ before $n$ can contribute. If all the new $f_i$ in $X$
are zero, the direct contribution of $T_-$ to $Y$ is nonpositive.
Use the old list with $T_+$ at its old positive readings, $T_-$
and $X$ at zero, and the values in $J,Y$ copied. This can only
increase the bounds at $Y$ and the input at $n$.

Otherwise some $i\in X$ has a strictly positive $f_i$. All of
$T$ must now be active. Raise each $f_t$ on $T_-$ to
$u_t=-z_t$ and increase $f_i$ by
$\sum_{t\in T_-}(u_t-f_t)w_{it}$. The increase is allowed since
the upper bound at $i$ was positive. Subsequent bounds within
$X,J$ do not decrease, and at $y\in Y$ the loss per unit $w_{ty}$
is covered by $w_{it}w'_{iy}>w_{ty}$. Thus the final input at
$n$ has not decreased. With these full values on $T_-$, the old
constraints on $X$ are restored. In the old list copy the values
on $X,J,Y$ and use
\[
 f_t^{\rm old}=\left[z_t+\sum_{i\in X}f_iw_{it}\right]_+
       \quad (t\in T).
\]
Only active indices enter a sum of allowed values. At each
relevant $y\in Y$, including $n$, old input minus new input is
\[
 \sum_{t\in T}w_{ty}\left(f_t^{\rm old}-z_t-
                                      \sum_{i\in X}f_iw_{it}\right)\ge0 ,
\]
by \eqref{eq:phstep}. Old positive active returns retained in $X$
were at the start of the old list. Old negative active returns
retained in $Y$ are after $n$. Hence the copied values really
occur in the required order and can be extended by zeros.
This proves \eqref{eq:phbudget}. Reversing gives the other bound.
Taking all values zero gives the required lower bounds on the
exterior vertices.

To verify active evaluations, suppose initially their subsystem
is an ordered graph with the simple vectors, or is obtained from
one by specified actual row mutations and deletion of vertices.
Thereafter execute only the selections active at the time of
selection in that graph. If an external negative selection is
omitted, all of $X$ leaves the active set. The omitted pivot
only changes readings in $X$ and edges between $X,Y$, besides
its own incident edges. The corresponding statement holds for
an external positive selection. Since selections in a class
commute, the retained principal matrix and readings are exactly
those of this actual subword. Moreover the root formulas above
are its linear forms on the given strict branch.

For an initial safe graph, suppose some active evaluation can
vanish in the prescribed neighborhood. Starting from one endpoint,
take the first zero on the segment to such a point among all
pivot expressions and the target expression, breaking ties in
word order. The earlier pivots are strict, and the expression
giving this zero is a root by the formulas just proved. This
contradicts safety. Applied inductively to each new active
evaluation, this proves agreement at the two endpoints and, for
its root $u$,
\begin{equation}\label{eq:phnorm}
 |zu|,\ |\hat z u|\ \ge r\|u\|_1
\end{equation}
with the initial rows on the left. Indeed perturb the initial
endpoint in the coordinate signs of the linear form. For active
roots $u,v$ the absolute inner product is bounded by
$\max(2,\max w_{ij})\|u\|_1\|v\|_1$ with the initial weights.
Thus \eqref{eq:phnorm} gives \eqref{eq:phD} for active pairs.
For an external return $s$ and a vertex $i$ forming a pair in
\eqref{eq:phD}, the return bound gives
$|z_i\hat z_s|\ge w_{is}|z_s\hat z_s|/2\ge8w_{is}$ and likewise
with the rows interchanged. Among the others only an active positive vertex pointing
to $N_-$ or an active negative vertex receiving an arrow from
$N_+$ needs checking, by the order of the external sets. Use
one nonzero allowed value in \eqref{eq:phbudget} or its reverse,
together with the absolute lower bounds. For active returns the
relevant side is also in the prescribed list, by
\eqref{eq:phfork}.

We verify the starting assignments. For a strong, all-positive
$T$, the new $Y$ is positive with at least half of each positive
contribution by \eqref{eq:phstrong}. Use $X,J$ as active vertices,
$Y$ as $N_+$ and $T$ as external negative returns. The active
graph is a restriction of the old middle or left graph, with
its readings unchanged. There is no active vertex after $Y$.
For all-negative $T$ use $J,Y$ and the reverse assignments.
For mixed $T$, use just $J$ as active and place $X,Y$ in
$N_-,N_+$ respectively. This proves (1).

For (2) suppose $D$ is negative and $H$ is in $O$. At the start
use all of the middle graph as active with simple roots.
In the first step $D$ comes first in $X$ and becomes $N_-$.
The selected negatives can only decrease its readings and their
positive return allowances can at most restore them. All other
vertices remain active, and their update is precisely the action
on the old middle graph. The argument above now applies. The
case of positive $D$ follows by reversal.
\end{proof}

\begin{lemma}\label{lem:phends}
After a step in \eqref{eq:phstep}, the two new end graphs in
\eqref{eq:phthree} inherit safety from the old three graphs if
the signs agree strictly throughout the two row segments,
before and after the step. If the old radius is $m/L^h$ and
all old positive weights are $O(L^P)$, use radius
$m/L^{h+P+2}$ after the step, provided all pivot signs are
unchanged on this neighborhood.
\end{lemma}
\begin{proof}
Consider a root wall in $(T,X)$. The negative vertices of $T$
are sources and have zero normal coordinates by
\eqref{eq:phsingle}. Mutate all of $T$ back. At a positive
source the normal changes by its simple reflection, and at a
negative source its zero coordinate remains zero. There is no
path through these sources. Thus the Gram matrix stays the
same and the normal is still a root. Prepending the inverse
moves gives a genuine wall. On $(X,T)$ this restores exactly
the old readings and edges since in \eqref{eq:phtransfer} only
$T$ affected $X$. The affine combination of the two rows is
restored as well, since both follow identical linear branches.
Errors grow by at most $1+24\max w_{ij}$, so the new wall would
meet the old neighborhood in a restriction of $(D,O)$ or the
middle graph. This is impossible. Use reversal for $(Y,T)$.
\end{proof}

\section{Matched pairs and the swap block}\label{sec:phmatched}

\subsection{A proper balanced step}

Take the last complete state before the first step that is not a
whole block. Suppose this step is balanced, so it selects a
proper nonempty set of ordinary pairs. For every ordinary pair
keep one representative, and in the swap block keep one layer.
The choice will be specified at the first unbalanced step. Give
the representatives the Gram matrix of Section~\ref{sec:phwall}
with one class per block and the original absolute weights.
For any balanced step represented by $T$ the update on this
system is right multiplication by $s_T$ on rows. In particular
it adds $\sum_{i\in T}z_i w_{ij}$ to the reading of each outside
vertex $j$. For ordinary selections this follows from the two
opposite directions at equal readings. The equality of the two
readings is preserved since the weights to both members of a
pair agree.

In the swap block the two layer rows always have the form
$D_\epsilon x+l_\epsilon y$ for common scalars $x,y$. Indeed
this holds initially, an ordinary contribution is of this form
by \eqref{eq:phW}, and a whole swap negates both layers.
When all six signs agree, the contributing set to each outside
vertex is one entire layer. Its scalar product with the weight
column is independent of the layer, so the representative formula
holds in this case too.

We verify the required signs. In the first proper selection the
sum $\sum_{i\in T}l_i z_i$ is one summand or the negative of
the omitted one, since $l^tD=0$. It has absolute value comparable
to the ordinary scale of that block and its sign agrees for
the two rows. Thus all outside readings acquire a common sign
and absolute values comparable to $L$ times this scale, dominating
all old readings by Lemma~\ref{lem:phgaps}. After that, each
next choice is in a different block. If the current maximum
absolute reading is $M$, the readings in that next block have
common sign and absolute values at least $cM$. The new outside
readings have absolute values between
\[
 aL A-M\quad\text{and}\quad b' L A+M,\qquad
 A=\sum_{i\in T}|z_i|\ge cM ,
\]
where $aL\le w_{ij}\le b'L$ on different blocks. Taking
$c>0$ sufficiently small to hold initially and $c\le a/(4b')$,
the same bound holds relative to the new maximum, and the new
outside minimum is greater than $2M$. This is a uniform induction
for both rows and all physical positions, proving also the sign
assertion used for the swap. If the word ends in this part,
\eqref{eq:phD} follows immediately from the original weights
and the uniform lower bound of order $m$.

Now suppose there is a first unbalanced step, in $P$.
By reversing directions and signs if necessary, all the readings
of $P$ before it are positive. Use \eqref{eq:phfork} and its
notation for the two layers. For the representative system take
$O$ and $P_-$, choosing the physical positions at the end of the
balanced part and keeping them fixed throughout. Before the
unbalanced step the restriction to these positions is ordered,
with $P_-$ preceding $O$. Denote the balanced product on the
representatives by
\[
 g=s_{S_1}\cdots s_{S_h},\quad h\ge1 .
\]
The first set is proper in an ordinary class. The representative
row before the unbalanced step is $zg$, using $z$ here for
the complete state, and similarly for $\hat z$.

After the step, use as active vertices $O$ and $P_-$, so that
$S_-$ lies in $U$ and the rest of $P_-$ consists of positive
active returns. On these vertices we have precisely the restriction
obtained by mutating $S_-$ in the ordered graph $(P_-,O)$.
The positive selections $S_+$ affect only $I$ and the edges
between the sides, apart from their own incident edges.
The roots in coordinates of the complete state are
\[
 g s_{S_-}e_i\ (i\in O),\qquad
 -g e_t\ (t\in S_-),\qquad g e_t\ (t\in P_-\setminus S_-).
\]
Their inner products are those in Lemma~\ref{lem:phcontinue},
since the selected source roots are orthogonal and the others
are reflected in them or unchanged if orthogonal to them.
Place the unselected vertices of $P_+$ and all of $I$ in $N_+$.
The selected $S_+$ are external negative returns. Every vertex
of $I$ receives a positive correction with the half-product
lower bound from each member of $S_+$, by the preceding bound
$cM$ and $aL$. There are no later active contributions to $N_+$
except possibly within one independent class, where the weights
vanish. Thus the allowance conditions hold.

We prove the analogue of \eqref{eq:phnorm} with $r=m/L^2$ in
the coordinates of the complete state. Take the segment between
the representative rows there and its open neighborhood of that
radius. All complete-state signs, the first proper selection and
the entire balanced growth argument persist on the neighborhood.
The initial whole-class reflection also produces the signs and
bounds of the corresponding adjacent complete state, since its
error is $O(m/L)$. These are statements about the linear
reflections on representatives. The first proper ordinary
selection still has the asserted gap because the perturbation
of its weighted sum is $O(m/L^2)$.

Suppose a first zero of an active linear expression is attained,
as in the proof of Lemma~\ref{lem:phcontinue}. Write $x$ for the
perturbed complete row. The normal on the ordered graph
$(P_-,O)$ at $xg$ is a root $\gamma$. Indeed the active subword
starts with the actual source mutations $S_-$, and all subsequent
active linear forms arise by reflections and negations as in
Lemma~\ref{lem:phcontinue}. The change of coordinates $g$ is
itself a product of reflections. In the complete coordinates
the normal is $v=g\gamma$. Reduce $v$ as in \eqref{eq:phroot},
up to sign. It cannot be simple or consist just of a whole class
followed by a simple vector, by the two complete-state bounds.
Its first action cannot be a proper ordinary selection, by the
growth argument, which applies to any subsequent formal reflections
in successive different classes. Therefore in $g^{-1}v$ there
is a reduced expression up to sign
\begin{equation}\label{eq:phpeel}
 s_{S_h}\cdots s_{S_2}s_T s_C d .
\end{equation}
Here $T=S_1$ or its class complement, and $C$ is outside that
first class. In fact if $v$ begins in the class of $S_1$ it
begins with a whole-class reflection, which leaves the complement.
Otherwise it leaves $S_1$ unchanged. The remaining positive
root $d$ has maximum outside the class of $C$. By
\eqref{eq:phrootgain} the displayed expression is nonnegative,
so we choose this sign of the wall normal.

Remove the initial factors through $s_{S_2}$ in succession.
At the stage with first set $S_j$, the row on the support
is $xs_{S_1}\cdots s_{S_j}$. If the common outside sign
after that action is positive, the negative vertices in the
support are precisely $S_j$. Indeed the whole class had the
same positive sign before the action, since its contribution
dominated all outside readings. Every vertex in the last class
of the support must be negative by \eqref{eq:phsingle}.
Since the support contains all of $S_j$ and there is only one
class of its block on the support, that last class is $S_j$.
For negative outside sign use the first class, whose vertices
are positive. In either case mutate $S_j$ at these sinks or
sources. On the support this reflects the row and the normal
by the same simple reflections in dual coordinates, removing
the factor in \eqref{eq:phpeel} and restoring the preceding row.
The selected class moves intact to the opposite end. No internal
edge on the remaining support changes, and the support can only
shrink by \eqref{eq:phrootgain}. Vertices outside it have zero
normal coordinates and do not affect this argument. The wall
persists by prepending the inverse moves.

At $s_T$ the outside sign is still uniform. For positive outside
sign the last class on the support must be negative and hence
must consist of the supported vertices of the block of $S_1$.
For negative outside sign the same holds at the first class
with positive readings. This class contains $T$, possibly
properly. Mutate $T$ alone at that end. The graph on the
support is still ordered, possibly
with this block split between the two ends and no arrows between
its parts. The normal is $s_C d$ and the row is now the restriction
of $x$ or its reflection in the entire first block. Thus each
ordinary scale and the swap scale belong to a single complete
state, with the same bounds up to the $O(m/L)$ error.

Put $M=\max d$. Each selected coordinate in $C$ is $\asymp LM$,
the others are at most $M$. If $C$ is ordinary, a single such
coordinate times its absolute reading dominates the total absolute
weight outside its class by Lemma~\ref{lem:phgaps}, contradicting
\eqref{eq:phclass}. If $C$ is in the swap block, let $E$ be the
first set of $d$, using its singleton for a simple vector.
This is in an ordinary block. Its coordinates are $\asymp M$,
and all remaining coordinates of $d$ are $O(M/L)$. Even if that
ordinary block has split, $E$ lies entirely in one part. Indeed
\eqref{eq:phsingle} at any $i\in C$ gives
\begin{equation}\label{eq:phomitted}
 \sum_{j:x_i'Q'_{ij}<0} w_{ij} d_j\le d_i\le M ,
\end{equation}
where $x',Q'$ are the current row and matrix. Each term from
$E$ would be $\gg LM$, so all of $E$ must be on the same side.
The two leading scales of absolute weight are now $L\tau M$
and $R_E M$, where $R_E$ denotes the scale of this ordinary
block. All other ordinary terms total $O(N^{2d_0}R_E M/L)$,
and other swap terms $O(\tau M)$. The two leading scales are
separated by Lemma~\ref{lem:phgaps}, so \eqref{eq:phclass} at
a vertex in the larger class again gives a contradiction.
In using this inequality one may restrict the representation
to the support since the other spaces are zero. This proves
\eqref{eq:phnorm} in the complete coordinates. The initial Gram
entries are $O(L)$, so the continuation proof now gives
\eqref{eq:phD} throughout this case.

\subsection{The first partial step in the swap block}

Suppose the first step after complete states is an unbalanced
selection in the swap block. Consider either wing $O,I$ of
\eqref{eq:phfork}. The contributing set at a fixed wing is
the intersection of the selection with one of the two sets
computed in Section~\ref{sec:phys}. If empty or full in this set,
the readings are those before or after the whole swap. Otherwise
the proper subsum calculation gives corrections of uniform sign
on the wing and size $\asymp L\tau$. For each ordinary block
compare this with $R_i$ by Lemma~\ref{lem:phgaps}. The new size
is $\asymp\max(R_i,L\tau)$ in this last case and the signs agree
between the two rows. These conclusions remain valid on the
segment and after perturbing by $m/L^2$, even after one further
selection in the swap block. Indeed such a selection just takes
symmetric difference with the previous one, and a perturbation
of the current row changes by at most a factor $O(L)$.

Use $R_0$ at the complete state. Within a wing the ratios of
absolute readings are $O(N^{2d_0})$, across the wings at most
$O(LN^{2d_0})$, and the ratio of any swap reading to any ordinary
one is $O(N^{2d_0})$. This follows by taking the maximum with
the same extra size $L\tau$ throughout a given wing when the
correction is partial. In particular all next choices are strong.
We check the three graphs in \eqref{eq:phthree} at radius
$m/L^2$. For the end graphs treat the swap class as the middle
class with one side empty.

Suppose there is a wall with normal $s_T d$ as in
\eqref{eq:phroot}, omitting the immediate case of a simple
vector. Write $M=\max d$. If $T$ is in a wing, all its readings
have one sign by \eqref{eq:phomitted}, applied here to the
maximum of $d$ and the current ordered graph. The absolute
reading weighted by the normal at any $i\in T$ dominates all
terms outside its class. For the same wing and the swap class
this follows from \eqref{eq:phrootgain} and the ratio bounds.
For every opposite-wing vertex $j$, with normal denoted by $v$,
we have $aL^2v_j\le v_i+M$ by the reflection formula. This
gives an error of relative order $O(N^{2d_0}/L)$ also there.
This contradicts \eqref{eq:phclass} at $i$.

Suppose $T$ lies in the swap class. Reverse signs and directions
to make its readings positive, possible again by
\eqref{eq:phomitted}. The maximum of $d$ is on the right.
Mutate $T$ on the actual graph. The new normal $\gamma$ equals
$d$ outside $T$, and at $i\in T$ it is
\[
 \gamma_i=d_i-\sum_{o\text{ on the left}}w_{io}d_o\in[0,d_i].
\]
If $d$ is simple, this contradicts the nonzero updated reading
at its vertex. Otherwise let $d=s_E f$ and $\nu=\max f$,
with $E$ in the right wing. We show that the updated readings
on $E$ have one sign. For $r\in E$ the sum
$d_r+f_r=\sum_j w_{rj} f_j$ can be divided according to the
directions after mutation. Each term from $i\in T$ splits as
\[
 w_{ri}\gamma_i
   +w_{ri}\sum_{o\text{ on the left}}w_{io} f_o .
\]
The first is the outgoing contribution after reversal, the
second the added incoming contribution through $i$. All other
terms keep their original direction. Thus
\eqref{eq:phsingle} with the new normal implies that the unused
side of the sum is at most $f_r\le\nu$. A maximum coordinate
of $f$ is outside the class of $E$. If outside $T$, its original
term alone is at least $aL\nu$ and has the same direction for
every $r$. If at $i\in T$, one of $\gamma_i$ and $f_i-\gamma_i$
is at least $\nu/2$, again forcing the same choice for every
$r$. This proves the sign assertion. Apply the preceding
dominance estimate to $d=s_E f$ using the original weights
and the new readings. It still applies to $\gamma$ since only
coordinates in the swap class can have decreased, and all the
reading ratios hold after the further selection. Each vertex
of the class of $E$ outside $E$ has normal coordinate at most
$\nu$, whereas $d_r\ge(aL-1)\nu$ on $E$. Thus even the sum of
their absolute contributions is $O(N^{2d_0}/L)$ times that of
any $r\in E$. The terms on $E$ have one sign, so the pairing
cannot vanish.
This proves safety. The lower bounds and \eqref{eq:phD} at
the first step follow from the bounds of order $m$ and weights
$O(L^2)$. Lemma~\ref{lem:phcontinue} finishes this case.

\section{A partial selection in an ordinary block}\label{sec:phordinaryexit}

There remains the case in which the first step that is not a
whole block is an unbalanced selection in an ordinary block $P$.
Use \eqref{eq:phfork} and set $R=R_P$ in this and the next
section. A reading on an ordinary block at either adjacent
complete state will be said to have ordinary scale. We use the
same term for $R$ and $R_0$. All absolute values of a given scale
are comparable to that scale. We always allow either row, a
point on their segment, and a perturbation in the neighborhood
specified for safety.

\subsection{Changes in the middle class}

Write $r_g$ for the complete reading at position $g$ of either
layer of $P$, and let $p_g,n_g$ be the indicators of $S_+,S_-$.
Write $x_i$ for a complete reading outside $P$. After the step
it becomes
\[
 z_i=x_i+\sum_{g=1}^3\mu_{\alpha g}w_{gi}r_g
 \quad (i\in\alpha,\ \alpha=O,I),\qquad
 (\mu_{Ig},\mu_{Og})=
 \begin{cases}
 (p_g,n_g)& r_g>0,\\
 (n_g,p_g)& r_g<0 .
 \end{cases}
\]
Here $w_{gi}$ is the common weight to $i$ from both copies of
$g$. In $U$ the possible readings are $r_g$ if $p_g=0$ and
$-r_g$ if $n_g=1$. For a subset $T$ of $U$, consider the linear
expression
\begin{equation}\label{eq:phformal}
 Z_i(T)=z_i+\sum_{u\in T}w_{ui}z_u
        =x_i+\sum_g c_{\alpha g}(T)w_{gi}r_g .
\end{equation}
The second equality uses unperturbed rows. It is a formal sum,
in which the sign of a selected reading need not cause an
actual correction to this side. Each $c_{\alpha g}$ is the
original indicator plus the number of chosen copies with reading
$r_g$ minus the number with reading $-r_g$. Thus it belongs to
$\{-1,0,1,2\}$. For $I$, positive $r_g$ allow at most $1$,
negative $r_g$ give at least $0$. For $O$ exchange these roles.
Since both signs occur, a constant triple is either zero or one.

For a constant triple, the readings are the original complete
ones or those after the whole ordinary step. Otherwise all
$Z_i(T)$ on the side have the same sign and size $\asymp LR$.
Indeed the leading expression is
$Ll_i\sum_g c_{\alpha g}l_g r_g$. On either axis in
\eqref{eq:phaxes}, writing the third entry as the negative sum
of the other two shows that a zero combination would require
\[
 (c_1-c_3)a_1+(c_2-c_3)a_2=0 ,
\]
where $a_1,a_2$ are the first two entries of that axis. In
both cases the ratio in lowest terms has numerator or denominator
in absolute value greater than $3$, so this forces equality of
the $c_g$. There are finitely many differences. Hence the gap
persists under the $O(1/N)$ directional errors and the lower
order terms in \eqref{eq:phW}. The sign agrees in both systems.
For $T=\varnothing$ we call the side \emph{large} in the
nonconstant case, and \emph{small} otherwise. A small side can
have distinct scales in its different classes.

Call $T$ admissible for $I$ if its readings are all positive,
and for $O$ if they are all negative. These are precisely the
directions of possible contributions. For a fixed side there is
at most one admissible $T$ giving a constant triple. To see this,
let $P_+,P_-$ in the next display denote the sets of positions
with $r_g>0,r_g<0$ respectively, irrespective of the two layers.
The necessary and sufficient conditions for an admissible
constant value are
\begin{equation}\label{eq:phmask}
\begin{array}{c|cc}
 &0&1\\ \hline
 I&S_+\subseteq P_-& S_-\supseteq P_-\\
 O&S_+\subseteq P_+& S_-\supseteq P_+
\end{array}
\end{equation}
Indeed on $I$ the only admissible addition at a positive position
is the unselected copy in layer $+$, available exactly if $p_g=0$.
It raises the coefficient to one. At a negative position the only
admissible addition is the selected copy in layer $-$, available
exactly if $n_g=1$. It lowers the coefficient to zero. Thus a
constant zero requires every positive position to start at zero,
and a constant one requires every negative position to start at
one. The remaining changes are forced in each case. Interchanging
the signs gives the test on $O$. Both columns cannot apply in a row, since
\begin{equation}\label{eq:phsquare}
 \sum_{g\in S_+} l_g^2>\sum_{g\in S_-}l_g^2 .
\end{equation}
If both sides allow a constant value, those values must be
opposite, since equality would require $S_+=\varnothing$ or
$S_-$ full. In particular $S_+$ is contained in one sign set
and $S_-$ contains the other. For the second axis of
\eqref{eq:phaxes} the split is $\{1\},\{2,3\}$, with
\[
 \max(l_2^2,l_3^2)<l_1^2<l_2^2+l_3^2 .
\]
Consequently the sole possibility is $S_+=\{2,3\}$ and
$S_-=\{1\}$. Both sides are then already small.

We need one more consequence when $I$ is small and $O$ is
large positive. In this case there is a single negative vertex
$t_0\in U$ whose contribution to $O$ restores the complete
readings opposite to the choice on $I$. Every other nonempty
choice of negative vertices in $U$ gives a negative result on
$O$ of size $\asymp LR$. Moreover the direction is the first
axis in \eqref{eq:phaxes}. Here are the details. If the initial
$I$ indicators are zero, then $S_+\subseteq P_-$ and
$S_-\subseteq P_+$. The sum on $O$ can be positive only if
$S_+$ omits a negative position and $S_-$ is nonempty.
Thus $S_+$ consists of one of two negative positions and $S_-$
is the sole positive position. By \eqref{eq:phsquare} this
positive position cannot be $1$. It must be $3$ on the negative
of the first axis. The choices are
\[
 (S_+,S_-)=(\{1\},\{3\})\quad\text{or}\quad
               (\{2\},\{3\}).
\]
The missing negative position alone makes all three $O$
indicators one, while the negative copy of position $3$ by
itself makes the sum negative. If the $I$ indicators are one,
replace $r$ by $-r$ and $(p,n)$ by $(1-n,1-p)$. This preserves
\eqref{eq:phsquare}, the weighted $O$ sum since $\sum l_g r_g=0$,
and the multiset of available readings in $U$, interchanging
the copies. It complements the indicators on both sides.
The other two choices are therefore $(\{1,2\},\{1,3\})$
and $(\{1,2\},\{2,3\})$ with the positive first axis.
This proves the assertion, including exact restoration at $t_0$,
because the two weight columns for each position coincide.

In particular the first unbalanced step preserves strict sign
agreement and the lower bounds, and satisfies \eqref{eq:phD}
since the weights are $O(L^2)$ and the readings at least a
constant times $m$. All estimates on \eqref{eq:phformal} hold
on the indicated segment. In a ball of radius $m/L^6$ at this
step the extra error even after a formal change is $O(m/L^5)$.

\subsection{The end graphs}

We show that $(I,D)$ is safe at radius $m/L^6$. Reversal proves
the same for $(D,O)$. If the first reflection set of a proposed
wall normal is in $D$, its vertices are sinks and must have
negative readings by \eqref{eq:phsingle}. Mutate this set back
in the restriction. The normal loses just this reflection,
and the moved vertices become sources. There are no edges
between the two parts of $D$. The wing readings have undergone
the symmetric difference of the original selection with the
moved set. They are therefore either large of common sign or
those of one complete state, with the above error bounds.
If the first set was already in $I$, use the original graph.
A simple normal is impossible in either situation since the
readings are nonzero.

We now have a normal $s_C f$ with $C$ in the wing and
$M=\max f$ outside that class. Each selected coordinate is
$\asymp LM$. If the side is large or $C$ is ordinary, one such
coordinate times its absolute reading dominates the other
classes, contradicting \eqref{eq:phclass}. Otherwise $C$ is
in the swap layer. The first set of $f$ lies in one ordinary
class, possibly $D$, and cannot straddle the two parts of $D$
by \eqref{eq:phomitted}. Its coordinates are $\asymp M$, the
others $O(M/L)$, with the same interpretation for a simple $f$.
As in the last comparison of Section~\ref{sec:phmatched}, compare
$L\tau$ with that ordinary scale using the trace for the chosen
complete state. This again contradicts \eqref{eq:phclass}.

\subsection{Two middle graphs}

We prove safety of the middle graph
\begin{equation}\label{eq:phMGa}
 O,\ U,\ I
\end{equation}
at radius $m/L^6$. We include in the same proof a second
middle graph needed after one weak choice. For
\eqref{eq:phMGa} with both wings small, the comparison
\eqref{eq:phgaptest} applies directly by Lemma~\ref{lem:phgaps}
with $P=2$. We may thus assume at least one wing large in
\eqref{eq:phMGa}.

For the second graph assume that $O$ is large positive, $I$
small, and write $I=(A,F,B)$ with $F$ its swap class.
The letters $A,B$ here denote lists of ordinary classes, either
possibly empty. Let $K$ be a weak selection in $F$, and
$J=F\setminus K$. Write $\beta$ for the trace scale on $I$,
$\alpha$ for the other trace scale and $x=L\beta$.
Weakness implies $x=O(N^{2d_0}R)$, since the edges to $O$
have degree two in $L$ and all others degree one.
In particular $\beta<N^{-d_1}R_0$. As the first axis applies,
Lemma~\ref{lem:phgaps} gives
\begin{equation}\label{eq:phother}
 \alpha\ge N^{-d_1}R_0 .
\end{equation}
Let $K^-,K^+$ be the parts of $K$ of negative and positive
reading before this step. For this second graph assume
$K^-=\varnothing$ or $x\prec R$. The new middle graph is
\begin{equation}\label{eq:phMGb}
 O,\ U,\ A,\ J,\ Y,\qquad Y=(B,D).
\end{equation}
In fact $K^-$ sends a negative correction of size $L^2\beta$
to $O$ and of size $x$ to $U,A$ when present, while $K^+$
sends a positive one of size $x$ to $Y$ when present.
The signs are unambiguous since Lemma~\ref{lem:phgaps}
separates $x$ from every ordinary scale. The old $O$ remains
large positive and the old $U$ retains its signs and scale $R$.
Within each list the edge exponents are one. Between lists the
exponents are as follows, obtained by adding the two exponents
through $K$ in \eqref{eq:phstep} for newly crossed pairs.
\begin{equation}\label{eq:phpowers}
 \begin{array}{c|cccc}
     &U&A&J&Y\\ \hline
 O   &1&2&2&3\\
 U   & &1&1&2\\
 A   & & &1&2\\
 J   & & & &1
 \end{array}
\end{equation}
We prove safety at radius $m/L^{10}$ here. In both graphs we
may shrink the radius. In \eqref{eq:phMGb} the right side of
$U$ means $(A,J,Y)$. We use \eqref{eq:phformal} with the
\emph{current} row and weights to define $Z_i(T)$ by its
first expression.

In \eqref{eq:phMGb} the corrected values on $O$ for
$T=\{t_0\}$ are the restored ordinary and swap readings found
above, plus
\begin{equation}\label{eq:phres}
 \sum_{k\in K^-}z_k^{\rm old}
       \big(w_{ko}^{\rm old}+w_{kt_0}^{\rm old}w_{t_0o}^{\rm old}\big)
 \qquad(o\in O),
\end{equation}
where the superscript refers to the state before $K$.
Indeed the weights within $O,U$ are unchanged, and both their
readings received the indicated negative terms. This residual,
if present, is negative of size $L^2\beta$. All other admissible
choices for $O$ have size $LR$, positive for the empty choice
and negative for every other one. The correction error to this
last assertion is $O(Lx)=o(LR)$ when $K^-$ is present. On the
right of $U$ any nonempty admissible selection contributes a
positive term of scale $LR$ to $A,J$ and $L^2R$ to $Y$,
dominating their previous readings. At all times these
comparisons hold on the row segment and the specified open
neighborhood. In particular even the residual calculation has
error $O(m/L^8)$ under the latter perturbation.

\begin{lemma}\label{lem:phmiddle}
Both \eqref{eq:phMGa} and \eqref{eq:phMGb} are safe with the
radii just specified.
\end{lemma}

\begin{proof}
Suppose there is a wall with positive root normal $v$ at a row
$z$ in the appropriate neighborhood. Use the reduced expression
\eqref{eq:phroot}. Call each set outside the class $U$ an event,
including a final simple vector outside $U$. Number the events
from left to right. Reading the expression from right to left,
let $g_{ri}$ be the increment of coordinate $i$ at event $r$,
zero at unselected vertices. For a final simple vector use
increment $1$. Let $M_r$ be the maximum just after constructing
that event. Every positive $g_{ri}$ is comparable to $M_r$.
Let $P_r\subset U$ be the symmetric difference of the selections
in $U$ to the left of event $r$. For $i\notin U$ we have
$v_i=\sum_r g_{ri}$. For $u\in U$ we have
\begin{equation}\label{eq:phincr}
 v_u=\delta_u+\sum_{r:u\in P_r}\sum_{i\notin U}w_{ui}g_{ri},
 \qquad
 zv=\sum_u z_u\delta_u+\sum_r\sum_{i\notin U} Z_i(P_r)g_{ri}.
\end{equation}
Here $\delta_u=0$ unless the final simple vector is at $u$, in
which case $\delta_u=(-1)^j$ for $j$ the number of preceding sets
containing $u$. Indeed a fixed increment outside $U$ remains
in that coordinate, and a subsequent reflection at $u$ toggles
its contribution there between zero and the full weighted
increment. A final simple vector at $u$ itself only changes sign
in this calculation.

Denote the two partial sums of the last double sum, over events
on the right and on the left, by $Q_R,Q_L$ respectively. When
$U$ is empty every $P_r$ is empty and all sums over $U$ vanish.
In the representation of Lemma~\ref{lem:phwall} take the full
spaces on the right, and also at all positive vertices in $U$,
and zero elsewhere. This is a subrepresentation. Its weight
inequality, by \eqref{eq:phincr}, is
\begin{equation}\label{eq:phwrong}
 Q_R+\sum_{u\in U:z_u>0} z_u\delta_u+\mathcal E\le0,\qquad
 \mathcal E=\sum_r\sum_{\substack{u\in P_r\\
                    \text{wrong sign}}}\ \sum_{i\notin U}
                        |z_u|w_{ui}g_{ri}.
\end{equation}
Here a wrong sign means negative for a right event and positive
for a left event. Indeed a negative formal contribution to the
right has to be removed and a positive one to the left must be
included, both increasing the sum.

We specify a size $S_r$ for each event. For an inadmissible
$P_r$ use $L^{p_{Ui}}R$ in the class of the event. This bounds
all its absolute readings $|Z_i(P_r)|$ up to a fixed factor, and
the event contributes at least a fixed positive multiple of
$S_r M_r$ to $\mathcal E$. For admissible $P_r$ use the actual
common scale of $|Z_i(P_r)|$. In \eqref{eq:phMGa} this is $LR$
or a complete scale. In \eqref{eq:phMGb} the possibilities are
listed below. A term from a correction is used only when present
and dominant.
\[
\begin{array}{c|l|l}
 &\text{restored or unchanged choice}&
       \text{all other choices}\\ \hline
 O\ (P_r=\{t_0\})&
   \text{ordinary scale},\ \alpha,\ \text{or }L^2\beta\ (-)& LR\\
 A\ (P_r=\varnothing)&
   \text{ordinary scale or }L\beta\ (-)& LR\\
 J\ (P_r=\varnothing)& \beta &LR\\
 Y\ (P_r=\varnothing)&
   \text{ordinary scale or }L\beta\ (+)& L^2R
\end{array}
\]
The last column includes the inadmissible choices with their
assigned sizes. The indicated signs hold on the entire class.
The possible terminal term in $U$ has size $R$.

Only a bounded number of events need be compared. In
\eqref{eq:phMGa} call a trace smaller than $N^{-d_1}R_0$
exceptional. Two successive events cannot both use exceptional
scales. Within one side this would require the same swap class
twice, separated by a nonempty $U$ selection, which changes
$P_r$ and contradicts uniqueness in \eqref{eq:phmask}.
On opposite sides the two constant choices must be opposite.
Both traces would be exceptional, forcing the second axis.
By \eqref{eq:phmask} and \eqref{eq:phsquare} both wings would
already be small, a case settled earlier. In \eqref{eq:phMGb}
the only event that can be smaller than $N^{-d_1}R_0$ and all
ordinary scales is $J$ with $P_r=\varnothing$, by
\eqref{eq:phother} and the rule of taking the larger scale on
correction. Two such events cannot be consecutive either.

In particular, if there are at least two events then one of
the first two has $S_r\ge N^{-d_0-d_1}R_0$. Every size is
$O(L^2 N^{d_0} R_0)$. Each step inward in the reduced
expression decreases the maximum by a factor at least $aL-1$.
Thus the total size $S_rM_r$ from the sixth event onward,
including a terminal term after those events, is at most
\[
 O\big(L^2 N^{d_0}R_0 M_2/(aL-1)^4\big)
       =o(N^{-d_0-d_1}R_0 M_2).
\]
For the terminal term use the maximum $1$ of its simple vector.
If there are at most five events, compare all of them and any
terminal term. The case with only a terminal term is immediate.

Let $B_*$ be the largest compared size $S_r M_r$, including
the terminal size if present in the comparison. Take a subsequence
on which the ratios to this maximum converge, and call a term
dominant when the limit is positive. We record in detail the
possible ties. Between two events the ratio of their maxima is
comparable to $L^k$ with $k$ the sum of the successive edge
exponents in the intervening reflection list. Between successive
events at most one $U$ selection occurs. Thus for the first five
events and a terminal term all these exponents are less than
$100$. By Lemma~\ref{lem:phgaps}, writing each size as $L^e$
times its base scale, a later event can tie an earlier one only
if its exponent $e$ is larger by exactly $k$ and the two base
scales are comparable. In particular the terminal term cannot
tie. For \eqref{eq:phMGa} the only potential tie would have
$k=1$ and go from a complete scale to $LR$. Such events are
on one side, with the same $P_r$, so their correction type is
the same. This is impossible.

For \eqref{eq:phMGb} the base $\beta$ is smaller than every
ordinary scale and $\alpha$ by a factor tending to zero. The
ordinary scales and $\alpha$ can therefore be treated together.
A change from degree zero to degree one at distance one in this
group would require a change of $P_r$ within the same side.
Indeed on the left it would change $\{t_0\}$, and on the right
it would change the empty set. A change from zero to two would
end in $Y$. From the left the distance is at least three, and
from the right a change of $P_r$ through $U$ costs at least
three to reach $Y$. The only tie of degrees one and two is
$J$ followed by $Y$ at distance one with the same nonempty
$P_r$. For the base $\beta$ the degrees zero, one and two are
at $J$, at $A,Y$, and at $O$ respectively. The distance from
$A,Y$ to $O$ is at least two. Thus only $J$ followed by one
of $A,Y,O$ is possible. In particular at most two events tie.

We exclude each tie in \eqref{eq:phMGb}. All contributions of
nondominant events, in absolute value, sum to $o(B_*)$.
\begin{enumerate}
\item For $J,Y$ with the nonempty selection, the left side
and terminal term are $o(B_*)$. The right side also has sum
$o(B_*)$ since $zv=0$. By \eqref{eq:phwrong} we get
$\mathcal E=o(B_*)$. Hence both selections are admissible,
and both terms are positive of size comparable to $B_*$.
\item For $J,O$ with base $\beta$, the dominant term on $O$
is negative by \eqref{eq:phres}. The right side then has positive
sum comparable to $B_*$, contradicting \eqref{eq:phwrong}.
\item For $J$ and $A$ or $Y$ with base $\beta$, both selections
are empty. All formal corrections to right events together
have absolute size $o(B_*)$, since every nonempty choice on
the right was assigned $L^{p_{Ui}}R$. If the dominant class
is in $Y$, take all of $Y$ as a subrepresentation, with strictly
positive weight. If it is in $A$, take all of $J,Y$. Its
weight is the right sum minus the negative contribution on
$A$, up to $o(B_*)$. The right sum is $o(B_*)$ by $zv=0$,
so this again gives positive weight.
\end{enumerate}

It remains to rule out a unique dominant event. A terminal
term alone cannot dominate by \eqref{eq:phincr}. Both side
sums are now $o(B_*)$, again by $zv=0$, so
$\mathcal E=o(B_*)$. In particular the dominant choice is
admissible. If the selected readings $Z_i(P_r)$ were all of
one sign the event could not cancel. Hence in \eqref{eq:phMGa}
this choice restores a complete value, and in
\eqref{eq:phMGb} it is the indicated restored or unchanged
choice in the table. Call it $T$.

Suppose first that the dominant event is on the right. All right
events with $P_r\ne T$ satisfy in total
\begin{equation}\label{eq:phcost}
 \sum_{r:\,P_r\ne T,\ \text{right}}L^{p_{Ui}} R M_r=o(B_*) ,
\end{equation}
where $i$ belongs to event $r$. This follows from uniqueness in
\eqref{eq:phmask} for the first graph and from the last column
of the table for the second. For each $u\in T$, using
\eqref{eq:phincr}, \eqref{eq:phwrong} and \eqref{eq:phcost},
\[
 z_u\left(v_u-\sum_{i\text{ on right}}w_{ui}v_i\right)=o(B_*).
\]
Indeed allocations from the left to this positive $u$ have
wrong sign, the terminal term is small, and every missing right
allocation costs at most the corresponding summand of
\eqref{eq:phcost}. Select a positive corrected vertex in the
dominant event and denote by $G$ that vertex together with all
strictly later right classes. Use full spaces on $G$, zero on
the other wing vertices, and for $u\in T$ the common kernel of
the maps to the right outside $G$, setting the remaining $U$
spaces to zero. This is a subrepresentation of weight at least
\begin{align*}
 &\sum_{i\in G}z_i v_i+
   \sum_{u\in T}z_u\left(v_u-\sum_{i\text{ on right},\,i\notin G}
                                                w_{ui}v_i\right)\\
 &\qquad=\sum_{i\in G} Z_i(T)v_i+o(B_*)
     =\sum_r\sum_{i\in G} Z_i(P_r)g_{ri}+o(B_*) .
\end{align*}
The last identity uses \eqref{eq:phcost} to change the choices.
Only the selected positive vertex of the dominant event occurs
in $G$ from that event. Its contribution is comparable to $B_*$,
a contradiction. For a dominant left event take a negative
corrected vertex and all earlier left classes. Use the quotient
on these spaces and at $u\in T$ divide by the sum of the images
from omitted left vertices. The other spaces are zero. Since
$z_u<0$, the same dimension estimate now gives an upper bound
for the quotient weight, with right replaced by left. The left
version of \eqref{eq:phcost} follows from the same uniqueness
or the $O$ row of the table. The result is strictly negative,
again impossible. This proves the lemma.
\end{proof}

\section{Weak choices and completion of the reduction}\label{sec:phweak}

We now apply Lemmas~\ref{lem:phcontinue} and \ref{lem:phends}
to the remaining steps. The initial three graphs for the ordinary
selection are safe by the preceding section. For the bounded
number of subsequent steps considered explicitly below, every
correction from a sign group has one scale. A group of negative
vertices sends negative corrections only to its in-neighbors,
and a positive group sends positive corrections only to its
out-neighbors. The absolute contributions add within each group.
All comparisons of a correction and the old scale use
Lemma~\ref{lem:phgaps}, except when the signs already agree
or an explicit restoration is used. We give the checks below.
In particular if one of two scales is larger by a factor tending
to infinity, the corresponding sign is retained, and the new
absolute value is comparable to the larger scale. This applies
at both endpoints of the segment, hence also along it.

At each step the two new end graphs inherit safety by
Lemma~\ref{lem:phends}. Only the new middle graph needs to be
checked. Its vertex count is at most $24$ and the largest edge
exponent in these checks is at most $16$, from the initial
exponent $2$ and three doublings. In applying the marked-set
comparison of Section~\ref{sec:phwall} we use scales of the
form $L^e s$ with $0\le e\le 6$ and $s$ a complete scale.
Two dominant classes must have comparable bases and the
difference of their exponents must cancel exactly the exponent
of the ratio of the maxima. This follows from
Lemma~\ref{lem:phgaps} since $24(24\cdot16+3)16+6<b$.
In particular, different classes with equal exponents cannot
tie. For classes with different exponents and comparable bases
we will check that no tie can have a positive marked vertex
preceding a negative one. This suffices by
\eqref{eq:phloss} and the marked-set argument.

For the first choice in a wing of \eqref{eq:phfork}, every
ordinary class, and every class of a large wing, satisfies
\eqref{eq:phstrong}. Indeed within that wing the target size
divided by the source size is at most $O(N^{2d_0})$, across
wings it is $O(LN^{2d_0})$, and for targets in $P$ it is
$O(N^{2d_0})$. The respective weights have exponents $1,2,1$.
Thus after reversing signs and arrows if needed, only a weak
choice in the swap class of a small $I$ remains. Reversal
interchanges the two wings and preserves the conventions on
the two layers since it also reverses their incident arrows.
Use $K$ for this choice, and $K^\pm$ for the signs before
selection.

\subsection{Both wings small}

Write
\[
 O=(O_1,A,O_2),\qquad I=(I_1,B,I_2),
\]
where $A,B$ are the swap classes with scales $\alpha,\beta$
respectively, and $K\subset B$. Put $R_*$ equal to the smallest
of the ordinary scales under consideration, including $R$.
All original readings are $O(N^{2d_0}R_*)$ in absolute value.
Since $K$ is weak we have $\beta\prec R_*$. Indeed some
opposite target is larger than half a term of size at least
$aL$ times a fixed positive multiple of $\beta$.

After $K$ the middle graph has order
\[
 X=(O_1,A,O_2,U,I_1),\quad J_B=B\setminus K,\quad
 Y=(I_2,D).
\]
The new return set is $K$. From \eqref{eq:phtransfer} the
correction scales, with signs in the second column, are
\[
\begin{array}{c|c|c|c}
 \text{nonempty group}&\text{sign}&\text{targets}&\text{scale}\\ \hline
 K^-&-& O_1,A,O_2 & L^2\beta\\
 K^-&-& U,I_1 & L\beta\\
 K^+&+& I_2,D & L\beta
\end{array}
\]
The scale of $J_B$ stays $\beta$. In the middle graph any
dominant negative corrections are in $X$ and any dominant
positive ones in $Y$. They cannot tie with an ordinary unchanged
base since $\beta\prec R_*$. The unchanged $J_B$ lies between
them. If $A$ retains its old scale and $K^-$ occurs,
$\alpha$ dominates $L^2\beta$ and is separated from the base
$\beta$. If $K^-$ is absent, only positive corrections after
$A$ are possible. Unchanged classes themselves all have exponent
zero. This proves safety by the comparison above.

Every ordinary choice at this stage is strong. To see this,
consider a positive earlier vertex and a negative later one in
the middle order. If the negative sign results from a dominant
negative correction, the earlier vertex has received a correction
of at least that scale, since the degrees in $X$ are nonincreasing
in order. Its old reading must dominate that correction. If
instead the earlier positive sign comes from a dominant positive
correction, all later vertices have received that scale. The
same argument bounds the positive by the later negative size.
For readings that kept their old signs and scales the ordinary
lower bound $R_*$ and the upper bound $O(N^{2d_0}R_*)$ suffice
when the center is ordinary. Every ordinary reading is still
at least a fixed multiple of $R_*$. These observations give
\eqref{eq:phstrong} at ordinary centers, including comparisons
to the return set of scale $\beta$.

If $K^-=\varnothing$ the returns are negative, so a choice
in $X$ is covered by Lemma~\ref{lem:phcontinue}(2), and $Y$
is ordinary. Otherwise only a weak choice $T\subset A$ needs
further study. Put
\[
 u=\max(\alpha,L^2\beta).
\]
This is the scale in $A$, and if it is $L^2\beta$ the whole
class is negative. We have $u\prec R_*$, since all readings
are $O(N^{2d_0}R_*+u)$ and weakness requires one to be at
least a fixed positive multiple of $Lu$. Thus all previous
corrections to ordinary classes were smaller than their original
scales by a factor tending to zero.

After $T$ the middle graph has order
\[
 X'=(K,O_1),\quad J_A=A\setminus T,\quad
 Y'=(O_2,U,I_1,J_B,I_2,D).
\]
Write $T^\pm$ for the signs just before the choice. The
corrections are
\[
\begin{array}{c|c|c|c}
 \text{nonempty group}&\text{sign}&\text{targets}&\text{scale}\\ \hline
 T^-&-& K & L^2u\\
 T^-&-& O_1 & Lu\\
 T^+&+& O_2,U & Lu\\
 T^+&+& I_1,J_B & L^2u\\
 T^+&+& I_2,D & L^3u
\end{array}
\]
In fact $A$ to $K$ has exponent two, as do $A$ to $I_1,J_B$.
The exponent from $A$ to $I_2,D$ is now three from the two
legs through $K$. The other exponents in the table are one.
The new return set $T$ and the remaining $J_A$ have scale $u$.
Any indicated correction to $K,J_B$ dominates since
$\beta\le u/L^2$.

If $u=\alpha$, the unchanged bases $\beta$ and the ordinary
scales are separated from $u$, and $J_A$ lies after all new
negative corrections and before all new positive ones. If
$u=L^2\beta$ only the negative rows of the table occur. Then
$K,J_A$ are negative, and the only other possible positive-degree
terms with base $\beta$ are the negative corrections in $O_1$,
all before the unchanged $J_B$. This excludes all ties with
a positive marked vertex before a negative one. Safety follows.
All ordinary centers are again strong. The negative correction
degrees on $X'$ are nonincreasing, and the positive ones on
$Y'$ nondecreasing. Thus for an opposite pair within either
corrected side a vertex retaining the opposite sign must dominate
the correction at the other vertex, exactly as for the preceding
table. An ordinary center at an unchanged scale dominates the
unchanged swap scales up to a fixed factor, and all ordinary
scales compare within $N^{2d_0}$. The return scale is $u$.
These facts give \eqref{eq:phstrong}.

For a next choice in $X'$, if $T^-$ is empty apply
Lemma~\ref{lem:phcontinue}(2). Otherwise $K$ is now negative
and first in $X'$, so it can send a correction only to $T$.
Its scale $L^2u$ suffices for \eqref{eq:phstrong}. For a
choice in $Y'$, if $T^+$ is empty use the same lemma with
signs reversed. Otherwise $u=\alpha$, $L^2\beta\prec u$, and
the only remaining possibility is a weak choice
$C\subset J_B$, whose readings are positive of scale $v=L^2u$.

This last choice sends positive corrections of size $Lv$ to
$I_2,D$ and $L^2v$ to $T$. Indeed the former are joined to
$J_B$ by the unchanged exponent one and $T$ by exponent two.
The former already received a positive correction of size
$L^3u=Lv$, so this additional one preserves their scales and
signs. On $T$ it dominates. Weakness requires an ordinary scale
much larger than $Lv$, whence $v\prec R_*$. The new ordered
middle graph is
\[
 (K,O_1,J_A,O_2,U,I_1),\quad J_B\setminus C,\quad(I_2,D,T).
\]
Only the last, positive $T$ of size $L^4u$ is newly inserted,
and the preceding sign and degree checks remain valid in this
order. Thus the middle graph is safe. Returns $C$ are negative,
covering all choices on the left by Lemma~\ref{lem:phcontinue}(2).
On the right, $T$ is last and positive and sends only to $C$,
of scale $v$. Negative ordinary readings in $I_2,D$ must have
dominated $Lv$, so all earlier positive corrections of size at
most $Lv$ cause no obstruction to \eqref{eq:phstrong}. A positive
ordinary center there has as possible negative targets only
unchanged ordinary readings and the return readings of size $v$.
This proves strength for all the remaining choices.

\subsection{One wing large}

Let $O$ be large and $I=(A,F,B)$ small, with the notation of
\eqref{eq:phMGb}. In particular $F$ is the swap class and
$K\subset F$. For either sign of $O$, weakness gives
$x=L\beta=O(N^{2d_0}R)$, by the same leg bounds as before.
The new middle order and exponents are \eqref{eq:phMGb}
and \eqref{eq:phpowers}. When present, the negative correction
from $K^-$ has scale $Lx$ on $O$ and $x$ on $U,A$, and the
positive correction from $K^+$ has scale $x$ on $Y=(B,D)$.
If $K^-\ne\varnothing$ and $R\prec x$, then $O,U$ are both
negative of scales $Lx,x$. Otherwise $O$ keeps its initial sign
and size $LR$, and $U$ keeps its signs and size $R$. Here and
below the alternatives for $x/R$ are exhaustive by the separation
lemma. The readings in $A,Y$ retain ordinary scales or take
scale $x$ with the indicated correction sign, while $J=F\setminus K$
and the returns have scale $\beta$.

If $O$ is still positive use Lemma~\ref{lem:phmiddle}. If
$O$ is now negative the marked comparison proves safety directly.
Indeed the only positive degree with ordinary base is the
possible initial scale $LR$ of the first, negative $O$.
The negative corrections with base $\beta$ all precede $J$,
and the positive ones are after $J$. The base $\beta$ is
separated from all ordinary scales by weakness. This checks
the whole middle graph.

All choices in $O,A,Y$ are strong. The $O$ readings have one
sign and size at least a fixed multiple of $LR$. Readings on
$U,A,Y$ are between fixed multiples of $N^{-2d_0}R$ and
$N^{2d_0}R$, and those in $K,J$ are smaller. The edges from
$A,Y$ to $O$ have at least degree two and the readings on
$O$ are $O(LN^{2d_0}R)$. Thus \eqref{eq:phstrong} holds at
all indicated centers. A negative selection in $U$ can have
difficulty only against a positive $O$. If $O$ is negative
it sends no opposite correction there. Positive centers in $U$
are strong, since the directions to $O$ are incoming.

It remains to treat $O$ positive and a selection $T$ in $U$
with negative vertices. When $K^-$ is empty, the current returns
are negative and this is a choice on the left, so
Lemma~\ref{lem:phcontinue}(2) applies. We can suppose
$K^-\ne\varnothing$ and $x\prec R$. If $T$ also contains
positive vertices, the entire list $(A,J,Y)$ becomes positive
with the half-product bounds from the selected positive vertices.
Use the old left graph restricted to $(K,O,U)$ as the initial
active graph, performing just the selected negative mutations
at its sinks. They give the actual readings on $K,O$, the unused
part of $U$ and the new positive returns, and the inner products
required in Lemma~\ref{lem:phcontinue} since these are sink
reflections. The positive selections become external negative
returns, and $(A,J,Y)$ is the positive exterior suffix. Its
allowance bound is automatic since there is no later active
vertex. The continuation proof therefore applies with this safe
left graph.

Suppose finally $T$ is all negative. The new middle graph is
\begin{equation}\label{eq:phfinalgraph}
 K,\ O,\ U\setminus T,\ A,\ J,\ Y.
\end{equation}
The return set $T$ is positive. The previous $K$ is negative
of size $LR$, since it receives negative contributions through
legs of degree one from $T$ of size $R$. On $O$ the correction
either gives all negative readings of size $LR$, or $T=\{t_0\}$
and the new readings are the restored ones plus
\eqref{eq:phres}. In the latter case each ordinary or other
trace scale is replaced by its maximum with $L^2\beta$, with
negative result when the latter dominates. The lower bound
\eqref{eq:phother} applies to the other trace. The remaining
readings in \eqref{eq:phfinalgraph} are unchanged. These statements
use $x\prec R$ to preserve the strict gaps for the nonrestoring
choices.

For safety, the positive-degree terms with ordinary base are
the initial negative $K$ and possibly the negative $O$, both
of degree one. They precede any possible degree-zero competitor.
The restored trace, if it retains its own scale, dominates
$L^2\beta$. Thus it cannot compete at equal total degree with
a term based on $\beta$, and a tie with a positive-degree
ordinary term can only have the earlier negative class $K$.
The negative changes based on $\beta$ precede $J$ and positive
ones follow $J$. As before these checks give safety. More
explicitly the powers among $O,U\setminus T,A,J,Y$ in
\eqref{eq:phpowers} remain unchanged since each new path through
$T$ has the old degree. The powers from $K$ to $O,U\setminus T,
A,J,Y$ are $2,1,2,2,3$, respectively, from the old leg and
the new paths. The general comparison therefore applies.

All further right choices are covered by the positive returns.
On the left the first class $K$ is negative and sends only to
$T$ of size $R$. If $O$ is uniformly negative of size $LR$
then all its choices are strong as well. In the restored case
the sizes there are comparable to maxima of $L^2\beta$ and
scales in $[N^{-d_0-d_1}R_0,N^{d_0}R_0]$. Ratios within $O$
are thus $O(N^{2d_0+d_1})$, and all readings outside $K,O$
are $O(N^{3d_0}R_0)$. The earlier $K$ is negative and cannot
form an opposing pair with $O$ along $K\to O$. Multiplication
by the minimum leg $aL$ now proves \eqref{eq:phstrong} for
every choice on the left. This exhausts the possibilities.

\begin{proof}[Proof of Theorem~\ref{prop:physical}]
All constants can be chosen once. To detail the neighborhood
bounds, start the direct unbalanced cases with radius $m/L^6$.
The first, second and third further weak steps may be taken with
exponent bounds $2,4,8$ on the old edges, so by
Lemma~\ref{lem:phends} the respective new radii can be
$m/L^{10},m/L^{16},m/L^{26}$. Every explicitly computed reading
at these stages has absolute value at least a fixed positive
multiple of $m$, including restored values by the comparisons
above. Hence the pivot signs are strict on the stated neighborhoods,
and the scale comparisons there hold uniformly. In particular
$r=m/L^{26}$ satisfies $r^2\ge 2\max(2,\max w_{ij})$ at every
such use, since the edge exponents are at most $16$.
The same bounds give \eqref{eq:phD} directly before continuation.
For a proper balanced step we used the radius at its original
complete state only, so no bound on the number of those steps
is needed. All comparisons involving unbounded words used
uniform single-step inequalities, geometrically decreasing
tails, or bounded numbers of successive ratios. Thus a single
sufficiently large multiple $N$ in \eqref{eq:phpar} works for
all inputs and words. Its existence suffices for the computable
map, since all complete pairs and all matrix entries independent
of $w$ are fixed integers.

At the initial state Lemma~\ref{lem:phgaps} gives strict agreement
on either input. For an affirmative input take whole blocks
realizing $(w^{-1},1)$ as in Section~\ref{sec:phys}. If no
earlier mutation fails, the swap readings in the first row
then vanish and those in the second are nonzero. Hence the
matrix fails total sign-skew-symmetry. For a negative input,
the preceding cases prove the sign, size and product bounds for
every word avoiding $d$. The principal part $Q$ stays skew-symmetric.
Restoring the omitted factor $1000$ can only increase the
products in \eqref{eq:phD}. Corollary~\ref{lem:thaw} gives total
sign-skew-symmetry. There are $6(3+1)+1=25$ vertices, as
asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Proposition~\ref{prop:pairs} and Theorem~\ref{prop:physical}
give a computable reduction from the complement of $\mathcal U$
to $\TSSS_{25}$. For each recursively enumerable set $S$, a many-one
reduction of $S$ to $\mathcal U$ also reduces the complement of $S$
to the complement of $\mathcal U$. Adjoining $n-25$ isolated vertices
does not affect the result of any word on the original vertices,
and mutations of the new vertices act trivially. This gives the
same reduction for each fixed $n\ge25$. Enumeration of failure
words gives membership in $\coRE$. Since $\mathcal U$ is
undecidable, so is $\TSSS_n$.
\end{proof}

\end{document}